\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage[width=165mm,height=244mm,headheight=15pt,headsep=5mm,footskip=10mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{graphicx,booktabs,enumitem,microtype,fancyhdr,xcolor}
\definecolor{linkblue}{RGB}{24,63,94}
\usepackage[unicode,colorlinks,linkcolor=linkblue,citecolor=linkblue,
            urlcolor=linkblue,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Classification of Smooth Stationary Einstein-Maxwell Black Holes in Four Dimensions},pdfauthor={Dehao Lin}}
\newcommand{\shorttitle}{Classification of stationary Einstein--Maxwell black holes}
\setlist[enumerate]{leftmargin=2.1em,label=\textup{(\roman*)},itemsep=3pt,topsep=5pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\D}{\mathscr D}
\newcommand{\Ae}{\mathscr A}
\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathcal F}
\newcommand{\Lie}{\mathcal L}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\secref}[1]{\S\ref{#1}}

\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begin{center}\LARGE\bfseries\setlength{\baselineskip}{24pt}\@title\par
   \vspace{.5\baselineskip}%
   {\large\mdseries\@author\par}%
   {\small\mdseries School of Physics, Sun Yat-sen University\par
    \href{https://orcid.org/0009-0001-4551-8490}{ORCID 0009-0001-4551-8490}\par}%
  \end{center}}
\makeatother
\title{Classification of Smooth Stationary\\Einstein--Maxwell Black Holes\\in Four Dimensions}
\author{Dehao Lin}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We classify the domains of outer communications of smooth stationary
four-dimensional Einstein--Maxwell black holes. The Maxwell field
inherits stationarity. The exterior is the region in two-way
communication with a sufficiently distant timelike tail of a chosen
asymptotically flat end. We assume global hyperbolicity of this
region and an acausal spacelike hypersurface satisfying a compact-core
condition. With one inner end the exterior is Kerr--Newman, including
the extremal family. With several inner ends it is Majumdar--Papapetrou
with positive masses and a common electromagnetic duality angle.
In particular there are no mixed degenerate and nondegenerate
equilibria in this class. Every model in the list occurs.
We obtain the inner collars from the causal boundary. The main
obstruction to a global stationary transformation is a family
of independent two-form periods. We retain the corresponding curvature
in a horizontal distribution and construct a maximal graph for its
induced geometry. A scalar flux comparison, applied to a sequence
of spinors with prescribed growth at one end, forces all the periods
to vanish and gives a flat conformal metric. The equality equations
determine the full exterior. Two extensions illustrate the distinction
between inner ends and components of the ambient future horizon.
\end{abstract}

\begingroup
\makeatletter
\renewcommand*\l@section[2]{%
  \addvspace{0.10em}%
  \@dottedtocline{1}{0pt}{2em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{The exterior classification problem}\label{sec:classification}

\subsection{Geometric assumptions}

A stationary exterior can have several inner ends, and the horizon
at any one of them may have zero surface gravity. The classification
problem is to determine the geometry of the connected region from
which signals can be sent to, and received from, a chosen asymptotically
flat end. This formulation, following Chru\'sciel, Costa and
Heusler~\cite[Conjecture 3.4]{CCH}, allows the ambient spacetime to
contain different portions of the horizon of the same exterior.
Our main theorem concerns the black hole case. The convention in
\cite[Conjecture 3.4]{CCH} also includes Minkowski space. We recover
the case $\partial\D=\varnothing$ in Remark~\ref{rem:flat}.

Let $(\mathcal M,g)$ be a smooth, time-oriented, four-dimensional
spacetime of signature $(-+++)$, with zero cosmological constant. Let
$T$ be a complete Killing field and $F$ a smooth real two-form. Our
conventions for the source-free Einstein--Maxwell equations are
\begin{equation}\label{eq:em}
 \begin{aligned}
 dF=d{*F}&=0,\qquad \Lie_T g=\Lie_TF=0,\\
 R_{ab}&=2(F_{ac}F_b{}^c-\tfrac14g_{ab}F_{cd}F^{cd}) .
 \end{aligned}
\end{equation}
The Maxwell equations may be read in oriented charts until an orientation
on the exterior is fixed. Write $\varphi_t$ for the stationary flow.

\begin{enumerate}
\item\label{hyp:AF}
A distinguished spatial end has coordinates $x\in\R^3$, $r=|x|>R_0$,
in which its induced metric $h$ and second fundamental form $K$ satisfy
\begin{equation}\label{eq:af}
 h_{ij}-\delta_{ij}=O_2(r^{-\alpha}),\qquad
 K_{ij}=O_1(r^{-1-\alpha}),\qquad \alpha>0 .
\end{equation}
Here $O_k(r^{-b})$ prescribes $O(r^{-b-j})$ for derivatives of order
$j\le k$. The field $T$ is future timelike sufficiently far out.
Choose $R>R_0$ sufficiently large that $T$ is future timelike
throughout $E_R=\{r>R\}$ on this end. Following
\cite[Sections~2.3--2.4]{CCH}, use the stationary saturation
$\Ae=\bigcup_{t\in\R}\varphi_t(E_R)$ of this tail.

\item\label{hyp:glob}
The domain of outer communications
$\D=\D_\infty:=I^-(\Ae)\cap I^+(\Ae)$ is globally hyperbolic. We consider the
black hole case with nonempty horizon, that is, $\partial\D\ne\varnothing$.

\item\label{hyp:closure}
There is a connected acausal spacelike hypersurface $S$ containing
the distinguished spatial end. Its closure in $\mathcal M$ is a
topological manifold with boundary, compact off open tails
$r>R_i>R_{0,i}$ of finitely many asymptotically flat ends as in \eqref{eq:af}.
The set $\partial S:=\overline S\setminus S$ is disjoint from $\D$.
\end{enumerate}

\begin{remark}[Independence of the cutoff]\label{rem:scope}
Fix one stationary line $\gamma$ through $E_R$. For any smooth
path $z\colon[0,1]\to E_R$, the curve $s\mapsto\varphi_{cs}z(s)$
is future timelike for all sufficiently large $c>0$. Its velocity
pulls back to $cT+\dot z$ along the compact path. Join the base
point of $\gamma$ to any other point of $E_R$ in this way and use
the reversed spatial path for the return. Translating the two
curves puts each event of $\Ae$ chronologically between two events
of $\gamma$. Hence
\[
 I^\pm(\Ae)=I^\pm(\gamma).
\]
Any two sufficiently distant cutoffs have such a line in common.
Thus both chronological sets, their boundaries and $\D_\infty$
are independent of the cutoff. The same proof works for connected
open tails of the same end where $T$ is future timelike, since
they contain a common further tail. In particular $\D_\infty$ is
connected, stationary and causally convex, the last assertion by
push-up. We write $\D$ for this domain below.
\end{remark}

The hypersurface $S$ has no intrinsic boundary and may extend outside
$\D$. We use the geometric falloff of \cite[(2.1)]{CCH}. On outward-oriented
spheres in the distinguished end let
$Q_e=(4\pi)^{-1}\int_{S_r}*F$ and $Q_m=(4\pi)^{-1}\int_{S_r}F$.
No global vector potential is required. By \sect{sec:normalization} we may
normalize $T$ to a unit time translation at infinity. An \emph{inner end}
is an end of the orbit space $\D/\R$ other than the distinguished end.

In the following theorem and corollary, $M$ is the mass in the
stationary rest frame of \eqref{eq:rest}. We denote by $J$ the
magnitude of the angular momentum evaluated on the standard
stationary time slices of the models in \sect{sec:realization}.
For Kerr--Newman we orient the rotation axis so that $a\ge0$.

\begin{theorem}[Exterior classification]\label{thm:classification}
Assume \eqref{eq:em} and \ref{hyp:AF}--\ref{hyp:closure}. The exterior
has a finite positive number $k$ of inner ends. Up to isometry of the
stationary spacetime and a constant Maxwell duality rotation, the
following list gives all $(\D,g,T,F)$, and each case occurs.
\begin{enumerate}
\item If $k=1$, the exterior is Kerr--Newman with
\[
 M>0,\qquad J=Ma,\qquad M^2\ge a^2+Q_e^2+Q_m^2 .
\]
The end is degenerate exactly in the equality case.
\item If $k\ge2$, the exterior is a Majumdar--Papapetrou solution
\begin{equation}\label{eq:MP}
 \begin{aligned}
 H(y)&=1+\sum_{i=1}^k\frac{m_i}{|y-y_i|},\qquad m_i>0,\quad
                  y_i\ne y_j\quad(i\ne j),\\
 g&=-H^{-2}d\tau^2+H^2dy^2,\qquad
 T=\partial_\tau,\qquad F=d(H^{-1})\wedge d\tau .
 \end{aligned}
\end{equation}
All inner ends are degenerate. The same duality rotation makes every center
purely electric, with charge equal to its mass. The positions are arbitrary.
\end{enumerate}
\end{theorem}

Degeneracy means that the horizon generator of the model has zero
surface gravity. In particular an extremal rotating Kerr--Newman
black hole has $M>(Q_e^2+Q_m^2)^{1/2}$. The theorem excludes mixed
degenerate and nondegenerate equilibria and all rotating multiple-black-hole
equilibria in this class. No axial symmetry, analyticity, maximal slice,
bifurcation surface or smallness condition is imposed.

\begin{corollary}\label{cor:charges}
Let $M$ and $J$ be the rest-frame quantities of
Theorem~\ref{thm:classification}. Set $q=(Q_e^2+Q_m^2)^{1/2}$ and
$\mathfrak d=M^4-M^2q^2-J^2$. Then $\mathfrak d\ge0$.
If $\mathfrak d>0$ the exterior is subextremal Kerr--Newman. If
$\mathfrak d=0$ and $J\ne0$ it is extremal rotating Kerr--Newman.
If $\mathfrak d=J=0$ it is of the form \eqref{eq:MP}, allowing a single
center. The conserved charges in the last case do not determine $k$.
\end{corollary}
\begin{proof}
For Kerr--Newman, $\mathfrak d=M^2(M^2-a^2-q^2)$. In \eqref{eq:MP}
one has $M=\sum_i m_i=q$ and $J=0$. One center gives extremal
Reissner--Nordstr\"om. Arbitrary positive partitions of a fixed mass
give the last assertion.
\end{proof}

The distinction between an inner end and a component of the actual
future horizon
\[
 E^+=\partial\D\cap I^+(\Ae)
\]
is essential. Section~\ref{sec:counting} constructs a two-center exterior with
only one complete future horizon component and a rotating one-ended
black hole exterior with two disjoint open pieces of future horizon.
It also proves equality of the two counts under the future coverage
condition in \cite[Definition 2.1]{CCH}. Theorem~\ref{thm:classification}
concerns the isometry type of the open exterior, including the Maxwell
field.

\subsection{Related results and method of proof}

The static, axisymmetric and analytic uniqueness theorems have different
geometric hypotheses. We refer to \cite[Theorems 3.1--3.3]{CCH} for
the classical statements. For a connected rotating degenerate horizon,
the analytic uniqueness results include those of Amsel, Horowitz,
Marolf and Roberts~\cite{AHMR} and Chru\'sciel and Nguyen~\cite{CN}.
For smooth vacuum exteriors Radu~\cite{Radu}
developed a stationary transformation and compactness estimates for
maximal hypersurfaces in a small-angular-momentum theorem. Huang, Li,
Li and Zhu~\cite{HLLZ} treated a connected nondegenerate bifurcate
vacuum horizon. In the multiple-horizon problem, Han, Khuri, Weinstein
and Xiong~\cite{HKWX} distinguished the regular multiple-center case
from solutions with an axis defect in stationary axisymmetric electrovacuum.
Their harmonic map assumptions include analyticity at the axes.
Huang, Li and Zhu~\cite{HLZ}
treated analytic vacuum exteriors. The mass--charge equality problem
for black hole initial data was studied by Hirsch and Zhang~\cite{HZ}.

The closure hypothesis supplies neither smooth cuts of all horizons
nor coverage of all their future generators. We first control the variation
of null area. Stationary recurrence then gives smooth horizon sheets,
and a deformation of the spacelike hypersurface produces a cut. Its
edge components give the inner ends once we separate the local exterior
sides and count the branches of the orbit projection.

The transformation of the fields requires a primitive of a closed
two-form $\Theta$. Flux at infinity controls
only the sum of the periods over the inner spheres $S_i$. We keep
the local primitives and prescribe spatial directions in each local
spacetime. At the final parameter $s=0$ their failure to integrate to
hypersurfaces is measured by a one-form $c$ on the section, with
\[
 \int_{S_i}\iota^*\Theta=-\int_{S_i}*_h c
 \qquad\text{for each }i,
\]
where $\iota$ is the section and $h$ its horizontal metric
(\secref{sec:horizontal}). An auxiliary stationary metric lets us
solve the maximal graph equation for these directions before knowing
the periods. A contact inequality controls the lapse during continuation.

To show $c=0$, we compare two fluxes on the section. One has the sharp
value at infinity. The other controls an extra electric term where the
scalar tests on the two sides of a compact face have comparable size.
Only the coefficient of the electric field changes. Taking the larger
of the two coefficients therefore creates no interface term.
The resulting inequality controls the integral of $|c|^2$ weighted by
the squared test amplitude on each interior compact set. Approximate
Dirac solutions drive the energy error to zero, while prescribed growth
at one end ensures a nonzero local limit after normalization.
This forces every period to vanish and gives a flat conformal metric.
The remaining equations give a round cylinder or a flat conformal space
with finitely many punctures. Inverting the transformation recovers
both the metric and the electromagnetic field.

Sections~\ref{sec:normalization}--\ref{sec:collars} establish the geometry of the
exterior. Sections~\ref{sec:stationary-transform}--\ref{sec:horizontal-section} construct the transformed
horizontal geometry. Sections~\ref{sec:paired-energy}--\ref{sec:spinors} prove the
energy inequality and its equality case. Sections~\ref{sec:recovery}
and~\ref{sec:realization} complete the classification and its converse.
The examples in \sect{sec:counting} use just the explicit models
and their extensions in \sect{sec:realization}.

\section{Normalization at an asymptotically flat end}\label{sec:normalization}

A timelike stationary field might a priori approach a null translation
at infinity, as discussed in \cite[Section 2.3]{CCH}. Global positive
energy rigidity is one way to address asymptotic Killing fields
\cite{BC}. We give a local argument using only the decay on the end.

\begin{proposition}\label{prop:null}
Under \eqref{eq:em} and \eqref{eq:af}, if $T$ is future timelike on a
tail of the end, then its limit in an asymptotically Cartesian orthonormal
frame is a nonzero timelike translation.
\end{proposition}

\subsection{Killing transport on an arbitrary initial end}\label{sec:KID}

We first record a calculation that also applies to the other ends of
$S$, where the causal character of $T$ is unknown. Orthonormalize the
coordinate frame and adjoin the future unit normal $n$. All component
norms here are Euclidean in this frame. Set $L=\nabla T$, viewed as a
Lorentz-skew endomorphism. The spatial frame connection is
$O(r^{-1-\alpha})$. The Hamiltonian constraint bounds the Maxwell
energy density by $O(r^{-2-\alpha})$, hence bounds every spacetime Ricci
component by the same quantity. Gauss and Codazzi control the purely
spatial curvature components and those with one normal index. Ricci
contraction controls the remaining components. Thus
$|\operatorname{Rm}_g|_n=O(r^{-2-\alpha})$ and Killing transport gives
\begin{equation}\label{eq:transport}
 \begin{aligned}
 |\partial T|&\le C|L|+Cr^{-1-\alpha}|T|,\\
 |\partial L|&\le Cr^{-2-\alpha}|T|+Cr^{-1-\alpha}|L|.
 \end{aligned}
\end{equation}
On a ray let $M=\sup_{R\le r\le R'}(|T(r)|/r+|L(r)|)$.
By \eqref{eq:transport}, $|\partial L|\le Cr^{-1-\alpha}M$ there.
Integrate this from either endpoint $b$, then the estimate for
$\partial T$ from $R$, to obtain
\[
 |L(r)-L(b)|\le CR^{-\alpha}M,\qquad
 \frac{|T(r)|}{r}\le\frac{|T(R)|}{R}+C|L(b)|+CR^{-\alpha}M .
\]
Absorption for large $R$ gives
$M\le C(|T(R)|/R+|L(b)|)$ uniformly in $R'$ and the ray.
Taking $b=R$ with $R$ fixed gives $T=O(r)$ and $L=O(1)$.
Thus $\partial L=O(r^{-1-\alpha})$, and radial integration and
sphere comparison give $L-L_\infty=O(r^{-\alpha})$
for a common limit. Along any spatial unit direction $\xi$ the frame
connection contributes $O(r^{-\alpha})$ to $\partial_r T$, so
$\partial_r T\to L_\infty(0,\xi)$ and $T(r\xi)/r$ has the same limit.

If $L_\infty=0$, take $b=R'\to\infty$ in the bounds for $M$ and
$L(R)-L(b)$. At every large radius this gives
\[
 |L|+|\partial T|\le Cr^{-1-\alpha}|T| .
\]
At a zero there, both data vanish, forcing the field to vanish
on the connected hypersurface by Killing transport. Otherwise
$\lvert\partial_r\log|T|\rvert\le Cr^{-1-\alpha}$ gives uniform upper
and positive lower bounds on $|T|$. As for $L$, we obtain a common
limit $T_\infty\ne0$. Since
$\partial L=O(r^{-2-\alpha})$, differentiating $\nabla T=L$ once
using the first derivative bound on the frame connection gives
$T-T_\infty=O_2(r^{-\alpha})$.

On the distinguished end, the limits of $T(r\xi)/r$ for $\xi$ and
$-\xi$ are opposite and both in the closed future cone. Thus both
vanish and skew symmetry gives $L_\infty=0$. The field is nonzero,
so $T_\infty$ is nonzero and causal. Below take
$0<\delta<\min(1,\alpha)$. The Hamiltonian constraint gives
$|F|_n=O(r^{-1-\delta/2})$.

\subsection{The putative null limit and a transverse graph}

Suppose the limit is null. Rotate and rescale so that it is
$n+\partial_z$ in coordinates $(x^1,x^2,z)$. Pull the metric back by
the flow of $T$ near time zero on this initial end. Then
\begin{equation}\label{eq:end-lapse}
\begin{aligned}
 g&=-fdt^2+2dt\,b+h,\qquad T=\partial_t,\qquad N^2=f+|b|_h^2,\\
 &f>0,\qquad f,\ b-dz,\ h-I=O_2(r^{-\delta}).
 \end{aligned}
\end{equation}
Positivity of $f$ improves the derivative estimate to
\begin{equation}\label{eq:norm-gradient}
|\partial f|\le C\sqrt f\,r^{-1-\delta/2}.
\end{equation}
In fact apply Taylor's formula in both directions on a ball of radius
a fixed small fraction of $r$, with step a small constant times
$r^{1+\delta/2}\sqrt f$. The zeroth-order bound puts the step inside
the ball. The second derivative bound gives \eqref{eq:norm-gradient}.

We need a transverse graph on which the error in annihilating $b$
can be controlled by its curl. We impose the constraint exactly in
the radial direction, leaving an angular error to estimate.
Let $B=b_z$, $q_a=b_a/B$ for $a=1,2$. For $Z$ large lift each
planar radius through $(0,Z)$ tangent to $\ker b$. In terms of the
endpoint $x\in\R^2$ solve
\[
 y'(s)=-x^a q_a(sx,Z+y(s)),\qquad y(0)=0,\qquad v(x)=y(1).
\]
Write $R_s=(Z^2+s^2|x|^2)^{1/2}$ and $R=R_1$. While $|y|\le R_s/2$
we have $r\asymp R_s$ and
\[
 |y(s)|\le C\int_0^{s|x|}(Z^2+u^2)^{-\delta/2}\,\dd u
       \le C_\delta R_s^{1-\delta}.
\]
This improves the bound for large $Z$. Thus we obtain a smooth graph
$z=Z+v(x)$ on the entire plane by ordinary differential equation
continuation and smooth dependence, also at $x=0$. Uniqueness gives
$y(s)=v(sx)$. Differentiating in $x^j$ gives a linear equation with
source $-q_j-sx^a\partial_jq_a$ and coefficient $-x^a\partial_zq_a$.
Their absolute integrals are respectively $O(R^{-\delta})$ by
$R_s\ge sR$, and $O(Z^{-\delta})$ by integration of
$C|x|R_s^{-1-\delta}$. Hence $|\nabla v|=O(R^{-\delta})$. Put
\[
 w=z-Z-v(x),\qquad A=\nabla v+q(x,Z+v+w),\qquad
 b=B(\dd w+A\cdot\dd x).
\]
Below $\nabla$ is planar differentiation at fixed $w$. Evaluate on
$w=0$ after taking any indicated derivatives. There
$x\cdot A=0$ and $|A|+R|A_w|\le CR^{-\delta}$.

\subsection{The twist and the transverse Maxwell field}

Set $\beta=|b|_h$, $Y=b^\sharp/\beta$, so $T=Nn+\beta Y$.
Orthonormalize the transverse pair by the positive inverse square
root $M$ of its $h$-Gram matrix,
\[
 S_a=(\partial_a)_w-A_a\partial_w=(\partial_a)_z-q_a\partial_z,
 \qquad e_i=M_{ia}S_a .
\]
Thus $M=I+O_2(r^{-\delta})$ in the original coordinates. Orient by
$(n,Y,e_1,e_2)$. Use
\begin{equation}\label{eq:local-twist}
 \dd\Phi=\iota_T(F+i*F),\quad
 \omega=\iota_T*\dd T^\flat,\quad
 \dd\omega=2\im(\dd\bar\Phi\wedge\dd\Phi).
\end{equation}
These are the local Maxwell and Killing identities from the calculation
of \eqref{eq:closed}, before the global choice of potentials.
On the simply connected initial tail take any such $\Phi$ and
extend it constantly along local stationary lines. We have
$\dd\Phi=O(r^{-1-\delta/2})$.

Write $D=\omega(\partial_w)$, $\Omega_a=\omega((\partial_a)_w)$,
$G=f_w$ and $J(u,v)=(-v,u)$. In the frame $(T,Y,e_1,e_2)$ the
volume component is $N$ and the inverse first block is
$N^{-2}\left(\begin{smallmatrix}-1&\beta\\ \beta& f\end{smallmatrix}\right)$.
Taking the dual of $dt\wedge df+db$ thus gives
\[
 \omega(Y)=N\,db(e_1,e_2),\quad
 (\omega(e_i))_i=N^{-1}J\big(\beta e_i f+f\,db(Y,e_i)\big)_i .
\]
As $(\omega(e_i))_i=M(\Omega-AD)$, we get
\begin{equation}\label{eq:twist-planar}
 \begin{aligned}
 \Omega&=AD+C(\nabla f-AG)+f\ell,\\
 C&=(\beta/N)M^{-1}JM,\qquad
 \ell=N^{-1}M^{-1}J\big(db(Y,e_i)\big)_i .
 \end{aligned}
\end{equation}
The coefficients are evaluated in the original frame, so
$\partial_w=\partial_z$ and the bound for $\nabla v$ suffice to give
\[
 |C-J|+R(|\nabla C|+|C_w|+|D|+|\ell|)
    +R^2(|D_w|+|\ell_w|+|G_w|)\lesssim R^{-\delta}.
\]

Use ordinary $L^2(\dd x)$ norms on the plane. Put
\[
 \varepsilon=Z^{-\delta/2},\qquad a=\|A/R\|,\quad m=\|D\|,
 \quad P=\|R^{-1-\delta/2}\sqrt f\|,\quad U=\|\nabla\Phi\|.
\]
These norms depend on $Z$ and are finite. We will control $m,a,U$
by $P$, then use the twist again to give $Z^\delta P^2\le C P^2$
with $C$ independent of $Z$. This will be impossible since
$P^2=\int_{\R^2} fR^{-2-\delta}\,\dd x>0$ for each $Z$.
By \eqref{eq:norm-gradient} and $f=O(R^{-\delta})$,
\[
 \|G\|+\|\nabla f\|+\|f/R\|\lesssim P .
\]
Thus the transverse twist components have norm $O(P)$. Since
$h(\partial_w,Y)=B/\beta\sim1$, the frame formulas give
$\|db(e_1,e_2)\|\lesssim m+P$. Evaluating $db$ on $S_1,S_2$ gives
\[
 \|\operatorname{curl}A\|\lesssim m+P+\varepsilon^2 a.
\]
Indeed $\dd B$ drops out and the only terms besides planar curl
inside the factor $B$ are $-A_1(A_2)_w+A_2(A_1)_w$.
Differentiating $x\cdot A=0$ and integrating the derivative of
$sA_j(sx)$ gives
\[
 A_j(x)=\int_0^1 sx^i(\partial_i A_j-\partial_j A_i)(sx)\,\dd s .
\]
Since $|x|\le R$ and $\|sH(s\,\cdot)\|=\|H\|$, we obtain
$a\le\|\operatorname{curl}A\|$, hence $a\lesssim m+P$ for large $Z$.

For $u_i=(F+i*F)(n,e_i)$ the Hodge signs in this orthonormal frame
give $e_1\Phi=Nu_1-i\beta u_2$ and $e_2\Phi=Nu_2+i\beta u_1$.
Thus $(e_1+i e_2)\Phi=(N-\beta)(u_1+i u_2)$ with
$N-\beta=f/(N+\beta)$. Returning to planar derivatives gives
\[
 |(\partial_1+i\partial_2)\Phi|
 \lesssim R^{-\delta}|\nabla\Phi|+(|A|+f)R^{-1-\delta/2}.
\]
By \eqref{eq:local-twist},
\[
 \|(\partial_1+i\partial_2)\Phi\|^2
   =U^2-\tfrac12\int(\dd\omega)_{12}=U^2 .
\]
Indeed the circle integral of $\omega$ tends to zero since
$\Omega=O(R^{-1-\delta})$. Absorbing the $O(\varepsilon^2 U)$
term gives $U\lesssim\varepsilon(a+P)$.

\subsection{Two planar divergence identities}

The mixed components of \eqref{eq:local-twist}, using
\eqref{eq:twist-planar}, give
\[
 \begin{aligned}
 \nabla D&=C\nabla G+\mathcal R,\\
 \mathcal R&=(\dd\omega)_{aw}+A_wD+AD_w+C_w(\nabla f-AG)\\
 &\hspace{12mm}{}-CA_wG-CAG_w+G\ell+f\ell_w .
 \end{aligned}
\]
Here $(\dd\omega)_{aw}$ denotes the column of mixed components.
Its magnitude is $O(R^{-1-\delta/2}|\nabla\Phi|)$. The coefficient
bounds therefore give
$\|R\mathcal R\|\lesssim\varepsilon U+\varepsilon^2(m+a+P)$.
Set $X=C^\top x$ and $c=\beta^2/N^2$. Since $C^2=-cI$,
$X\cdot C\nabla G=-c\,x\cdot\nabla G$ and
$x\cdot C\nabla G=X\cdot\nabla G$. Thus all $\nabla G$ terms cancel in
\[
 \begin{aligned}
 \diver\big((D^2-cG^2)x-2DG X\big)
   &=2D^2-G^2\diver(cx)-2DG\diver X\\
   &\quad+2(Dx-GX)\cdot\mathcal R .
 \end{aligned}
\]
The divergences on the right are bounded and the flux at radius
$\rho$ is $O(\rho^{-2\delta})$. Integration and Cauchy--Schwarz
give $m\lesssim\|G\|+\|R\mathcal R\|$. Combining the estimates
and absorbing for large $Z$ gives $m+a+U\lesssim P$.

Finally, with $\rho=|x|$, take the radial field
\[
 V=\big(1-(Z/R)^\delta\big)x/\rho^2,\qquad
 \diver V=\delta Z^\delta R^{-2-\delta}.
\]
The coefficient of $x$ extends smoothly at zero by Taylor expansion
in $\rho^2$. Since $0\le1-(Z/R)^\delta\le\rho^2/R^2$, we obtain
$|V|+R|\nabla V|\lesssim R^{-1}$. By Stokes on each disk,
\[
 \oint_{\rho}\omega
  =2\im\oint_{\rho}(\bar\Phi-\bar\Phi(\rho,0))\,\dd\Phi .
\]
Bounding the oscillation by $\int|\partial_\theta\Phi|\dd\theta$
and using Cauchy--Schwarz gives in polar coordinates
\[
 \left|\int V\cdot J^\top\Omega\right|
 \le\int_0^\infty\left|\oint_\rho\omega\right|\frac{\dd\rho}{\rho}
 \lesssim U^2 .
\]
Insert \eqref{eq:twist-planar} and integrate its $\nabla f$ term
by parts, with boundary error $O(\rho^{-\delta})$. Thus
\[
 \left|\int f\diver(C^\top J V)\right|
 \lesssim U^2+a(m+\|G\|)+P^2\lesssim P^2 .
\]
But $\diver(C^\top J V)=\diver V+O(R^{-2-\delta})$, giving
$\delta Z^\delta P^2\lesssim P^2$, impossible for large $Z$ since $P>0$.
This proves Proposition~\ref{prop:null}. \hfill$\square$

\section{Finite area flux and regularity of the horizon sheets}\label{sec:horizons}

Put
\[
 \mathcal H^\pm=\partial I^\mp(\Ae),\qquad
 H^\pm=\mathcal H^\pm\cap I^\pm(\Ae).
\]
These open parts of the two boundaries face the exterior away from
their mutual intersection. Write $S_0$ for the component of $S\cap\D$
containing a sufficiently distant tail of the distinguished end.
It is relatively closed in $\D$ by hypothesis~\ref{hyp:closure}.

\begin{proposition}\label{prop:boundary}
The stationary action on $\D$ is free and proper, and $\D$ is simply
connected. Each $H^\pm$ is a smooth totally geodesic null hypersurface.
For a null generator $L$ the pullbacks of $\iota_LF$ and $\iota_L*F$
to the sheet are zero.
\end{proposition}

To prove regularity we measure the variation of null area by a
positive distribution of finite total mass. If it were nonzero,
stationary recurrence would produce a smooth upper barrier of zero
expansion at a point of its support. Elliptic comparison would force
the distribution to vanish near that point.

For a large sphere $B$ in the distinguished tail, take $\gamma$
through a point of $B$ in Remark~\ref{rem:scope}. Then
\[
 \bigcup_{t\in\R} I^\pm(\varphi_tB)=I^\pm(\Ae).
\]
Every compact subset of $\D$ lies strictly between two events on
$\gamma$, by openness and a finite subcover. In particular
the stationary action is proper. Otherwise translations $t_j\to+\infty$
could move points of one compact set into another, giving a timelike
curve from a late event of the fixed line to an earlier one. Properness
implies freeness since $\R$ has no nontrivial compact subgroup.

\subsection{A large sphere and simple connectivity}\label{sec:lift}

Take a large coordinate sphere $B$ of radius $R$ in the distinguished
end of $S$ and write $B_t=\varphi_t B$. The saturation of the closed
tail is a stationary tube with acausal sections. We call the side away
from the chosen infinity its inner side. The closed tube has no other
edge in $\D$. Indeed, if $\varphi_{t_j}z_j$ stays in a compact subset of
$\D$ with $z_j\in S_0$, the times are bounded. Otherwise the two
chronological bounds just established would place $z_j$ in timelike
relation with a point on the original end of $S$, contradicting
acausality. Closedness of $S_0$ in $\D$ then gives a convergent
subsequence of $z_j$. Every point of $\mathcal H^\pm$ has a neighborhood
missing the entire tube, since $T$ is uniformly timelike on the tube by
Proposition~\ref{prop:null} after increasing $R$, whereas an invariant
achronal boundary admits no timelike orbit.

For simple connectivity compare \cite[Corollary 2.4]{CC}. We give a
direct argument using this one sphere. The saturation of a slightly
larger tail containing $B$ is a product of a time line and the spatial
end, by timelikeness and acausality. It is simply connected. In the
connected universal cover of $\D$, each lift of the closed tail
therefore has just its own spherical tube as boundary. The lifted
stationary flow preserves each copy. The two future null expansions of
the sphere, normalized by $n\pm\nu$ with $\nu$ the outward unit normal,
are $\pm2/R+O(R^{-1-\alpha})$.
To identify the signs even with a stationary shift, write
$T=\lambda n+\mu\nu+Z$ on $B$ with $Z$ tangent and $\lambda>|\mu|$.
Extend the radius by stationarity. Since $\dd r(T)=0$,
\[
 \dd r(n\pm\nu)=(-\mu/\lambda\pm1)\dd r(\nu).
\]
The same signs thus apply to the directions in which the null normals
cross the cylinder on every translate.

If distinct tubes could communicate chronologically, timelike extensions
at both ends and time translation would give a timelike curve from
$B_{i,0}$ to $B_{j,t}$ for two different lifts. Take the infimum of
arrival times. Projection and acausality of $B$ exclude $t\le0$ for
timelike connections. A minimizing sequence projects into a single
compact diamond. Here we use global hyperbolicity in the form of
strong causality and compact diamonds. Future causal curves in any
compact subset of $\D$ have bounded auxiliary length. Indeed, cover the
compact set by finitely many small neighborhoods inside relatively
compact time charts. By strong causality each arc between visits to
one such neighborhood stays in its chart. There the time coordinate
has derivative bounded below by a positive constant on future causal
vectors of auxiliary unit length. The coordinate range divided by
this bound thus controls the length spent in the neighborhood.
Sum over the cover. Parametrize on $[0,1]$ with constant auxiliary
speed and extract a uniformly convergent subsequence. The limit is
causal since local increments lie in constant convex cones enclosing
the nearby future cones and these enclosures can be shrunk to the
pointwise cone. Convergence of initial points in the first compact sphere
and a finite subdivision into evenly covered neighborhoods lift the
limit with its endpoint still on the second sphere. The limiting curve
is nonconstant, since the copies are disjoint.

A timelike connection would allow earlier arrival. Variation of an
endpoint on its sphere would also create a timelike connection if the
curve failed to be normal. Thus the first arrival is a null geodesic
$\gamma$ orthogonal to both spheres. It has no further intersection
with the initial tube, since the time of such a crossing would be positive
and a timelike segment along the tube would give a strict shortcut.
Reverse time for the final tube. Separation of the lifted tails implies
that the geodesic starts inward and arrives outward.

Parametrize it affinely on $[0,l]$ with future tangent $k$. Parallel
transport an orthonormal tangent pair from the first sphere, adding to
each vector a smooth multiple of $k$ that vanishes initially and makes
the final vector tangent to the second sphere. The fields $V_a$ remain
orthogonal to $k$ and have derivatives parallel to $k$. The index form
with endpoints free on their respective spheres has trace
\[
\sum_{a=1}^2 I(V_a,V_a)
 =\theta_i-\theta_j-\int_0^l\operatorname{Ric}(k,k)\,ds<0 .
\]
Here $\theta_i,\theta_j$ use the actual endpoint tangent and
$R(X,Y)Z=[\nabla_X,\nabla_Y]Z-\nabla_{[X,Y]}Z$. Indeed, with variation
acceleration $W$, the squared speed has zero first variation and
second-order coefficient
\[
|D_sV|_g^2-g(R(V,k)k,V)+\partial_s g(W,k).
\]
At each endpoint $g(W,k)=-g(V,\nabla_V k)$, with $k$ extended as the
corresponding null normal. This gives the trace formula. For a field
with $I(V,V)<0$, keep the endpoint accelerations fixed and choose
$g(W,k)$ in the interior to make the coefficient equal to $I(V,V)/l$.
The first-order scalar equation is compatible at the endpoints by the
integral identity. A smooth vector field with inner product one against
$k$ realizes the correction. Exponential charts along $\gamma$ realize
these two variation jets. At the endpoints first use curves in the
spheres and extend their third-order remainders from the prescribed
quadratic polynomials by cutoffs. Small nonzero variations are future
timelike throughout, a contradiction.

Each point of the cover both receives a timelike curve from some tube
and sends one to some tube, by path lifting. The two copies must coincide.
Thus the chronological futures of the lifted tubes are pairwise disjoint
nonempty open sets covering the connected cover. There is just one lift.
Since the tube is simply connected the covering has one sheet.

\subsection{Light rays from the sphere}

Let $U$ be $I^+(\Ae)$ with the closed outer tube removed. This is
invariant and open. Indeed any limit point of the tube in $I^+(\Ae)$
outside $\D$ would lie on $H^+$, which the tube misses even locally.
Write
\[
 P_t=I^-(B_t),\qquad N_t=U\cap\partial P_t .
\]
Each point of $N_t$ lies in $\D$ and sends a null geodesic normal to
$B_t$. Approach it from $P_t$ above a fixed event on the end. The
connecting curves lie in a compact diamond of $\D$ between this event
and a common upper bound for $B_t$. Use the curve limit and endpoint
argument of \sect{sec:lift}. A timelike shortcut is impossible. The ray
cannot meet another $B_{t'}$ on its way. Earlier crossings already lie
in $P_t$ and crossings with $t'\ge t$ contradict acausality or causality.
Thus in reverse the ray starts inward. Normalize its past tangent by
translating $-n-\nu$ along the stationary flow. Its initial expansion
$\theta_0$ is negative.

Follow these normals from $y\in B_t$ with past affine parameter $s$
and tangent $k$. Every shorter positive segment of a ray reaching
$N_t$ also ends there, by push-up, causal convexity of $\D$ and
absence of other crossings. Write $0<s<c(y)$ for these open intervals,
allowing $c=0$ for an empty one. Testing at positive rational times
in the open flow domain against $U\cap\partial P_t$ makes $c$
measurable. A finite endpoint may also occur. Two rays cannot meet on the open
segments, as continuation along one and return along the other would
give a corner admitting a timelike shortcut. Coincident directions
are excluded by uniqueness and absence of a second crossing.
A single ray cannot repeat a point by causality.

The variations of $y$ at fixed $s$ are perpendicular to $k$ since
this holds initially and $k$ stays null. Their matrix $J$ in a
parallel orthonormal frame on $k^\perp/\R k$ satisfies
\[
 J''+\mathcal R J=0,\quad \mathcal R V=R(V,k)k,\qquad
 J(0)=I,\quad J'(0)=B_0^\sharp
\]
by differentiation of the geodesic equation, with
$B_0(V,V)=g(\nabla_Vk,V)$ on $B_t$. At every time $l$ still on $N_t$
the variation in \sect{sec:lift}, now past directed with fixed last
point, gives
\[
 I_l(V)=B_0(V(0),V(0))+
 \int_0^l (|V'|^2-\langle\mathcal R V,V\rangle)\,ds\ge0
 \qquad(V(l)=0).
\]
Indeed lift any smooth screen field by adding multiples of $k$ to
meet the endpoint conditions. The first variation of squared speed
vanishes since $g(V,k)=0$ along the ray.
If $J(l)$ is invertible, test with $V=E-JJ(l)^{-1}E$ for each
constant frame vector $E$. Integration by parts in the Jacobi terms
cancels the initial pairings and leaves
$-\langle J'(l)J(l)^{-1}E,E\rangle$. Thus for $A=|\det J|$,
\[
 (\log A)'(l)\le\theta_0-\int_0^l\Ric(k,k)\,ds<0.
\]
Here and below null convergence follows from \eqref{eq:em}. No interval
of positivity can start at a zero by continuity. Hence $A$ decreases
from one wherever positive and is nonincreasing up to any final point.

\subsection{Variation of null area}\label{sec:screen}

For an open past set $Q$ and smooth tests compactly supported in $U$ put
\[
 \mu_Q(\phi)=\int_Q\diver_g(\nabla\phi)\,dV_g .
\]
This distribution is supported on $U\cap\partial Q$. Use coordinates
$(u,x)$ with future timelike verticals near such a point. The boundary is a Lipschitz
graph $u=b(x)$ with $Q$ below it, since points just below and above
stay on their respective sides and fixed narrow timelike cones exclude
larger slopes. For any smooth vector field $V$ compactly supported in the box,
integration along the coordinate lines with moving upper endpoint gives
\begin{equation}\label{eq:flux-form}
 \int_Q\diver_g V\,dV_g
   =\int\big[\sqrt{|\det g|}(V^u-b_iV^i)\big]_{u=b(x)}\,dx .
\end{equation}
Only absolute continuity on lines is needed.

We use ordinary change of variables for a smooth map in equal dimensions
$d=2,3$, splitting its regular set into disjoint Borel pieces of
countably many inverse charts. Critical images have measure zero.
On compact coordinate patches each mesh cube of side $h$ meeting the
critical set maps within $O(h^2)$ of a disk of dimension $d-1$ and
radius $O(h)$ by Taylor's formula. Their total image volume is $O(h)$.

For $Q=P_t$, project the ray map $X(s,y)$ to the base $x$. The
absolute Jacobian times $\sqrt{|\det g|}$ is $g(\partial_u,k)A$ relative to
$ds\,dA(y)$. Indeed insert the timelike vertical, $k$ and both
variations into the volume density and take the Gram determinant.
The graph of finite endpoint parameters has zero volume by Fubini.
Its projection where defined also has zero volume since the smooth map
is locally Lipschitz. Use the regular pieces on the open segments.
Their images restricted to $N_t$ in one box are disjoint by achronality
on verticals and injectivity on the open segments. The true graph and
the height from each smooth inverse branch have equal partial derivatives
almost everywhere on their coincidence set by restriction to lines and
Fubini. The smooth branch has tangent plane $k^\perp$, so
$V^u-b_iV^i=g(V,k)/g(\partial_u,k)$ there.

Take $V=\nabla\phi$, applying a partition of unity to the field.
The denominator $g(\partial_u,k)>0$ for the past-directed ray
cancels the same factor in the Jacobian, leaving
$A\,g(\nabla\phi,k)=A\,\partial_s(\phi\circ X)$.
Pieces off the boundary integrate to zero. The bounded graph densities
on the compact support give absolute integrability by the same change
of variables with absolute values. Critical parameters have $A=0$.
Consequently for $0\le\phi\le1$
\begin{equation}\label{eq:area-variation}
 0\le\mu_{P_t}(\phi)=
 \int_{B_t}\!\int_0^{c(y)} A(s,y)\,\partial_s(\phi\circ X)\,ds\,dA(y)
 \le |B|.
\end{equation}
Indeed $\phi$ starts at zero. On a truncated ray $A$ is Lipschitz,
so integration by parts gives the nonnegative final term and the
integral against $-A'$, together at most one. Pass to the full interval
on almost every ray by absolute integrability. This keeps the possible
contribution at a cut and works even without an endpoint in spacetime.

Since $P_t$ increases to $P=I^-(\Ae)$, dominated convergence in the
volume integral gives
\begin{equation}\label{eq:total-area}
 0\le\mu_P(\phi)\le |B|\qquad (0\le\phi\le1).
\end{equation}

\subsection{Supports from stationary recurrence}

The time-one isometry $G=\varphi_1$ preserves $P$ and $\mu_P$.
Suppose the support $Z$ of $\mu_P$ in $U$ is nonempty. In any open
set $V$ meeting $Z$ choose a test $0\le\phi\le1$ supported there
with $\mu_P(\phi)>0$. Indeed a cutoff equal to one on the support of
any test of nonzero value in $V$ works by positivity. Then $V\cap G^{-n}V\cap Z\ne\varnothing$ for arbitrarily
large integers $n$. Otherwise, for a large positive integer $q$, all
cross terms in
\[
 1-\prod_{j=0}^{m-1}(1-\phi\circ G^{jq})
\]
vanish near $Z$ by invariance. This test lies in $[0,1]$ but has
value $m\mu_P(\phi)$, contrary to \eqref{eq:total-area} for large $m$.
Choose nested relatively compact open sets meeting $Z$ with diameters
tending to zero, each next closure inside the preceding set and its
inverse image under
$G^{n_j}$ for some $n_j>j$. Their common limit $x$ lies in $Z$, hence
on $H^+$, with $x_j=G^{n_j}x\to x$.

Express $dG^{n_j}_x$ in convergent Lorentz frames at the source and
target. A bounded subsequence would have an invertible Lorentz limit.
Equivariance of exponential coordinates would then carry a fixed nearby
point strictly to the timelike past of $x$ in $\D$ to a sequence
converging to another interior point of that past. This contradicts
properness. Passing to a subsequence and using spatial rotations on
both sides we can therefore write
\[
L_j\mapsto\lambda_j^{-1}L'_j,\qquad
 K_j\mapsto\lambda_j K'_j,\qquad
 e_{ij}\mapsto e'_{ij},\quad i=1,2,\qquad \lambda_j\to\infty .
\]
The two null frames converge, their null vectors are future directed
with mutual inner product $-1$, and the two screen vectors are
orthonormal. This is the boost decomposition in the Lorentz plane of
the two time axes, with compact rotation factors. The exponential
boxes can have uniform size. Exponential equivariance is exact whenever
a vector and its image lie in their respective boxes.

Suppress subscripts for the limiting frames. The smooth surface
\[
W=\{\exp_x(kK'+\xi^i e'_i)\}
\]
in the target box has only a positive definite $d\xi^i d\xi^m$ block
in its induced metric, independent of $k$. Indeed apply the inverse
isometry to the corresponding exponential graphs based at $x_j$.
The source parameters are $(k/\lambda_j,\xi)$, so every coefficient
involving $dk$ vanishes in the limit and the other coefficients are
evaluated at $(0,\xi)$. The screen block is positive after shrinking
the box. Thus $W$ is null, with vanishing null second fundamental form.

No point of $W$ close to the center belongs to $\D$. If a fixed
parameter gave such a point, the corresponding points at $x_j$ would
be in a common interior compact set and could all reach the fixed
timelike line by one fixed time. Their inverse translates converge
to the source exponential point of parameters $(0,\xi)$, still in
$I^+(\Ae)$ by the size of the box. These translates are chronologically
above a fixed event on the line, yet can reach arbitrarily early events
of that line, a contradiction. Since the box lies in $I^+(\Ae)$,
$\D$ is the side $u<b(x)$. The graph $u=w(x)$ of $W$ is therefore a
smooth upper support touching at the center.

\subsection{Elliptic comparison}

In any such graph box on $H^+$ take a base test $\psi$ in a smaller
disk and put $\phi=\chi\psi$ with a nonnegative cutoff $\chi$ equal
to one near the graph over its support. By \eqref{eq:flux-form}
and \eqref{eq:total-area},
\[
 \begin{aligned}
 \langle\mathcal P(b),\psi\rangle&=\mu_P(\phi),\qquad
 \mathcal P(b)=\partial_i\big(A^{ij}(x,b)b_j+C^i(x,b)\big)\ge0,\\
 A^{ij}&=\sqrt{|\det g|}\,g^{ij},\qquad C^i=-\sqrt{|\det g|}\,g^{iu}.
 \end{aligned}
\]
Indeed on the graph $d\phi=\partial_i\psi\,dx^i$. The annihilator of
the timelike vertical is spacelike, so $A$ is uniformly positive on
smaller boxes.

On a smooth null graph the null normal generates geodesics up to
reparametrization. For a defining function $r$,
$\nabla_{\nabla r}\nabla r=\tfrac12\nabla(g^{-1}(dr,dr))$ is normal
there. In local affine generator coordinates the same volume calculation
as in \eqref{eq:area-variation} gives the integral of the area ratio
times the generator derivative of the test. Thus the full distribution
vanishes locally exactly for zero expansion, by integration by parts.
In particular $\mathcal P(w)=0$ for the upper support at $x$.
The nonnegative difference $v=w-b$ satisfies
\[
 \partial_i(A^{ij}(x,b)v_j+c^i v)\le0,\qquad
 c^i=\int_0^1(\partial_u A^{ij}\,w_j+\partial_u C^i)(x,b+\tau v)\,d\tau .
\]
Here $c$ is locally bounded. The bounded supersolution estimate of
\secref{app:positive}, with $cv$ kept inside the divergence, gives
local vanishing by continuity and contact. Thus $\mu_P$ vanishes
near $x$, contradicting $x\in Z$. Hence $\mu_P=0$ on $U$.

Now $\mathcal P(b)=0$ in every box. The graph estimate of
\secref{app:graph} applies with flux $A(x,z)p+C(x,z)$ and zero
source, since the slopes are bounded and the derivative in $p$ is
uniformly positive. Thus $b$ is smooth. Put $r=u-b(x)$ and test with
$r\chi\psi$ instead. Equation~\eqref{eq:flux-form} gives
\[
 0=\int\big[\sqrt{|\det g|}\,g^{-1}(dr,dr)\big]_{u=b(x)}\psi\,dx .
\]
So the graph is null, and its expansion is zero as just shown.
Locally along the affine generators the null second form
$\mathsf S=J'J^{-1}$ in a parallel screen frame is symmetric by normality.
Differentiating its zero trace and using the Jacobi equation gives
$0=-\tr(\mathsf S^2)-\Ric(k,k)$, so both terms vanish.
Both tangential Maxwell contractions vanish since by \eqref{eq:em}
$\Ric(k,k)$ is twice the squared screen norm of $\iota_k F$ and
duality preserves it. Reverse the time orientation and $T$ for
$H^-$. This proves Proposition~\ref{prop:boundary}. \hfill$\square$

\section{Exterior wedges at the intersection of the horizons}\label{sec:wedges}

Only boundary points approached from the exterior are relevant. In this
and the next few sections abbreviate $\D$ by $D$. At
$o\in\mathcal H^+\cap\mathcal H^-\cap\overline D$, write the two
achronal boundaries in a timelike graph box as $u=h_\pm(x)$, with
$h_\pm(0)=0$. The past $I^-(\Ae)$ is below $h_+$ and the future
$I^+(\Ae)$ above $h_-$. Put
\[
d=h_+-h_-,\qquad W=\{d>0\}.
\]
Then $D$ is given by $x\in W$, $h_-<u<h_+$. Over $W$ both graphs are
smooth and totally geodesic by Proposition~\ref{prop:boundary}.

\begin{lemma}\label{lem:wedge}
At each such point the exterior has one or two local sides. Each is a
smooth quadrant between transverse null sheets meeting along a spacelike
totally geodesic two-surface. If two sides occur, their corner surfaces
coincide locally.
\end{lemma}

\begin{proof}
For either graph $h$ let $X_i=\partial_i+h_i\partial_u$. Tangency of
$\nabla_{X_i}X_j$ gives
\begin{equation}\label{eq:hessian-graph}
h_{ij}=-(du-h_a dx^a)\big(\Gamma(X_i,X_j)\big)=G_{ij}(x,h,Dh),
\end{equation}
where $\Gamma$ denotes the bilinear Christoffel term. Since the spatial
gradients are bounded, $G$ and its derivatives are bounded on the range
in question. In particular,
\begin{equation}\label{eq:sheet-bound}
|D^2h_\pm|\le C,\qquad |D^2d|\le C(|d|+|Dd|) .
\end{equation}

\paragraph{A uniform angle.}
For $x\in W$ near the origin put $m=d(x)+|Dd(x)|$. Along any unit
straight ray from $x$ remaining in $W$ for a short distance, Gronwall's
inequality applied to \eqref{eq:sheet-bound} gives
\begin{equation}\label{eq:taylor-gap}
d(x+se)=d(x)+s\,Dd(x)\cdot e+O(ms^2),\qquad
 |Dd(x+se)-Dd(x)|\le Cms .
\end{equation}
If $|Dd(x)|\ge d(x)$, rays satisfying
$Dd(x)\cdot e\ge |Dd(x)|/2$ remain in $W$ for a uniform length. The
expansion at a first exit would still be positive. If $|Dd(x)|<d(x)$,
the same holds in a whole ball. There can be no sequence approaching
the origin with $m\to0$. Otherwise pass to a subsequence of convergent
cone directions. A fixed small ball in the common cone would be in
$W$, but \eqref{eq:taylor-gap} would give $d=0$ there. Since $d(0)=0$,
$|Dd|$ is bounded away from zero in $W$ near the origin.

\paragraph{The number of sides.}
Take any limiting pair $(p_+,p_-)$ of gradients $Dh_\pm$ at the origin
and put $n=p_+-p_-\ne0$. If the difference vectors for two limiting
pairs are not oppositely parallel, there is a direction $e$ with
positive inner product with both. The estimate \eqref{eq:taylor-gap} on
slightly smaller fixed cones gives common interior points, for instance
$se$ for each sufficiently small fixed $s$ and sufficiently far along
the two sequences. Equation~\eqref{eq:sheet-bound} along the segments shows that
the limiting pairs differ by at most $Cs$. Sending $s$ to zero makes
them identical. Thus there are at most two pairs, with opposite directions
of the gap gradient if distinct.

Choose the spatial $z$-axis along the first $n$ and write $y$ for the
other coordinates. In a smaller box all gradient pairs lie near one of
the limiting pairs and the choice is constant on every connected piece.
For the first choice $d_z\ge c>0$ and for the second $d_z\le-c$.
The first region extends vertically to the top of the box and the second
to the bottom. By the cone property the first, when present, covers
the whole top in a sufficiently narrow box. It starts at $z=0$ on
the central axis, since small positive axis points lie inside the cones.
As $d(y,0)\le C|y|$, the first region cannot cover a full vertical line
after further narrowing. It has the form $z>a(y)$ with $d(y,a(y))=0$.
For $a(y)<a(y')$, compare the values of $d$ at $(y,a(y'))$ and
$(y',a(y'))$ to obtain a Lipschitz bound for $a$. The lower side has
the reversed description.

Two nearby points in a one-sided Lipschitz region can be joined inside
by a polygonal path of length bounded by a constant times their distance,
by moving inward, translating and returning. Thus \eqref{eq:sheet-bound} extends
the first derivatives Lipschitz continuously to the closed side. Equation
\eqref{eq:hessian-graph} then extends all derivatives successively. The edge graph
is smooth as well. On a smaller transverse disk take $d=\epsilon>0$,
use the implicit differentiation formulas and the lower bound for
$|d_z|$, and pass to $\epsilon\downarrow0$ in every derivative.
The limiting null normals are distinct. Their intersection is spacelike
and is totally geodesic because covariant differentiation of tangent
fields is tangent to both sheets. Exponentiation of the outward null
normals from the corner gives the two null axes of the quadrant.

If both sides occur, write them as $z>a_1(y)$ and $z<a_2(y)$.
Disjointness gives $a_1\ge a_2$ with equality at zero, so their first
derivatives agree there. The original Lipschitz graph gives for the
corner times $u_i(y)=h_+(y,a_i(y))$ the bound
$|u_1-u_2|\le C|a_1-a_2|$. Hence $Du_1(0)=Du_2(0)$. Both corner
surfaces have the same spacetime tangent plane $E$ and are totally
geodesic. Both are therefore locally $\exp_o(E)$.
\end{proof}

\subsection{Separating the exterior sides}\label{sec:sides}

In $\overline D$ give each boundary point one label for each local
connected exterior side accumulating there. Denote the resulting space
by $\widehat D$. Use a single closed wedge for each corner label and a
closed half-space at an ordinary sheet. Shrinking a box at an edge
point preserves each individual side, so the labels are independent of
the box and chart transitions are restrictions of ambient transitions.
Distinct base points are separated by ambient open sets. Distinct labels
of the same point are separated by the disjoint wedges with their own
boundary labels. This gives a Hausdorff smooth manifold with corners.
It is second countable by a countable ambient covering with finitely
many sheets per box.

The projection $\widehat D\to\overline D$ is proper, since a smaller
closed box has preimage covered by at most two compact closed sides.
Its interior is $D$, and the stationary action lifts uniquely. We will
use this separated closure for compactness and local horizon arguments.
When an ambient neighborhood is needed we use the thickening constructed
in \sect{sec:thicken}.

\section{Excluding additional initial ends from the exterior}\label{sec:additional-ends}

\begin{proposition}\label{prop:noother}
For each asymptotically flat end $E$ of $S$ other than the distinguished
one, the coordinate radius on $S_0\cap E$ is bounded. Consequently
the closure of $S_0$ after truncation of the distinguished end is compact.
\end{proposition}

Take a tail of $E$ disjoint from the chosen end. We have
\eqref{eq:af} with $K(V,W)=g(\nabla_V n,W)$. The proof must allow $T$
to be spacelike on $E$ and $S_0$ to occupy only part of the tail.

\subsection{Arrival times and finite planar projections}

Use the sphere $B$ and translates $B_t$ on the \emph{distinguished}
end from \sect{sec:lift}, with both inward null expansions, future and
past, strictly negative. Acausality excludes $S_0\cap E$ from the outer
tube, since every orbit in it is timelike and already meets the
distinguished end of $S$. For $x\in D$ set
\[
a(x)=\inf\{t:x\ll B_t\},\qquad
 b(x)=-\sup\{t:B_t\ll x\}.
\]
A chronological relation with a set means a relation with at least one
point of the set. The functions are finite and continuous, and causal
curves realize the endpoint times. Indeed a fixed timelike stationary
line communicates with every point of the sphere at uniformly bounded
time cost. Unboundedness of an endpoint would thus produce a closed
timelike curve using the two-way communication of $x$ with this line.
Openness of chronology, compactness of the sphere and closedness of
the causal relation give continuity and attainment. The set
$\{a\le t,\ b\le t\}$ is closed in the compact diamond
$J^+(B_{-t})\cap J^-(B_t)$ in $D$.

Fix $r_0$ large in $E$ and use its end coordinates in defining
\[
 \Omega=S_0\cap\{r>r_0\},\qquad
 K_t=S_0\cap\{r\ge r_0\}\cap\{a\le t,\ b\le t\}.
\]
The compact diamond and closedness of the truncated tail in $S_0$
make $K_t$ compact. Its Euclidean boundary lies in the initial sphere
and the two level sets $a=t$, $b=t$. For a Euclidean unit vector $e$
let $\pi_e$ be orthogonal projection onto $e^\perp$.

At $a=t$ an inward past normal from $B_t$ reaches the point along
the boundary of $I^-(B_t)$. Each ray in $D$ hits $S_0$ at most once
by acausality. Transversality to the spacelike slice gives a smooth
intersection map on its open domain of sphere parameters by solving
for the affine time, even if the screen differential is singular.
Restrict measurably to hits in this truncated tail with $a=t$.
Differentiating the hitting time adds only a multiple of the null
tangent to each variation, so the induced area ratio is $A\le1$
from \sect{sec:horizons}, including any final point. Uniform metric
comparison on the tail bounds the Jacobian after $\pi_e$ by a fixed
constant. The regular pieces and critical image estimate of
\sect{sec:screen} in dimension two now give projected area at most
$C|B|$, allowing multiplicities. Reverse time for $b=t$ and $B_{-t}$.

Every line meeting $K_t$ has a last point in it, so
$\pi_e K_t=\pi_e\partial K_t$. These compact projections increase
with $t$ and $\Omega\subset\bigcup_{m=1}^\infty K_m$. Therefore
\begin{equation}\label{eq:open-projection}
 |\pi_e\Omega|\le\lim_{m\to\infty}|\pi_e K_m|
 \le \pi r_0^2+2C|B|<\infty .
\end{equation}
This finite area bound allows an unbounded thin region. To rule it
out we will lift planar segments from escaping boundary points, producing
disks of fixed radius in a single projection. For an escaping sequence $x_j$, first take a subsequence with
$x_j/|x_j|\to d$. Whenever the projection direction may be chosen
in an open cap, fix one $e$ in that cap with $e\ne\pm d$. Then
$|\pi_e x_j|/|x_j|\to\sqrt{1-(d\cdot e)^2}>0$. Disks of a fixed
positive radius about those projected centers cannot all lie in
$\pi_e\Omega$, since its area outside large disks tends to zero.

Suppose henceforth that $\Omega$ is unbounded. Its relative boundary
in the open tail must then be unbounded. Otherwise $\Omega$ fills a
connected remote tail, contrary to \eqref{eq:open-projection}.

\subsection{Boundary labels and lifting planar paths}\label{sec:labelarea}

Take the closure of $S_0$ in $\widehat D$. Let $\mathcal C$ be the part of
its boundary lying over points of $S$ in the open tail $r>r_0$, and
write $i:\mathcal C\to S$ for the projection. At a corner retain both labels if $S_0$ approaches from both wedges.
At a point on a single sheet, the spacelike slice meets it transversely.
At a corner normalize the two future null directions by
$-g(n,L)=1$ and write them as $n+v_+$ and $n+v_-$, where the sign
denotes the horizon sheet and $v_+\ne v_-$. The inward unit normals
of the two constraints in $S$ are $v_+$ and $-v_-$. Their sum is
strictly inward for both constraints. Thus the boundary of this side
is locally the maximum of two smooth graphs, or a single graph when
only one constraint is active. The open side is locally connected, so
a sequence in $S_0$ approaching it puts the entire small local side
in $S_0$. Open sides are disjoint although boundary images may coincide.
The image $i(\mathcal C)$ is precisely the relative boundary of
$\Omega$ in the open tail. Indeed $S_0$ is relatively closed in $D$
and approaching sequences lift with convergent subsequences by properness
of the separated projection. This also makes the labels over every
closed radial annulus $r_0<r_1\le r\le r_2$ compact. A label is a corner
when both sheets meet there, even if the slice only touches one of
them. These labels form a closed subset by the local wedge description.

Use generator labels to equip $\mathcal C$ with a smooth structure and
a screen metric $q$. On a single sheet project along generators to a
local cut. At a corner project both sheets to their common corner
surface. To see the graph property there, take outward null axis
coordinates $A,B$ so that the exterior has $A,B>0$, with corner
coordinates $y$. The slice can locally be written as
\[
(A-B)/2=f((A+B)/2,y),\qquad |f_1|<1 .
\]
For fixed $y$ both axis coordinates increase strictly with their sum.
The boundary occurs where both first become nonnegative. Its position
is locally Lipschitz, with smooth inverse label maps on the separate
pieces. Transitions are smooth projections along generators, with
the same label on both sheets at the corner. Total geodesicity preserves
the screen metric, so $q$ is smooth.

For the estimates on this end we measure path length in the Euclidean
coordinates of $S$. Suppose all active inward $h$-unit normals at a
label pair with $e$ in the metric $h$ by at least $a_0>0$. Each
constraint is locally a graph over $e^\perp$ by the implicit function
theorem, with slope bounded in terms of $a_0$ and the uniform metric
comparison after shrinking the chart. For two constraints take the
maximum. Thus $\pi_e\circ i$ has a local inverse on this side whose
spatial part is Lipschitz with a uniform constant $C(a_0)$. Its domain
lies in $\pi_e\Omega$, since a short positive $e$-segment enters the
chosen open side.

Lift a planar segment by these inverse charts as long as this bound
persists. By subdivision the spatial length on any compact subinterval
is at most $C(a_0)$ times the planar length. At a finite stopping time
away from the truncation there is a single spatial limit. The cluster
labels form a connected set, the nested intersection of the compact
connected closures of terminal subarcs over a closed annulus. The fiber
has at most two labels, so the lift converges to one of them. If the
graph condition holds there, its local inverse continues the lift.
Local uniqueness and Hausdorff separation ensure agreement on overlaps.
This argument needs no uniform chart size.

On an ordinary sheet write $n+v$ for the normalized future null direction.
For a tangent vector $W$ to its cut, total geodesicity and $|v|_h=1$
give
\begin{equation}\label{eq:normal-derivative}
 \nabla^h_Wv=-K^\sharp(W)+K(W,v)v .
\end{equation}
Indeed pairing with any vector tangent to the cut gives the negative
of its $K$-pairing with $W$. By \eqref{eq:af} the coordinate derivative
of $v$ is $O(r^{-1-\alpha})$ per unit Euclidean length, including the
Christoffel terms.

\subsection{A spacelike translational limit is impossible}

Apply \sect{sec:KID} on $E$. If $L_\infty=0$ and
$T_\infty=N_\infty n+Y_\infty$ were strictly spacelike, choose three
linearly independent Euclidean unit vectors $v$ with
\[
Y_\infty\cdot v>|N_\infty| .
\]
For each such direction and all sufficiently large $|c|$ the plane
$v\cdot x=c$ lies in the end coordinates. Its intersection $\Pi_c$ with
$S_0$ is a closed submanifold without boundary in $S_0$. If $\nu$ is
its unit normal in $S$ toward increasing $v\cdot x$, then
\[
g(T,\nu)>|g(T,n)|,
\]
so the three-plane spanned by $T$ and $T\Pi_c$ is strictly spacelike.

Suppose $\Pi_c$ is nonempty. Both $a$ and $b$ are positive there by
attainment and acausality of $S$. For example $a\le0$ would give a
causal connection to $B_0$ by following the orbit forward if necessary.
A sublevel of $a+b$ on $\Pi_c$ is therefore closed in a compact joint
sublevel. Take a minimum $p$. Since translation by $s$ changes $a,b$
by $s,-s$, their sum is stationary. The map
$(s,z)\mapsto\varphi_s z$ on $\R\times\Pi_c$ parametrizes a spacelike
hypersurface patch near $(0,p)$ by the strict inequality above. No point
$q$ of this patch can satisfy
\[
 B_{-b(p)}\ll q\ll B_{a(p)} .
\]
Openness would strictly decrease both $b$ and $a$, contradicting
minimality on translating $q$ back to $\Pi_c$.

The two attaining rays from $B_{-b(p)}$ to $p$ and from $p$ to
$B_{a(p)}$ are prompt null geodesics normal to their respective spheres.
By the sphere-crossing argument of \sect{sec:lift} each stays on the
inner side between its endpoints. The first starts inward and the last
arrives outward. Both cross the local spacelike patch in the same
sense. A corner at $p$ would allow a short timelike geodesic between
nearby points on opposite sides in a convex normal neighborhood. Its
crossing point would satisfy the excluded relations by push-up. Hence
the rays join to a single affinely reparametrized null geodesic.
The negative index trace and the variation in \sect{sec:lift} use only
the endpoint normalities and expansion signs, also valid here for two
sections of the same tube. They give arbitrarily close future timelike
curves between the same spheres. Each sufficiently close curve crosses
the patch between the two nearby parameter values, again a contradiction.
Thus all these planes miss $S_0$. Boundedness in three independent
linear coordinates contradicts unboundedness of $\Omega$.

\subsection{Normal pairings at the boundary}

Let $U$ be a bounded $C^1$ spatial field with a limit at infinity and
$\partial U=O(r^{-1-\alpha})$ in end coordinates. Suppose
$f=h(U,\nu)$ has the same value for all active inward unit normals
$\nu$ at each boundary label. We claim that $f\to0$ on distant labels.

Indeed, on each cut $f$ has derivative $O(r^{-1-\alpha})$ by
\eqref{eq:normal-derivative}, up to corners by total geodesicity.
Thus on a sufficiently small chart its variation along a lifted path
is bounded by $Cr^{-1-\alpha}$ times the spatial length. To see this,
shrink each smooth cut graph about the label, extending across its edge
by smoothness. Its pairing is Lipschitz in spatial distance with that
bound by the derivative at the center and continuity. For endpoints
on different cuts split at any intervening switch, where the two values
agree. Subdivision gives the estimate on compact subarcs regardless of
the number of switches.

If the claim fails, reverse $U$ as needed and take escaping labels with
$f\ge 2a>0$ and a limiting radial direction. For one fixed oblique
$e$ close to $U_\infty/|U_\infty|$, we have $h(e,\nu)\ge a_0>0$
for every active $\nu$ wherever $f\ge a$ far out. Lift the radii
of unit disks about the projected centers. Before $f$ can drop to $a$,
the length is at most $C(a_0)$, precluding such a drop far out.
The lifts therefore continue across the disks, contradicting
\eqref{eq:open-projection}. This proves the claim. There must be
arbitrarily distant corners, since otherwise three constant basis
vectors on a remote tail would all pair to $o(1)$ with unit normals
on the unbounded boundary.

Stationarity preserves the local sides, so at a corner $T$ is tangent
to the totally geodesic intersection surface.
Thus $L=\nabla T$ preserves its tangent and Lorentz normal planes.
Identify skew maps with two-forms and orient the end using $n$ and
the spatial coordinates. For $A\in\{L,*L\}$ we have
\begin{equation}\label{eq:orthogonality}
 g(T,n+v_\pm)=0,\qquad A(n+v_\pm)=\pm b_A(n+v_\pm).
\end{equation}
Indeed in an adapted orthonormal frame $L$ is a sum of the normal
boost and tangent rotation generators with coefficients interchanged
up to signs by $*$.
Pairing with $n$ gives $h(An,v_+)=h(An,-v_-)=b_A$. The claim applies
to $U=An$ by \sect{sec:KID} and \eqref{eq:transport}, so both
coefficients tend to zero.

It follows that $|v_+-v_-|_h\to0$ at distant corners. Otherwise take a
subsequence with distinct limiting directions. The normal planes tend
to the Lorentz plane spanned by the two limiting null lines, so adapted
frames can be chosen convergent. Thus $L_\infty=0$. By \sect{sec:KID}
and \eqref{eq:orthogonality}, $T_\infty$ is then nonzero and orthogonal
to that plane, hence spacelike, contrary to the return-time minimum.

\subsection{Coalescing directions}

In this case $d=|v_+-v_-|_h$ satisfies $0<d<1$ at every sufficiently
distant corner. The two constraints on $S$ have independent normals,
so their common zero set is a smooth curve. In local defining coordinates
the positive quadrant is connected and approached by $S_0$. Hence it
lies in $S_0$ and all adjacent points of the curve retain the chosen
label. The distant corner locus is thus a smooth one-manifold without
boundary relative to this open tail, with metric induced by $h$.

Use arclength $s$, unit tangent $t$ and acceleration $a=\nabla^h_t t$.
Equation~\eqref{eq:normal-derivative} holds up to the curve from each
one-sided cut, with the same sign of $K$ for both future normals.
Differentiating $h(t,v_\pm)=0$ gives $h(a,v_\pm)=K(t,t)$.
Since $a\perp t$ and the sum and difference of $v_\pm$ are orthogonal,
\[
 a=\frac{2K(t,t)}{|v_++v_-|_h^2}(v_++v_-),\qquad
 (\log d)'=\tfrac12 K(t,v_++v_-).
\]
For the second identity differentiate $d^2=2-2h(v_+,v_-)$ using
\eqref{eq:normal-derivative}. As $|v_++v_-|_h^2=4-d^2>3$,
both $|a|_h$ and $|(\log d)'|$ are $O(r^{-1-\alpha})$.

At a sufficiently distant corner of radius $R$ choose the direction
with $(r^2)'(0)\ge0$. In Cartesian coordinates $|x'|^2=1+O(r^{-\alpha})$
and $x''=O(r^{-1-\alpha})$. Hence $(r^2)''=2+O(r^{-\alpha})\ge1$
and $r(s)^2\ge R^2+s^2/2$ for forward arclength. The curve stays in
the open tail. A finite maximal parameter would keep its unit tangents
over a compact set of corner labels by the speed bound and annular
compactness. The arclength flow on this smooth curve then extends it.
Consequently
\[
 \left|\log\frac{d(s)}{d(0)}\right|
 \le C\int_0^\infty(R^2+\sigma^2/2)^{-(1+\alpha)/2}\,\dd\sigma
 \le C_\alpha R^{-\alpha}.
\]
Thus $d$ stays bounded away from zero along an escaping curve, contrary
to coalescence. Applying the argument to each other end proves
Proposition~\ref{prop:noother}.\nobreak\hfill$\square$

\section{Compact invariant sets of null generators}\label{sec:generators}

Set $\Lambda=\overline{S_0}^{\,\widehat D}\setminus S_0$, which is
compact by Proposition~\ref{prop:noother}. A nonempty compact set
invariant under the generator flow is \emph{minimal} if it contains no
smaller nonempty closed invariant set.

\begin{proposition}\label{prop:minimal}
Neither $\Lambda\cap H^+$ nor $\Lambda\cap H^-$ contains a nonempty
compact set invariant under the two-sided flow of a smooth nonvanishing
generator field.
\end{proposition}

\subsection{A tube along one generator}

Consider $H^+$ and suppose $A\subset\Lambda\cap H^+$ is such a set.
Time reversal with $T$ reversed treats $H^-$. The ordinary sheet has
one exterior side near $A$. Normalize a smooth future generator $L$
by pairing with a timelike observer. Positive smooth rescaling preserves
invariance on $A$ by compactness, so an orbit $\gamma(s)$ in $A$
exists for all $s\in\R$.

On any ordinary sheet patch, total geodesicity and metric compatibility
imply that the connection restricts to the sheet and preserves its
null radical. Thus $\nabla_Z L=\eta(Z)L$ for all tangent $Z$, and
$\eta$ changes by $\dd f$ under $L\mapsto e^fL$. We have
\begin{equation}\label{eq:eta}
 \iota_L\dd\eta=0 .
\end{equation}
Indeed $R(Y,Z)L=\dd\eta(Y,Z)L$ for tangent $Y,Z$. Trace
$Y\mapsto R(Y,Z)L$ in a null pair $L,N$, $g(L,N)=1$, and an
orthonormal spacelike screen. The screen terms vanish and
$g(R(N,Z)L,L)=0$, leaving $\dd\eta(L,Z)$. By
Proposition~\ref{prop:boundary}, $F(L,\cdot)$ is proportional to
$L^\flat$, hence $\Ric(Z,L)=0$ by \eqref{eq:em}. In particular
$R(Y,L)L=0$. Also $R(L,Y)Z$ is radical since for any tangent $W$
its pairing with $W$ is $g(R(Z,W)L,Y)=0$.

Choose a smooth one-form $\lambda$ with $\lambda(L)=1$ near $A$.
Along $\gamma$ evolve an initially orthonormal frame $E_1,E_2$ in
$\ker\lambda$ by
\[
 \nabla_s E_i=-(\nabla_L\lambda)(E_i)L .
\]
This preserves the constraints by differentiation. The data stay in
the compact orthonormal frame bundle of the complement over $A$.
Their evolution is a smooth autonomous equation, so their derivatives
in finitely many charts are uniformly bounded to each fixed order.

For $b=(b^1,b^2)$ in a uniform small disk put
$F_0(s,b)=\exp_{\gamma(s)}(b^iE_i(s))$. These short geodesics stay
on the sheet. Let $K(s,b)$ be the radial parallel transport of
$L(\gamma(s))$ and put $\kappa(s)=\eta(L)(\gamma(s))$. Then
\[
 F_{0,s}=aK,\qquad 0<c\le a\le C,\qquad \nabla_s K=\kappa(s)K .
\]
In fact along $F_0(s,vb)$ write $V$ for its $v$ derivative and $J$
for its $s$ derivative. In $\nabla_v^2J=R(V,J)V$ the initial data
$L,b^i\nabla_sE_i$ are radical. The radical is parallel and invariant
under the curvature term just computed, so uniqueness in the quotient
gives $J$ radical along the geodesic. The coefficient $a$ equals one
at $b=0$, hence has the uniform bounds on a smaller disk by compactness.
Moreover $\nabla_v\nabla_s K=R(V,J)K=0$ since $J,K$ are radical.
This gives the asserted coefficient $\kappa(s)$ independently of $b$.

The two $F_{0,b^i}$ span a uniformly positive plane. Take the unique
null vector $N$ with $g(N,K)=1$, $g(N,F_{0,b^i})=0$. The linear
conditions leave only a multiple of $K$ free and nullity fixes it
smoothly. The vector is transverse and past directed. Define
\[
 \Psi(s,b,r)=\exp_{F_0(s,b)}(rN(s,b)).
\]
On common small widths $|b|\le b_*$, $|r|\le r_*$, with room to
extend, this is a local diffeomorphism with uniformly bounded
differential and inverse differential in an auxiliary metric. At
$b=r=0$ the columns are $L,E_1,E_2,N$. All columns depend smoothly
on the compact frame data and $b,r$, including the $s$ derivative
by the frame equation. The image at $r>0$ lies in $\D$ by the
ordinary one-sided boundary. Since $T$ is tangent to the sheet,
$X=g(T,T)\ge0$ there. Fix the far timelike line used in
\sect{sec:horizons}, where $X=-\chi<0$, and shrink the tube into
$X>-\chi/2$. We will only lift curves by local inverses.

\subsection{Affine time and transverse height}

The $r$-lines are affine null geodesics. Thus $g_{rr}=g_{ri}=0$,
$g_{rs}=a$ exactly, since $\partial_r g_{rj}=\tfrac12\partial_j g_{rr}$
also for $j=s$. At $r=0$,
$\partial_r g_{ss}=2a\,g(\nabla_sN,K)=-2a\kappa(s)$.
With indices $i,j$ for $b$, uniform smoothness gives
\[
 g_{ss}=-2a\kappa r+O(r^2),\qquad g_{si}=O(r),\qquad
 cI\le(g_{ij})\le CI .
\]
Pass to affine time on the central generator and rescale the height,
\[
 P(s)=\exp\left(\int_0^s\kappa(\sigma)\,\dd\sigma\right),\qquad
 t=\int_0^s P(\sigma)\,\dd\sigma,\quad u=r/P(s),\quad
 T_+=\int_0^\infty P(\sigma)\,\dd\sigma .
\]
Since $\dd r=P\,\dd u+\kappa u\,\dd t$, the linear term cancels.
Throughout $0<P(s)u\le r_*$ we have
\[
 g_{uu}=g_{ui}=0,\quad g_{ut}=a,\quad
 |g_{tt}|\le Cu^2,\quad |g_{ti}|\le Cu,\quad cI\le(g_{ij})\le CI .
\]
For finite $T_+$ we show that a future timelike path in $\D$ starting
at $\Psi(0,0,r_0)$ with $r_0>0$ sufficiently small cannot escape the
tube. For infinite $T_+$ we construct a curve on the lifted slice
that is forced to reach $b=0$.

\paragraph{Finite forward affine time.}
If $T_+<\infty$, then $\dd P/\dd t=\kappa$ gives
$P\le M:=1+T_+\|\kappa\|_\infty$ forward. By the communication
property of \sect{sec:horizons}, take a piecewise smooth future
timelike path in $\D$ from $\Psi(0,0,r_0)$ to the fixed line, with
$r_0>0$ small. Lift by local inverses while in the positive tube.
Pairing the velocity with the past null $\partial_r$ shows that $s$
and $t$ increase. Parametrizing by $t$ and absorbing the mixed term
$Cu|\dot b|$ in the timelike inequality gives
\[
 \dot u\le Cu^2-c|\dot b|^2 .
\]
For $Cr_0T_+<1/2$, integration of $(1/u)'\ge-C$ gives $u\le2r_0$.
Thus $r\le2Mr_0$ and
\[
 |b(t)|^2\le T_+\int_0^t|\dot b|^2\,\dd t'
       \le(T_+/c)(r_0+4Cr_0^2T_+).
\]
Take $r_0$ so small that both radii stay below half their widths.
At a terminal parameter of the lift, its increments in the original
variables $(s,b,r)$ are bounded by a constant times the intervening
auxiliary path length by the inverse differential bound. The finite
length therefore gives a finite limit, including finite $s$.
A zero limiting radius would put the path on the sheet. At positive
radius a local inverse continues the lift or places the terminal
event inside the tube. This contradicts separation of the fixed line.

\paragraph{Infinite forward affine time.}
No $\Psi(s,0,r)$ with $0<r\le r_*$ belongs to $S_0$. Otherwise the
transverse null segment would join it to a point of $\Lambda$. On
a short subsegment at the slice endpoint, first variation of squared
separation pairs the variation with a nonzero null covector. Such a
covector cannot annihilate a spacelike hyperplane. Vary the endpoint
in $S_0$ in the sign giving timelike separation and use causal
push-up on the remaining segment. This contradicts achronality of
the ambient closure, which follows by openness of chronology.
The same argument excludes the rays of all limiting frame data over
$A$. After shrinking $b_*$, the preimage of $S_0$ therefore avoids
$r_*/2\le r\le r_*$ for all $s$. Otherwise compactness of frame data
and radii along a sequence $b\to0$ and relative closedness in $\D$
would give a forbidden ray.

Suppose $T_+=\infty$. Take a preimage $(s_0,b_0,r_0)$ of $S_0$
near $(0,0,0)$, using $\gamma(0)\in\Lambda$ on the ordinary side.
We have $0<|b_0|<b_*/2$, $0<r_0<r_*/2$. Set $e=b_0/|b_0|$.
On the smooth preimage take the unique tangent vector
\[
 \partial_t-u e^i\partial_{b^i}+\omega\partial_u .
\]
It depends smoothly on the point since the nonzero null $\partial_u$
is transverse to the spacelike slice. Its square is $2a\omega+O(u^2)$
with no $\omega$ in the remainder. Thus $\dot u=\omega\ge-Cu^2$
along its integral curve. Until contact with $b=0$,
\[
 u(t)\ge\frac{u_0}{1+Cu_0(t-t_0)},\qquad
 b(t)=e\left(|b_0|-\int_{t_0}^t u(\sigma)\,\dd\sigma\right).
\]
The excluded annulus prevents upper escape in $r$. On each finite
$t$ interval, $s(t)$ stays bounded, $P$ is bounded below and hence
$r$ stays positive. Relative closedness in $\D$ makes the preimage
closed in the resulting compact parameter box. Smooth continuation
is therefore possible up to contact, which must occur in finite $t$
by the divergent lower integral. This contradicts the forbidden ray
and completes the proof of Proposition~\ref{prop:minimal}.
\hfill$\square$

\section{A smooth spacelike cut from the closure hypothesis}\label{sec:spacelike-cut}

\begin{proposition}\label{prop:cut}
There exists a connected acausal spacelike hypersurface $S_1$ relatively
closed in $D$, agreeing with the given section on the distinguished tail.
It has compact closure in $\widehat D$ after truncation of that tail.
At each finite edge point it extends locally as a smooth strictly
spacelike graph across the one or two visible horizon sheets. The edge
has finitely many components.
\end{proposition}

The original finite edge $\Lambda$ may have corners or tangencies.
We first obtain a local temporal function, then construct a weak graph
and deform it while preserving the two sides of the section.

\subsection{Causal curves in the compact closure}

Let $K$ be the closure in $\widehat D$ of $S_0$ truncated at a large
sphere. Its ambient image is achronal by openness of chronology.
A nontrivial causal segment in $K$ must lie in $\Lambda$. Otherwise
moving an interior point slightly in the smooth spacelike slice would
produce a timelike relation, using the full original slice even at the
truncation sphere. Such a segment is locally a reparametrized null
geodesic.

If a one-sided causal curve of infinite auxiliary arclength were
imprisoned in $K$, translate finite parameter intervals along its
tail. The smooth null geodesic equation normalized to unit auxiliary
speed and compactness of the direction bundle over $K$ give a nonempty
compact invariant limit set of two-sided orbits projecting into
$\Lambda$. Nested compact invariant subsets have nonempty intersection,
so choose a minimal one. Each half-orbit is dense there since its own
tail limit is nonempty, compact and invariant.

A point of $H^+$ stays in $I^+(\Ae)$ towards the future along this
boundary. If the projection meets that open part, every backward
half-orbit enters it, so the whole projection lies there. The same
holds for $H^-$ by time reversal. A complete null orbit in the
intersection is excluded by the locally spacelike corner surfaces.
On either ordinary sheet the null direction is its radical. The
projection is therefore compact and invariant under the generator
flow, since the speed change is bounded above and below there.
Proposition~\ref{prop:minimal} excludes this last possibility.
Thus $K$ contains no such imprisoned causal curve.

\subsection{A local temporal function with prescribed signs}\label{sec:thicken}

\begin{lemma}\label{lem:temporal}
Let $K'$ be compact and contain no one-sided causal curve of infinite
auxiliary length. Suppose $A_F,A_P$ are disjoint compact subsets of
$K'$ with no future causal curve in $K'$ from $A_F$ to $A_P$.
There is a smooth function $\tau$ near $K'$ whose differential is
strictly positive on every nonzero future causal vector, with $\tau>0$
on $A_F$ and $\tau<0$ on $A_P$. Either set may be empty.
\end{lemma}

\begin{proof}
For the separated closure we use a smooth thickening near the compact
set. Choose a smooth field strictly inward at all incident faces
by a partition of unity. Its short positive flow embeds a neighborhood
of the set into the interior. In corner charts the field extends
smoothly and its forward flow enters and stays inside for short times.
Compactness gives a common time, uniqueness gives injectivity and
restriction to a smaller compact neighborhood gives the embedding.

On this copy in $D$ the original projection to spacetime moves points
only slightly, so it has the form $p\mapsto\exp_p V(p)$ for a smooth
displacement in an auxiliary Riemannian metric, by local inversion
near the diagonal. Around the compact set use the local inverse
flow charts to extend the displacement to open boxes and combine
by a partition of unity. The resulting
projection is still a local diffeomorphism after shrinking, since its
differential on the closed sides is unchanged. Use its pullback metric,
so local causal arcs project to spacetime.
In these boxes the exterior means the embedded interior on the
chosen side.

In a small compact neighborhood $U$ widen the cones slightly so that
all future causal arcs for the wider cones in $U$ have a common length
bound. Also choose disjoint small closed neighborhoods $A_F',A_P'$ with
no such curve from the first to the second. For the first assertion,
failure would give curves of unbounded auxiliary length in shrinking
neighborhoods for cones decreasing to the original ones. Unit auxiliary
speed and diagonal compactness give a limiting causal curve. It cannot
collapse to bounded length. In each smaller time chart the local time
coordinate has derivative bounded below by a positive constant on
auxiliary unit vectors of the wider cones. A finite cover and a Lebesgue
number give a lower length bound on each short parameter interval.
Causality of the limit follows by enclosing nearby cones in constant
convex cones in small boxes and shrinking these enclosures. For the
second assertion the length bound gives a finite limiting segment
contradicting the assumed separation of the two compact sets.

Let $M$ bound auxiliary Riemannian length in $U$ and take $C>2M+2$.
On the interior of $U$ put
\[
 H(x)=\sup_{\gamma(1)=x}
 \left(\operatorname{length}(\gamma)
       +C\,\mathbf 1_{\operatorname{int} A_F'}(\gamma(0))\right),
\]
using constant paths and piecewise smooth future timelike paths for
the wider cones in this open set, timelike up to each segment endpoint.
Then $H$ is bounded and lower
semicontinuous. Indeed the last smooth timelike segment can be
perturbed in $C^1$ to reach any nearby endpoint with the start fixed,
and for constant paths the indicator is lower semicontinuous.
We have $H\le M$ near $A_P$ and $H\ge C$ near $A_F$.
Concatenation gives an increase of at least the length along each
such timelike path.

Average $H(\exp_x v)$ using the auxiliary metric and the same smooth radial
probability density in each tangent space, supported in a uniformly small ball.
This is smooth near $K'$ by the change of variables $y=\exp_x v$.
Along a smooth original future causal arc of auxiliary unit speed,
transport $v$ in parallel. This preserves the density, and the
displaced arc is future timelike for the wider cones with speed at
least $1/2$, by smooth dependence and compactness at $v=0$.
Thus the average has derivative at least $1/2$ along the arc. Every
unit future causal vector starts such an arc, by local orthonormal
frames and reparametrization. Subtract $(C+M)/2$ for the required
signs.
\end{proof}

\subsection{Vertical projection and a weak graph}

The connected, two-sided, relatively closed hypersurface $S_0$
separates the simply connected $D$ into its past side $P$ and future
side $F_0$. A path between its two local sides in the complement would
give a loop crossing once. Such a loop changes sheets in the double
cover formed from two copies of the complement by joining each lower
half-box across $S_0$ to the opposite upper half-box. The charts
agree by coorientation, and a lift of a contractible loop must close.
Every complementary component contacts $S_0$, and neighborhoods
on a given side connect along it. At every intersection
a future causal curve crosses from $P$ to $F_0$.

Apply Lemma~\ref{lem:temporal} to $K$ with both sign sets empty. Call
the temporal coordinate $t$ and take the integral curves of a future
timelike field $Z$ satisfying $Zt=1$ as verticals. These boxes can be
regarded as graph charts over one smooth three-dimensional base. In a
larger relatively compact neighborhood identify points on a common
connected flow segment and restrict the relation to a small neighborhood
of $K$. For pairs of equivalent points tending to $K$, the intervening
time tends to zero. Otherwise a limit in the time parameter would give
a timelike segment joining two points of $K$, impossible by achronality
of its projection. We may thus arrange that equivalent points lie on a
short segment in a common larger flow box. This makes the relation
relatively closed by taking limits of the short flow times. Saturations
of open sets are open. The resulting local quotient is Hausdorff with
smooth coordinates on small transversals. The coordinate $t$ supplies
the height, and $K$ projects homeomorphically onto its compact image.

Near this image use the part of the base visible from the chosen exterior
side. At an interior or single-sheet point the base is open. At a corner
it is the smooth one-sided region $h_+\ge h_-$ of the selected wedge.
Consider just the local open vertical interval in $D$. Define a height
$s(y)$ by the following rule.
\begin{itemize}
\item If $S_0$ crosses the interval, take the crossing height.
\item If the whole interval lies in $P$, use its upper endpoint $h_+$.
If it lies in $F_0$, use the lower endpoint $h_-$.
\item At a collapsed interval use the common endpoint.
\end{itemize}
Near a future edge point the bottom of the box can always be chosen in
$P$. A point strictly below the center on the same vertical is in $D$,
is approached from $P$ by the definition of $\Lambda$, and cannot be
on $S_0$ by achronality. Reverse time near a past edge. At an interior
point use the original graph. Uniqueness of crossing and the side
description show that these graph germs agree on overlaps. A finite
cover and shrinking near the compact projected set give a single graph.

Continuity follows from openness of the two sides below and above the
graph and the squeeze at a collapsed interval. The graph is locally
Lipschitz and weakly spacelike almost everywhere. On the smooth interior
pieces, timelikeness of the vertical gives a uniform slope bound. Both
endpoint graphs have the same bound. On a small line segment, use the
derivative bound on open pieces of the original slice between contacts,
and the difference bound of a given endpoint graph between its contacts.
Where the endpoints are strictly separated one needs only one type of
contact locally. A finite cover gives the estimate on compact segments.
The one-sided path-length bound near the edge extends it to the base
boundary. On a contact set the weak partial derivatives agree almost
everywhere with those of the endpoint graph by the same restriction
to lines as in \sect{sec:screen}. Elsewhere the interior graph is
strictly spacelike.

\subsection{Strict spacelikeness and smoothing}

Restrict to a small compact neighborhood of the projection of $K$
in the visible base and call the closed graph $\Gamma$. Use a radial
truncation at the distinguished end, leaving an annulus of the original
strictly spacelike graph. Elsewhere the artificial rim is just the
relative frontier of the neighborhood. Its graph misses the separated
closure of $S_0$. Near each such point the visible local exterior is
connected, even at a corner since we use one wedge. It lies entirely
in $P$ or entirely in $F_0$, and the graph is respectively $h_+$ or
$h_-$. These two parts of the rim are compact. Take disjoint closed
neighborhoods $A_P,A_F$ of them in $\Gamma$ with the same properties.
The subscripts denote the side of $S_0$. We will take $\tau<0$ on
$A_P$ to lift the graph above $h_+$, and $\tau>0$ on $A_F$ to lower
it below $h_-$, for a temporal function $\tau$. No smoothness of the artificial rim is needed.

By compactness and continuity, $\Gamma$ can be kept inside the
neighborhood with bounded causal length used above. No future causal
curve in $\Gamma$ joins $A_F$ to $A_P$. Such a curve cannot cross a
strictly spacelike interior graph point, and on a single sheet it must
follow a generator. A future-sheet point remains in $I^+(\Ae)$ toward
the future, and a past-sheet point remains in $I^-(\Ae)$ toward the past.
Thus the intersection set occupies at most one interval of the curve.
It is spacelike, so no nontrivial segment can lie in it. A passage from
the past sheet to the future sheet would have to turn at a corner.

To exclude this turn choose linear coordinates preserving the verticals
with Minkowski metric at the corner and time axis along $Z$. The inward
base normal is proportional to $Dh_+-Dh_-$. The outgoing future ray
and the outgoing past ray both point strictly into the base, since
$Dh_+,Dh_-$ are distinct unit vectors. At small coordinate times
$\pm\epsilon$ from the turn, the spatial displacements are
$\epsilon Dh_++o(\epsilon)$ and $-\epsilon Dh_-+o(\epsilon)$,
respectively. Both lie at least $c\epsilon$ inside the tangent
half-space. The chord lies wholly in the chosen base by smoothness
and has length
\[
\epsilon|Dh_++Dh_-|+o(\epsilon)<(2-c')\epsilon
\]
for some $c'>0$. The spatial weak gradient has norm at most $1+o(1)$.
This bounds the slope along the chord, first for almost every nearby
parallel chord by integration on lines, then by continuity, contradicting
the time difference $2\epsilon$. At the artificial rim perform this
comparison on the larger graph. Near $A_F$ only the past sheet is used and near
$A_P$ only the future sheet, so starting or ending exactly at the
intersection cannot bypass the turn.

Apply Lemma~\ref{lem:temporal} with $K'=\Gamma$ and these two sets.
For large $a$ replace the graph height by
\[
s_\epsilon(y)=s(y)-\epsilon\sinh(a\tau(s(y),y)).
\]
Cut off this change to zero in the strictly spacelike annulus of the
distinguished end. To see the uniform spacelike margin work almost
everywhere with the old conormal $\ell=dt-ds$ using weak derivatives.
At the old graph point the new conormal equals
\[
(1-\epsilon a\cosh(a\tau)\,\partial_t\tau)\ell+
       \epsilon a\cosh(a\tau)\,d\tau .
\]
The first coefficient can be kept above $1/2$, $\ell$ is nonnegative
on the future cone, and $d\tau$ is bounded below on unit future vectors.
The cone change on moving to the new graph costs at most
$C\epsilon|\sinh(a\tau)|$ by smoothness and boundedness of $\ell$.
Taking $a$ large and then $\epsilon$ small gives strict positivity.
The cutoff region already has a strict margin. On the artificial
$P$ rim the graph moves strictly above $h_+$, and on the $F_0$ rim
strictly below $h_-$.

Smooth the height on the base. First apply the deformation on a slightly
larger domain across the artificial rim, so only the natural edge needs
boundary smoothing even where the two rims meet. Convolve in finitely
many charts, translating inward by twice the mollifier radius in
half-space coordinates at the edge. Differentials are averages of nearby
differentials. Continuity of the coefficients and convexity of the dual
future cone preserve a strict margin. The heights converge uniformly,
so derivatives of a partition of unity multiplied by height differences
produce errors tending to zero. Keep the original graph on the fixed
annulus, interpolating in its smooth strictly spacelike part. The result
is smooth and strictly spacelike and preserves the signs at the two
artificial rims.

\subsection{Returning to the open exterior}

Keep the portion of the new graph in $D$ and join back the original
tail. To check acausality let $Y$ be the truncated base. Around $\Gamma$
use the band $|t-s(y)|<\rho$, $y\in Y$, in the separated thickening.
Take the local models and the untruncated base slightly larger first.
Compactness gives a common small $\rho>0$. In this band each vertical
intersection with $D$ is the wedge gap, a one-sided interval, or the
whole interval restricted to the band. On it $t<s(y)$ implies membership
in $P$, and $t>s(y)$ in $F_0$. Over the natural edge there are no
exterior points.

Choose the new height $\tilde s$ with $|\tilde s-s|<\rho/3$ and assign
sides in the band by comparison with $\tilde s$. For $|t-s|>2\rho/3$
these assignments agree with the old ones. Near the artificial
$P$ rim, $\tilde s>h_+$ keeps the entire gap in $P$. Near the
$F_0$ rim, $\tilde s<h_-$ keeps it in $F_0$. Thus no new exterior
graph reaches either rim. On the end annulus the graphs coincide.
The assignments glue on open neighborhoods to the original ones
outside the band.

We have two disjoint open sets in $D$ and a relatively closed common
interface. A future causal curve at any intersection crosses from the
lower side to the upper one. This also holds for Lipschitz causal
curves, since $d(t-\tilde s)$ is bounded below on auxiliary unit future
vectors near the smooth strictly spacelike graph. Two intersections
would require a reverse crossing. Causal convexity of $D$ gives the
same exclusion for ambient causal connections.

Take the component $S_1$ containing the distinguished end. It is closed
in $D$, has compact truncated closure in $\widehat D$, and extends
smoothly at its finite edge. Transversality at a single sheet is
automatic. At a corner put $z=(A+B)/2$ and write the extended spacelike
graph as $(A-B)/2=f(z,y)$ with $|f_z|<1$. For fixed $y$ both $A$ and
$B$ increase strictly. The positive quadrant has one connected local
germ, so taking a component does not create additional edge points.
The edge is a maximum of two smooth graphs, locally Lipschitz with
topological coordinates $y$. Compactness gives finitely many components.
Every extension at a doubly labelled ambient point is understood on
its own side. This proves Proposition~\ref{prop:cut}. \hfill$\square$

\section{The stationary quotient and all its inner ends}\label{sec:quotient}

\begin{proposition}\label{prop:collars}
The inner ends of $Q=D/\R$ correspond bijectively to the components
of the finite edge of $S_1$ in the separated closure. They admit
disjoint embedded stationary collars with spherical generator labels.
Each collar is obtained from a single null sheet or from a smooth
bifurcate quadrant. A quadrant may have a limiting corner absent
from the ambient spacetime.
\end{proposition}

The cut $S_1$ need not be transverse to the stationary field.
We first prove a degree formula for its projection, and construct
collar immersions using generator labels. Counting the branches of
their transverse reference cuts by integration will give injectivity.

\subsection{A stationary time and the orbit projection}\label{sec:time}

Write $\pi:D\to Q$ for the orbit projection. The free proper action
gives a smooth product $D=\R\times Q$. Indeed the orbit relation
is closed by properness and the projection is open, so the quotient
is Hausdorff and second countable. Small transverse disks meet each
orbit at most once. Otherwise pairs on disks shrinking to a point
would be related by bounded translations, whose limits are zero by
freeness, contradicting the flow box. The saturations are therefore
product charts with smooth transitions. Their local times with
$Tt=1$ combine by a partition of unity on $Q$ to give a global
affine time and hence a smooth section. The product and
Proposition~\ref{prop:boundary} give simple connectivity of $Q$.

For general results on smooth time functions see \cite{BS}.
Here we first need a stationary temporal function only over a
neighborhood of an arbitrary compact subset of $Q$. Its lift $K$
by the section satisfies $\gamma(-a)\ll K\ll\gamma(a)$ for some
$a>0$ on a fixed stationary end line by \sect{sec:horizons}.
For $H>a$ we have
$\varphi_{-H}K\ll\gamma(0)\ll\varphi_HK$, so no future causal
arc joins the latter translate to the former.
The compact tube $\varphi_{[-H,H]}K$ in $D$ has the causal length
bound of \sect{sec:lift}. By Lemma~\ref{lem:temporal} and rescaling
there is a temporal function $v$ near it with $v<-1$ on
$\varphi_{-H}K$ and $v>1$ on $\varphi_HK$. For a smooth
nondecreasing $\zeta$, zero through $-1$, one from $1$ on and with
positive derivative in between, put near $K$
\begin{equation}\label{eq:time}
 u_0(x)=\int_{-H}^H\zeta(v(\varphi_s x))\,ds .
\end{equation}
The endpoint difference gives $Tu_0=1$. Its differential integrates
consistently oriented timelike covectors with nonnegative weight,
positive on an interval by the endpoint values. Extend the section
values by $u_0(\varphi_s x)=u_0(x)+s$ along the entire orbits.
This keeps the differential on the section since its value on $T$
is unchanged. Stationary isometries then preserve temporality.

The projection $\pi|_{S_1}:S_1\to Q$ is proper. Cover a quotient
compact set by finitely many local sections with compact lifts. The
lifts are strictly between two fixed times on the end line. Unbounded
time displacements of representatives in $S_1$ would put them in
timelike relation to a fixed point of $S_1$ on this line. Relative
closedness now gives properness. Orient $S_1$ using the future normal
and $Q$ using $T$. Each sufficiently distant stationary orbit meets
$S_1$ transversely once with positive sign and cannot meet it again
by acausality. Consequently near each point of $Q$, for every smooth
top form $\omega$ compactly supported in a sufficiently small neighborhood,
\begin{equation}\label{eq:degree-one}
 \int_{S_1}\pi^*\omega=\int_Q\omega .
\end{equation}
Indeed move a distant point to the given point by a compactly supported
isotopy, using cut-off translations along a finite chain of coordinate
balls in the connected quotient. For sufficiently small support the
final pullback is supported in the distant patch with a single positive
branch. Pulling $\omega$ back along the isotopy preserves both integrals
by Stokes' theorem. The form is closed and the supports stay in fixed
compact sets by properness.

\subsection{Generator labels and the induced flow}

For a connected component of the finite edge write $C$ for the compact
surface of generator labels and $q(y)$ for its actual point in
$\widehat D$. Use the atlas of \sect{sec:labelarea}, projecting on an
ordinary sheet along generators and at an intersection to the common
corner. Denote the outward null axes by $A,B$, future and past directed
respectively. Total geodesicity makes the screen metric $\gamma_C$
smooth across changes of sheet. Denote the closed set of corner labels
by $C_0$ and the open single-sheet sets by $C_+,C_-$. Projection of
$T$ along generators defines a smooth Killing field $Y$ on $C$.
In a corner chart this is its restriction to the intersection surface.
These definitions agree since stationarity preserves sheets, generators
and intersections. Compactness gives a complete isometric flow $P_s$
on $C$. The embedded image of $q$ need not be invariant.

Two identifications will be used repeatedly. Along a finite path of
labels $P_s y$ on one sheet, $\varphi_{-s}q(P_s y)$ moves on the original
generator. In a generator flow box the two transverse velocities cancel,
and a finite chain of boxes gives continuation. At a corner both axes
receive the same intersection label.

Next, if $p\in S_1$ is a fixed point of the chosen end section, $q(C)$
avoids $I^\pm(p)$ by acausality, causal convexity and passage to the limit.
Every compact subset of $q(C_+)$ is eventually translated into $I^+(p)$,
and the reversed assertion holds for $q(C_-)$. On a common future
generator such a translate must be strictly later than the original
cut. Moreover no two original future edge points, even coincident ones,
can be joined by a generator segment of positive length. At its initial
point the future null tangent $k$ and an inward tangent $W$ to the
extended section satisfy $g(k,W)>0$ since the exterior is on the past
side of the sheet. Moving the initial point slightly into the graph
along $W$ makes a fixed nearby forward point of the ray chronologically
later, by first variation of squared geodesic distance. Append the
remaining null segment and move the endpoint slightly into the graph.
This contradicts acausality. The same reasoning applies with time
reversed. It prevents periodic ambiguity of affine coordinates on
these rays.

\subsection{An edge carried by one sheet}\label{sec:onesheet}

Suppose $C=C_+$. On each generator use a future affine coordinate
$\ell$ starting at the given cut, with smooth initial scale. Put
\[
 \mathscr F(s,y)=\varphi_s(q(P_{-s}y)),\qquad
 \ell(s,y)=\text{affine position of }\mathscr F(s,y).
\]
There is a common constant $A_0$ such that
$\ell(s_2,y)>\ell(s_1,y)$ whenever $s_2-s_1>A_0$. Translate both
points back by $s_1$ and use the preceding comparison and compactness.
Finite chains of flow boxes give smooth dependence. The range $I_y$
of $\ell(\cdot,y)$ is an open interval, since each attained value has
both larger and smaller attained values.

The set of pairs $(\ell,y)$ with $\ell\in I_y$ is open. Indeed, two
fixed time graphs straddling an attained pair still straddle nearby
pairs, and the intermediate value theorem applies. The geodesic flow
from $q(y)$ defines a local immersion of this abstract sheet. Inner
products of the label Jacobi fields on the screen are constant along
the ray. This construction uses only finite segments. The stationary
action lifts to an action $\widehat\varphi_s$ on this sheet, acting by
$P_s$ on labels and by orientation-preserving affine maps on each line.
This follows from
$\mathscr F(t,y)\mapsto\mathscr F(t+s,P_s y)$, including when the
same affine value is attained for two times.

Take a smooth function $H$ nondecreasing on each affine interval,
strictly increasing near the zero section and equal to zero and one,
respectively, outside a small fixed interval on its two sides. Set
\[
 u(x)=\int_\R[H(\widehat\varphi_s x)-\zeta(s)]\,ds .
\]
The integrand has locally uniformly bounded support. Two fixed time
graphs strictly bracket a small neighborhood of each point. Translate
them, use the common order bound $A_0$, and use the uniform separation
of the graphs at times $\pm(A_0+1)$ from the zero section, choosing
the transition of $H$ within this separation. A change of variables
gives $Tu=1$. Every stationary orbit meets the zero section, and null
tangents are carried to positive multiples of null tangents. Thus $u$
has positive derivative on each generator. It has full range there by
\[
 u(\mathscr F(s,y))=s+u(q(P_{-s}y)).
\]
Finite closed $u$ intervals give compact bands by the same equality.

In coordinates $(u,y)$ on the sheet, $T=\partial_u+Y$. Exponentiate
the outward null vector orthogonal to each $u$-cut with inner product
one against $\partial_u$, using affine parameter $r$. Work first from
the compact $u=0$ cut and translate by $\varphi_s$. This gives a local
isometric immersion of uniform width with invariant $r$. The collar
of $S_1$ has an equation $u=h_0(r,y)$ by strict spacelikeness and
transversality to the future null $\partial_u$ at the edge. Only
bounded $u$ is needed near $q(C)$, where the inverse branches agree
by the generator labels and $q$ is embedded in the separated closure.
Compactness gives a common width. If $C=C_-$ make the construction
with reversed time and $-T$, then return to the original time orientation.

\subsection{A local transport lemma for a periodic null sheet}
\label{sec:jets}

We give a local Gaussian null calculation in the spirit of
\cite[Sections 2--3]{HI}. It applies on a patch of generator labels
before any topological restriction on $C$. In \sect{sec:completion}
a period and a positive boost exponent will let us adjoin a missing
corner. In \sect{sec:collars} we will also need the Taylor coefficients
in the zero exponent case. Here $f$ denotes a Gaussian null coefficient.

\begin{lemma}\label{lem:jets}
Suppose the electrovacuum data in a Gaussian null chart are periodic in
$v$, the sheet $r=0$ is totally geodesic with vanishing tangential
generator contractions of $F,*F$, and
\begin{equation}\label{eq:gnc}
 g=2dv\,dr+rf\,dv^2+2rh_a\,dv\,dy^a+\gamma_{ab}dy^ady^b,\qquad
 f|_{r=0}=-2\kappa
\end{equation}
with constant $\kappa$. Every Taylor coefficient of $g,F$ in $r$ at the
sheet is independent of $v$. If $\kappa>0$, the fields are smooth on a
closed quadrant in the variables $A=e^{\kappa v}$, $B=2r/(\kappa A)$
near $A=B=0$.
\end{lemma}

\begin{proof}
Write $P_n=[P]_n$ for the coefficient of $r^n$ and use dots for
$\partial_v$. For this induction let $E,B,J,X$ be the $vr,ab,ra,va$
components of the closed complex form $\F=F+i*F$.
The null vector
\[
 L=\partial_v-rh^a\partial_a+\tfrac12G\partial_r,\qquad
 G=r^2|h|_\gamma^2-rf
\]
is orthogonal to the cuts with $g(L,\partial_r)=1$. Use the cut
orientation following $(L,\partial_r)$ and put
$Y=\F(L,\cdot)|_{\rm cut}=X-r\iota_{h^\sharp}B+GJ/2$.
In this null pair and an oriented orthonormal cut frame,
$*\F=-i\F$ gives
\[
 *_\gamma J=iJ,\qquad *_\gamma Y=-iY,\qquad
 E+rh^aJ_a=i*_\gamma B .
\]
Indeed, in cut directions $e_2,e_3$ the $r2,L2,Lr$ entries of
$*\F$ are $J(e_3),-Y(e_3),B(e_2,e_3)$, respectively.
Here $X_0=Y_0=0$ and $\dot\gamma_0=0$. The normal connection of
$\partial_v$ has angular part $-h_0/2$, so \eqref{eq:eta} and
constant nonaffinity give $\dot h_0=0$. Closure gives $\dot B_0=0$
and hence $\dot E_0=0$.

Suppose $\gamma,f,h,E,B,X$ are independent of $v$ through order
$m-1$, $J$ through $m-2$, with $m\ge1$. Then
\[
 mX_m=\dot J_{m-1}+d_y E_{m-1},\qquad mB_m=d_yJ_{m-1}
\]
by closure. Thus $m\dot Y_m=(\partial_v+m\kappa)\dot J_{m-1}$.
The two sides lie in opposite eigenspaces of $*_{\gamma_0}$ by
the null frame identities, since $Y_0=0$ removes the unknown
metric coefficient. Thus both vanish. Periodicity gives $\dot J_{m-1}=0$
even for $\kappa=0$ since a periodic derivative has zero mean.
It follows that $\dot X_m=\dot B_m=0$.

Put $P=\dot g$ and use primes for $\partial_r$. Then $P_{r\mu}=0$,
$P_{v\mu}=O(r^{m+1})$ and $P_{ab}=O(r^m)$. Only
$\dot\Gamma^v_{ab}=-P'_{ab}/2$ and
$\dot\Gamma^c_{ra}=\gamma^{cb}P'_{ab}/2+O(r^m)$
can contribute at order $m-1$ among the differentiated connection
coefficients. In the products in $\dot R_{ab}$ they multiply
$\Gamma^\mu_{\mu v},\Gamma^c_{va}$ or $\Gamma^r_{ab}$, all zero
on the sheet. Since $g^{rr}=G$ and $g^{ra}=-rh^a$,
\[
 2\dot\Gamma^r_{ab}=-(\partial_v+2\kappa r\partial_r)P_{ab}
                        +O(r^{m+1}).
\]
Only $\partial_v\dot\Gamma^v_{ab}+\partial_r\dot\Gamma^r_{ab}$
therefore contributes to $[\dot R_{ab}]_{m-1}$, giving
$-m(\partial_v+m\kappa)\dot\gamma_{m,ab}$. At this stage
$\dot J,\dot E=O(r^m)$ and $\dot X,\dot B=O(r^{m+1})$.
Together with $P=O(r^m)$ these suffice for the differentiated
Maxwell stress to be $O(r^m)$.
Periodicity gives $\dot\gamma_m=0$. This improves $P_{ab}$ by one
order, so now every entry of $P$ is $O(r^{m+1})$. For $i\ne r$
\[
 \dot R_{ri}=\partial_r\dot\Gamma^r_{ri}+O(r^m)
            =\tfrac12 P''_{vi}+O(r^m),
\]
since $\Gamma^\mu_{r\mu}=\partial_r\log\sqrt{\det\gamma}$.
Thus $\dot h_m=\dot f_m=0$. The last null frame identity gives
$\dot E_m=0$, completing the induction. Taking real parts for $F$ gives
in particular
\[
\partial_v g,\ \partial_v F=O(r^\infty)
\]
with every fixed order of derivatives uniformly on compact label patches
by periodicity.

If $\kappa>0$, introduce
\[
r=\kappa\rho^2/2,\qquad v=t+\kappa^{-1}\log\rho,
 \qquad A=\rho e^{\kappa t},\quad B=\rho e^{-\kappa t}.
\]
Then $r=\kappa AB/2$, $v=\kappa^{-1}\log A$. With $f=-2\kappa+rf_1^*$
the metric is exactly
\begin{equation}\label{eq:quadrant}
 g=dA\,dB+\tfrac14 B^2 f_1^*\,dA^2+B h_a\,dA\,dy^a+
                   \gamma_{ab}dy^a dy^b .
\end{equation}
Products in a line element are symmetric, so
$g(\partial_A,\partial_B)=1/2$. The factor $dv\wedge dr$ becomes
$dA\wedge dB/2$ and $F_{va}=O(r)$ cancels the pole of $dv$.
Each coefficient is its $v$-period average plus a remainder flat in
$r$. The first part is smooth in $r,y$. Any fixed number of derivatives
of the substituted remainder costs at most finite powers of $A^{-1},B^{-1}$,
absorbed by flatness in $r$. Thus the remainder is flat on the axes.
For auxiliary coordinate extensions one may smoothly extend the average
and extend the remainder by zero across the axes. All uses of the
field equations take place on the exterior quadrant.
\end{proof}

\subsection{Transport of actual intersection points}

Suppose now $C_0\ne\varnothing$. On a small open neighborhood $O$ of
$C_0$ project along the actual null axes to the intersection. Put
\[
U=\bigcup_{s\in\mathbb R}P_s O,\qquad V=C\setminus U .
\]
This projection continues along the flow to a smooth local diffeomorphism
$b:U\to\mathcal H^+\cap\mathcal H^-$ in the separated closure with
$b(P_s y)=\varphi_s b(y)$. To verify this, on a single sheet translate
the points back along the label trajectory. An intersection, when it
exists, is the unique origin of that ray. A future axis point beyond
it is already in $I^+(\Ae)$ and cannot see a second intersection to
the future. The past case follows by reversal. Cover any compact time
interval of a label trajectory by actual corner boxes and single-sheet
boxes and subdivide using a Lebesgue number. In a single-sheet box the
back-translated edge points lie on one generator whose intersection
origin is unique. In a corner box both projections are directly defined
and equivariant. At the common endpoint of two subintervals the two
origins agree. This also accommodates arbitrarily many changes of sheet
in a corner box. Uniqueness gives agreement under a different
continuation to the same label. Distinguish the cut point $q(y)$
from the origin $b(y)$ of the axis. They agree on $C_0$, whereas
for $y\in U\setminus C_0$ the cut lies on an ordinary sheet.
The map $b$ need only be locally injective.

If $U=C$ all intersections are available and we can pass directly to
\sect{sec:boost}. Otherwise we first find a discrete return on the
labels. Its action on the affine parameters will supply the missing
origins in \sect{sec:completion}. Suppose then that
$V\ne\varnothing$. We show that $P_s$ has a common period $P>0$.
An isometry of a connected manifold fixing a point and its tangent
vectors is the identity, first on a normal ball and then by continuation.
Thus a zero of $Y$ suffices, since the differentials there form a
one-parameter group of plane rotations, possibly trivial.

Otherwise join a point of $U$ to a nearest point of $V$ by a minimizing
unit-speed geodesic $\gamma$, starting in $V$. Then
$\operatorname{dist}(\gamma(t),V)=t$. At an interior point
$y=\gamma(t_0)$ the tangent cannot equal $cY_y$. Indeed,
$\gamma(t_0+h)$ and $P_{ch}y$ would be $o(|h|)$ apart, although their
distances to the invariant set $V$ differ by $|h|$. Hence
$(s,t)\mapsto P_s\gamma(t)$ gives local coordinates near $y$ with
distance to $V$ equal to $t$. Compactness and isometry give returns
$P_{s_j}y\to y$, $s_j\to+\infty$, by taking differences of widely
spaced indices in a convergent subsequence of integer iterates.
The distance coordinate forces $P_{s_j}y=P_{\sigma_j}y$ for some
$\sigma_j\to0$. Thus $P_{s_j-\sigma_j}$ fixes $y$ and $Y_y\ne0$.
Its orthogonal differential squares to the identity, so twice this
positive time for large $j$ is a common period.

Write $G=\varphi_P$. It fixes $b(U)$ pointwise and multiplies the two
null normals by $a,a^{-1}$. On each component of $U$, $a$ is constant.
For a future outward null normal $L_+$, the normal connection along the
totally geodesic intersection is given by $\nabla_ZL_+=\eta(Z)L_+$.
Invariance of this connection gives $d\log a=0$. If the component
meets $C_+$, comparison of $G^nq$ with $q$ gives $a>1$ since the
former eventually belongs to $I^+(p)$. On $C_-$ use $G^{-n}$ for the
same conclusion. Every component meets at least one ordinary sheet.
Otherwise its closure in $C$ is in the closed subset $C_0\subset U$,
making that component also closed in $C$, contrary to $V\ne\varnothing$.

\subsection{Completing a corner outside the ambient extension}
\label{sec:completion}

The sets $V_\pm=V\cap C_\pm$ are disjoint compact invariant sets.
On $V_+$ the map $G$ acts on each generator by an orientation-preserving
affine transformation. Large powers advance the cut strictly to the
future, hence so does one iterate. On $V_-$ use $G^{-1}$. The actual
corner multipliers give the corresponding advance on the other
ordinary labels.

On a future patch choose an affine generator $L$. Since
$\iota_Ld\eta=0$ by \eqref{eq:eta} and $\eta(L)=0$, we have
$\Lie_L\eta=0$. Parallel transport of the affine frame along the
generators from the cut to its $G$-image therefore gives equal
connection forms on the two cuts. Comparison using the isometry
changes these forms by the logarithmic differential of the affine
multiplier. Thus the multiplier is locally constant. This comparison
takes place on finite compact segments, using local immersions in
successive boxes. Near $V_+$ the entire period of labels can be kept
in $C_+$, giving smooth dependence on labels. On $U\cap C_+$ the
multiplier is the one computed on the actual axis. On $C_-$ use $G^{-1}$.
The definitions agree via $U$, so connectedness gives a common $a>1$.
Set $\kappa=P^{-1}\log a$.

Shift the affine origin on a future patch to the fixed point of the
affine transformation. In the resulting positive coordinate $A$,
$G(A,y)=(aA,y)$. The value $A(q(y))$ is the affine increment from
$q(y)$ to $Gq(y)$ divided by $a-1$ and is smooth and positive.
The ambient spacetime may omit $A=0$, but the fundamental segments
and their iterates realize $0<A<\infty$. Put $v=\kappa^{-1}\log A$,
so the nonaffinity is $\kappa$ and $G$ translates through one period.
Construct Gaussian null coordinates from the $v$-cuts. A compact
fundamental segment gives uniform transverse width over a smaller
label patch, and iteration makes the coefficients periodic in $v$.
Lemma~\ref{lem:jets} therefore gives smooth fields at the corner in
$A,B=2r/(\kappa A)\ge0$, with the open quadrant locally isometrically
immersed in $D$. Reverse time and exchange the axes on past patches.
In both descriptions
\[
G(A,B,y)=(aA,B/a,y).
\]

We verify compatibility of the completed charts. At an actual corner
$A$ is the affine parameter based at that corner. Along $B=0$ the
transverse $\partial_B$ is null, orthogonal to the constant-$A$ cuts
and has inner product $1/2$ with $\partial_A$. These properties determine
the transverse initial velocity uniquely, and $B$ is affine. Thus the
completed chart agrees with the actual geometry by geodesic uniqueness.
For two future completions identify the label coordinates on the common
axis. The metric there is $dA\,dB+\gamma_C$. If $\widehat A=c(y)A$
with $c>0$, then $\partial_{\widehat A}=c^{-1}\partial_A$, and
$\partial_i-A\partial_i(\log c)\partial_A$ span the new cuts.
The three conditions on the transverse vector give
\[
W:=\partial_{\widehat B}
=c\,\partial_B+\frac A2\operatorname{grad}_{\gamma_C}c
-\frac{A^2}{4c}|dc|_{\gamma_C}^2\partial_A .
\]
The map to the old coordinates is
\[
(\widehat A,\widehat B,y)\longmapsto
\exp^{g}_{(\widehat A/c(y),0,y)}(\widehat B W).
\]
The exponential is evaluated in a local smooth thickening of the old
chart. It preserves both axes since $W=c\partial_B$ at $\widehat A=0$
and the old $B$ lines are affinely parametrized null geodesics.
At the corner the normal derivative is $\operatorname{diag}(1/c,c)$
and the tangential derivative is the identity. This gives a smooth
quadrant-preserving local diffeomorphism after shrinking. For each
fixed positive $\widehat A$ the transverse geodesic has the actual
initial point and velocity, hence identifies the two immersions on
their common small domain. On a triple overlap the composite and direct
maps agree near the positive axis and on the connected interior by
local invertibility of the projection to $D$, since the agreement set
there is open and closed. Continuity gives agreement at the corner.
For two past charts exchange the axes.

Choose separated neighborhoods of $V_+,V_-$ with closures in $C_+,C_-$
respectively, keeping one full period of each trajectory there.
After taking smaller neighborhoods still covering these compact sets,
the remaining closed set is compactly contained in $U$. Use actual
corner charts on a slightly larger relatively compact neighborhood of
this remainder and finitely many completed subcharts elsewhere.
Opposite types overlap only at actual intersections. On such overlaps
remake the actual transverse chart from the same affine parameter.
Its origin is the actual intersection and the initial data agree.
Compactness of the part of $U$ used here gives uniform widths after
shrinking. This constructs compatible normal bundles and corner charts
over the abstract label surface, even if other actual intersections
escape to infinity or several labels project to the same ambient point.

Choose outward future and past null normals $L_+,L_-$ on the corner
with $g(L_+,L_-)=1/2$. The normal transitions are reciprocal positive
scalings, so a partition of unity first combines the $L_+$, and the
pairing then uniquely fixes $L_-$. Use the normal charts
\[
(A,B,y)\longmapsto \exp_{b(y)}(A L_+(y)+B L_-(y)),
\]
where $b(y)$ denotes the abstract zero section on completed patches.
The two axes are affine geodesics. In the change between old and new
normal coordinates, each normal component is $A$ or $B$ times a smooth
positive function, by vanishing on the corresponding axis and positivity
of the diagonal normal derivative. The full exponential radius thus
stays in the closed exterior quadrant in a smaller tube. Interior
isometries smooth to the corner preserve geodesic initial data there,
so the new charts differ only by changes of $y$. A finite relatively
compact subcover and shrinking on closed overlaps give a uniform
abstract normal tube. The differential remains nonsingular near finite
axis segments. The two label variations are independent on the screen
and the other normal variation has inner product $1/2$ with the axial
tangent by Gauss' lemma.

\subsection{A common boost and the stationary collar}\label{sec:boost}

If $U=C$, start with the same normal charts at the actual corners.
We now normalize the action of the entire flow, including times
which need not return a label to itself. In either case it acts in normal coordinates by
\begin{equation}\label{eq:normal-action}
(A,B,y)\longmapsto(a_s(y)A,a_s(y)^{-1}B,P_s y).
\end{equation}
At actual intersections this follows from isometry equivariance.
At a completed point $\varphi_s$ commutes with $G$, so it carries
affine fixed points to affine fixed points and changes the affine scale
by a smooth positive factor. For small $s$ remake the Gaussian null
chart from the induced affine coordinate on a short positive axis
segment and its orthogonal transverse null data. The preceding transition
calculation extends $\varphi_s$ smoothly to the corner, including
dependence on $s$. It preserves the limiting fields. In normal
exponential coordinates this gives \eqref{eq:normal-action}. A finite covering
and the group law give any fixed finite time.

The normal connection of the future outward null field obeys
\begin{equation}\label{eq:boost-connection}
d\log a_s=\eta-P_s^*\eta .
\end{equation}
On the closed connected surface $C$ solve
$\Delta w=-\operatorname{div}(\eta^\sharp)$, using $\gamma_C$ and
$\Delta=\operatorname{div}\nabla$. The right hand side has integral
zero against the area density, so there is a smooth mean-zero solution
by \secref{app:graph}. Replace $L_\pm$ by $e^{\pm w}L_\pm$.
The new connection
$\eta+\dd w$ is co-closed. The multiplier changes by the factor
$e^{w-w\circ P_s}$, and \eqref{eq:boost-connection} in this frame
has co-closed right hand side since $P_s$ is isometric. Thus
$\log a_s$ is harmonic and constant on $C$. The group law gives
$a_s=e^{\kappa s}$, with the same multiplier at a common period
whenever one is available.

Put $t_*=\tfrac12\log(A/B)$, $\rho=\sqrt{AB}$. On the balanced cut
$A=B=\rho$ at small positive radius, $\partial_{t_*}$ is future
timelike and $T=\kappa\partial_{t_*}+Y$. Apply \eqref{eq:time} over
the compact projection of the immersed cut. Pull $u_0$ back by the
immersion and integrate $Tu_0=1$ on the cut
against the area of $\gamma_C$. The integral of $Yu_0$ is zero and
$\partial_{t_*}u_0>0$, so $\kappa>0$, including the case of entirely
actual corners without a common period.

Use $t=t_*/\kappa$ and transport the balanced cuts by the complete
stationary flow and the label isometries. We obtain an abstract open
collar immersed in $D$ with $T=\partial_t+Y$. Near the transverse
graph this agrees with the preceding axis charts. Indeed, moving at
fixed $\rho$ toward balance decreases the larger axis coordinate.
For actual corners covering all labels, compactness and \eqref{eq:normal-action}
extend a uniform short axis segment by the action to any required
finite segment. For completed corners use $G$ or $G^{-1}$ to reduce
the larger coordinate to the normal tube without changing the label,
then use \eqref{eq:normal-action} for the remaining bounded time. Compact
fundamental segments and relatively compact label patches give uniform
transverse widths. Geodesic uniqueness at each finite axis point gives
the claimed agreement near the entire crossing graph.

Near a corner on $S_1$, $A,B$ increase strictly with $z=(A+B)/2$,
since $|f_z|<1$ in its graph description. At $A>0,B=0$, the null
$\partial_A$ is transverse to the slice, so $A=A_1(B,y)$ there and
$\partial_B(AB)|_{B=0}=A_1(0,y)>0$ along the graph. Exchange the axes
on the other side. Thus $AB$ increases strictly in the inward variable
on the small open collar. By compactness and agreement of local
inverses, the collar of $S_1$ is a graph $t=h_0(\rho,y)$, possibly
unbounded as $\rho\downarrow0$.

\subsection{Counting branches and sphere topology}\label{sec:degree}

Write $r$ for the radial variable of any of the collars and project
the reference cut $t=0$ to obtain
\[
b_i:(0,r_0)\times C_i\longrightarrow Q .
\]
On a single sheet $t$ denotes $u$ in \sect{sec:onesheet}, with $-T$
in the reversed case. Each $b_i$ is a local diffeomorphism since the
reference cut is transverse to the stationary field. On the
corresponding collar of $S_1$,
\[
\pi=b_i\circ H_i,\qquad H_i(r,y)=(r,P_{-h_0(r,y)}y).
\]
We count the inverse branches of $b_i$. The angular map in $H_i$
may have critical points, so we use its degree.
Orient the open collar by $S_1$, so $C_i$ is orientable. Replacing
$h_0$ by $\xi h_0$ for $0\le\xi\le1$ gives a proper homotopy to
the identity, since the radius is fixed and $C_i$ compact, even for
unbounded $h_0$. As above, $\int H_i^*\eta=\int\eta$ for every
compactly supported smooth top form on the collar. Thus $H_i$ is
onto, since its image is closed by properness and cannot miss an open
set. As $r\downarrow0$ the map $b_i$ escapes every quotient compact
set uniformly. Otherwise surjectivity at each radius gives a sequence
violating properness of $\pi|_{S_1}$.

Let $\iota_i(t,r,y)$ denote the spacetime collar immersion.
On $t=h_0(r,y)$ take
$\partial_t$ as the first column of a spacetime frame. The graph
columns have their $dh_0\,\partial_t$ parts removed without altering
the determinant. Its sign is positive. In the future-sheet case
$\partial_t$ is future null at the edge, so transversality and sign
persist on a small collar. In the corner case it is future timelike.
Deform the height to zero. The immersion stays locally invertible,
so the sign is unchanged. At zero height replace the first column by
$T=\partial_t+Y$, adding only angular columns. On a past sheet both
the first column and the stationary direction are reversed, cancelling
the signs. Thus every inverse branch of $b_i$ preserves orientation.
No bound on angular derivatives of $h_0$ is needed.

Truncate the collars a little inside their domains, including the
standard distinguished end with $H_i$ the identity. Let $K_Q$ be
the projection of the compact core, including the truncation rims.
It contains the $b_i$ images of those rims by surjectivity at each
radius. For $x\notin K_Q$ take a small neighborhood $W$ disjoint from
$K_Q$. After shrinking, the $b_i$ preimages of $W$ consist of finitely
many disjoint inverse branches $U_p$, each mapped diffeomorphically
onto $W$. This follows by uniform escape, compactness of the
intervening annuli and local invertibility.

Take $\omega$ supported in $W$ of integral one as in \eqref{eq:degree-one}.
For each branch in collar $i=i(p)$ extend $b_i^*\omega$ on $U_p$ by
zero to the rest of that collar, obtaining a compactly supported smooth
form $\eta_p$. Each has integral one by the orientation calculation.
Writing $\mathcal U_i$ for the portion of collar $i$ beyond its
truncation sphere, we conclude
\[
 1=\int_{S_1}\pi^*\omega
   =\sum_p\int_{\mathcal U_{i(p)}}H_{i(p)}^*\eta_p
   =\sum_p\int_{\mathcal U_{i(p)}}\eta_p
   =\sum_p 1 .
\]
There is exactly one branch above $x$, regardless of critical points
of $H_i$.

Shrink the collars so that their images avoid $K_Q$. They are now
injective and pairwise disjoint. Equality of two spacetime images first
fixes the zero-time representative by quotient injectivity and then
the time parameter by freeness. Thus the spacetime collars are embedded.
Further shrinking removes only finitely many relatively compact annuli.

Truncating all the ends gives a compact simply connected three-manifold
$Q_R$. Poincar\'e--Lefschetz duality gives
$H_2(Q_R,\partial Q_R;\Z)=H^1(Q_R;\Z)=0$. The long exact sequence
implies $H_1(\partial Q_R;\Z)=0$, so every $C_i$ is a two-sphere.
Moreover $H_2(Q_R;\Z)$ is generated by these spheres and the outer
sphere with the single relation that the oriented boundary sum vanishes.
This proves
Proposition~\ref{prop:collars}. \hfill$\square$

\section{Horizon models and a common stationary time}\label{sec:collars}

The collars of Proposition~\ref{prop:collars} are embedded in $D$.
For a single-sheet collar attach its abstract sheet $r=0$, thereby
adjoining a smooth boundary sphere to its quotient. This uses the
collar quotient alone. On a past collar reverse both the time orientation
and the stationary field for the local calculation, reversing the spatial
frame orientation as well so that the four-dimensional orientation and
Hodge operator are unchanged. Keep the two-form $F$ fixed and restore
the future time variable with $Tt=1$ at the end.

\subsection{Normalizing the null generators}

On the abstract sheet of \sect{sec:onesheet} use $u$ as generator
parameter and transport angular coordinates along $L$ with $Lu=1$.
Then $[T,L]=0$ and
\[
 L=\partial_u,\qquad T=\partial_u+Y(y).
\]
The cut metric $\gamma_0$ is independent of $u$ and $Y$ is a Killing
field of the two-sphere. Every nonzero such field has a zero, since
its contraction with the area form is closed and hence exact, and
a primitive has an extremum. At a zero the differential generates
a nontrivial rotation by first-jet uniqueness. After one turn the
isometry is the identity. Write $Y=\Omega Z$ with $Z$ of period
$2\pi$ and $|\Omega|=2\pi/P$ for the effective period $P$. For $Y=0$
take any $P>0$ and $\Omega=0$. The stationary coefficients are
periodic in $u$.

Write $\nabla_A L=\eta(A)L$ for tangent $A$ and $\alpha=\eta(L)$.
The identity $\iota_L d\eta=0$ from \eqref{eq:eta} gives
\[
\partial_u\eta_a=\partial_a\alpha,\qquad
 \kappa=P^{-1}\int_0^P\alpha(u,y)\,du
\]
with $\kappa$ constant over the whole sphere by periodicity. Since the
stationary displacement preserves the cut metric, this is also the
area average of $\alpha$ on a cut. If $Y=0$, $\alpha$ is already
constant.

To normalize the nonaffinity without changing the time scale of $T$,
take a positive periodic $b$ satisfying
\[
\partial_u b+\alpha b=\kappa,\qquad P^{-1}\int_0^P b^{-1}\,du=1 .
\]
For $\kappa\ne0$ the unique periodic solution of the first equation is
\[
b(u,y)=\frac{\kappa}{1-e^{-\kappa P}}
 \int_{u-P}^{u}\exp\left(-\int_z^u\alpha(q,y)\,dq\right)dz .
\]
Integrating $\partial_u\log b=\kappa/b-\alpha$ gives the second
condition. For $\kappa=0$ use $b=c(y)e^{-\int_0^u\alpha}$ with the
unique positive $c$ fixed by that condition. Uniqueness gives $Tb=0$.
Let $D_0$ be the zero-mean periodic primitive in $u$ of $b^{-1}-1$.
Then $TD_0=0$. Replacing $u$ by $v=u+D_0$ gives
\[
 Tv=1,\qquad K=\partial_v=bL,\qquad
 \nabla_K K=\kappa K,\qquad T=\partial_v+Y .
\]
At this point $K$ is a generator field defined on the sheet.

For each $v$-cut use the other null vector orthogonal to the cut with
inner product one against $K$, and follow its geodesics by affine
parameter $r$ into the exterior. The stationary flow preserves the
construction and translates $v$. We obtain \eqref{eq:gnc} with
$T=\partial_v+Y$ on a collar of uniform width. To check embedding,
start from the compact $v=0$ cut and project to the smooth quotient
with the abstract boundary attached. The projection on the cut is
a diffeomorphism since each boundary orbit meets it once. The radial
direction is transverse to the quotient boundary. A small quotient
collar is therefore embedded, and transport by the complete flow gives
the assertion. Take all finitely many collar widths small enough to
remain disjoint.

Since $g^{rr}=-rf+r^2|h|_\gamma^2=2\kappa r+O(r^2)$, negative $\kappa$
would make $\nabla r$ future timelike on the small outer collar, being
$K$ on the sheet. Every future timelike curve would have decreasing
$r$ and could not escape the collar to the distinguished end. Hence
$\kappa\ge0$. Lemma~\ref{lem:jets} applies. In particular all Taylor
coefficients are independent of $v$, and in the rotating case they are
also invariant under $Z$ by stationarity.

\subsection{Nondegenerate ends}\label{sec:nondeg}

For $\kappa>0$ the coordinates of \eqref{eq:quadrant} give
$A=\rho e^{\kappa t}$, $B=\rho e^{-\kappa t}$ and
$r=\kappa\rho^2/2$. Put $X^1=(A+B)/2$, $X^0=(A-B)/2$. Then
\[
 dA\,dB=-(dX^0)^2+(dX^1)^2=d\rho^2-\kappa^2\rho^2dt^2 .
\]
On the zero section the normal component of
$T=\kappa(A\partial_A-B\partial_B)+Y$ vanishes. The zero section
is totally geodesic, since both null axes have cut metric $\gamma_0$.
In the coframe $(\rho\,dt,d\rho,dy)$ the normal error relative to
$d\rho^2-\kappa^2\rho^2dt^2+\gamma_0$ is $O(\rho^2)$, the mixed error
$O(\rho)$ and the angular error $O(\rho^2)$. The orders persist under
all fixed numbers of $\rho\partial_\rho,\partial_t,\partial_y$
derivatives. Time derivatives of the original coefficients are flat.
The same estimates for the collars constructed from corners follow
from normal coordinates at $A=B=\rho$ and stationary transport.
There the normal and angular errors are quadratic by normal coordinates
and total geodesicity, and mixed errors are linear. Both $\partial_t$
and $dt$ are timelike on a small exterior collar. The mean curvature of
constant-$t$ graphs is bounded by regularity at $t=0$ and stationarity.

\subsection{Degenerate ends}\label{sec:deg}

For $\kappa=0$ put $f=rf_1^*$ in \eqref{eq:gnc} and rescale by
$r\mapsto ar$, $v\mapsto v/a$, $a\downarrow0$. Lemma~\ref{lem:jets}
gives convergence of $g,F$ on bounded radial annuli to a near-horizon
solution, with $O(a)$ error in every fixed number of scaled derivatives,
uniformly for all $v$. Flatness absorbs each factor $a^{-1}$ from a
$v$ derivative. Here $E,B,X$ denote the $vr,ab,va$ components of
the real form $F$, and we use $X_0=0$ from the lemma. The limit is
source-free electrovacuum and the generator of translations in $v$
is Killing for the limit.

On the limiting sphere write $h=h_a(0,y)dy^a$, $\lambda=[f]_1$,
$\psi=-E_0$, $\beta=*_{\gamma_0}B_0$ and
$\mathcal P=\psi^2+\beta^2$. The limiting Maxwell field is
$d(r\psi\,dv)+B_0$. Taking the $ab,vr$ components at $r=0$ and the
angular Maxwell divergence gives
\begin{equation}\label{eq:horizon-eqs}
\begin{aligned}
 \operatorname{Ric}_{\gamma_0,ab}
  &=\tfrac12 h_a h_b-D_{(a}h_{b)}+\mathcal P\,\gamma_{0,ab},\\
 \lambda&=\tfrac12|h|^2-\tfrac12\operatorname{div}h-\mathcal P,\\
 *_{\gamma_0}(d\beta-\beta h)&=d\psi-\psi h .
 \end{aligned}
\end{equation}
Here $B_0=\beta\vol_{\gamma_0}$. In particular the limiting inverse
metric has $g^{ra}=-rh^a$, giving
$F^{ra}=r(\psi h-\dd\psi-\beta *_{\gamma_0} h)^a$ and fixing the sign
of the last equation. We derive the form of the end needed for the
graph estimates by the divergence method of Dunajski and Lucietti
\cite{DL} and Colling, Katona and Lucietti \cite{CKL}. All computations
below include vacuum and exact $h$.

Use $\gamma=\gamma_0$ for the sphere metric, $K_\gamma$ for its Gauss
curvature and $*$ for its Hodge operator. There is a unique positive
$\Gamma$ of integral one with
\[
 \diver(\dd\Gamma+\Gamma h)=0 .
\]
Write $\mathscr L v=\diver(\dd v+vh)$. In any finite-dimensional
space $E$ of smooth real functions containing the constants, seek
$v\in E$ with $\int\langle\dd v+vh,\dd\phi\rangle=0$ for all $\phi\in E$.
The constant test gives a zero row, so there is a solution with
$\|v\|_2=1$. Testing by $v$ gives $\|\dd v\|_2\le\|h\|_\infty$.
These norm constraints on $H^1$ define a compact set in $L^2$ by weak
$H^1$ compactness and \secref{app:graph}. Each smooth test is
a closed condition there by integration by parts. Finite intersection
therefore gives a common solution, smooth by the same appendix.

For any nonzero real solution $v$ put $z=(v^2+\epsilon^2)^{1/2}$,
$\epsilon>0$. Then
\[
 \mathscr L z=\epsilon^2 z^{-3}|\dd v|^2+
               \epsilon^2 z^{-1}\diver h .
\]
The second term tends to zero uniformly, hence the first in $L^1$
since it is nonnegative and $\int\mathscr L z=0$. The uniform limit
$|v|$ is therefore a weak solution. The supersolution estimate of \secref{app:positive} and
connectedness give $|v|>0$. Hence $v$ has one sign, so normalization
by the integral is possible and unique by taking differences.
Uniqueness makes $\Gamma$ invariant under $Y$.

Put $W^\flat=\dd\Gamma+\Gamma h$, $a=|W|^2$ and $S_{ij}=D_{(i}W_{j)}$.
Then $\diver W=0$, $[Y,W]=0$ and \eqref{eq:horizon-eqs} gives
\[
 \begin{aligned}
 S&=D^2\Gamma+\frac{W^\flat\otimes W^\flat-\dd\Gamma\otimes\dd\Gamma}
                         {2\Gamma}
                +(\mathcal P-K_\gamma)\Gamma\gamma,\\
 K_\gamma&=\frac{\Delta\Gamma}{2\Gamma}
         +\frac{a-|\dd\Gamma|^2}{4\Gamma^2}+\mathcal P .
 \end{aligned}
\]
Put $H_\Gamma=(\Delta\Gamma-a/\Gamma)/2$. Taking a divergence gives
\[
 \dd H_\Gamma=\diver S-\frac{S(W,\cdot)}{\Gamma}
       -\mathcal P\,\dd\Gamma+\frac{W(\Gamma)}{2\Gamma^2}W^\flat .
\]
Indeed $\diver D^2\Gamma=\dd\Delta\Gamma+K_\gamma\dd\Gamma$ and
$(D_WW)^\flat=2S(W,\cdot)-\dd a/2$. Substituting
$(\mathcal P-K_\gamma)\Gamma=-\Delta\Gamma/2+
(|\dd\Gamma|^2-a)/(4\Gamma)$ cancels the derivatives of $|\dd\Gamma|^2$.
Since $S(W,W)=W(a)/2$, evaluation on $W$ and integration give
\begin{equation}\label{eq:density-shear}
 (\diver S)(W)=\tfrac12 W(\Delta\Gamma)+\mathcal P W(\Gamma),
 \qquad \int |S|^2=-\int\mathcal P W(\Gamma).
\end{equation}

Set $U=\Gamma\psi$, $V=\Gamma\beta$, $J=U^2+V^2$,
$A=W^\flat/\Gamma$ and $B=\dd V-U*A$. The Maxwell equation in
\eqref{eq:horizon-eqs} gives $\dd U+V*A=*B$. Hence
\[
 -2|B|^2\vol_\gamma
 =2(\dd U+V*A)\wedge(\dd V-U*A)
 =2\dd U\wedge\dd V-\dd J\wedge *A .
\]
Integration and \eqref{eq:density-shear} give
\[
 -2\int|B|^2=\int J\diver A=-\int\mathcal P W(\Gamma)=\int|S|^2 .
\]
Thus $S=B=0$. Now $W$ is Killing and
$\dd U=-V*A$, $\dd V=U*A$, so $J=c$ is constant and $W(U)=W(V)=0$.
Also $\dd(c*A)=\dd(U\dd V-V\dd U)=2\dd U\wedge\dd V=0$, so
$\mathcal P W(\Gamma)=0$ pointwise, including in vacuum.

The first identity in \eqref{eq:density-shear} now gives
$\Delta(W(\Gamma))=W(\Delta\Gamma)=0$. The function $W(\Gamma)$ has
mean zero, so $W(\Gamma)=0$. Thus $W$ preserves $h,\psi,\beta$.
We have $\dd H_\Gamma=-\mathcal P\,\dd\Gamma=\dd(c/\Gamma)$, so
\[
 A_0=H_\Gamma-c/\Gamma=\Gamma\lambda-a/\Gamma
\]
is constant, using \eqref{eq:horizon-eqs} for the last equality.
Integrating the definition gives $A_0<0$. Equality would force
$a=c=0$, $\Gamma$ constant and $h=\mathcal P=K_\gamma=0$,
contrary to Gauss--Bonnet. Rescale $\Gamma,W$ together by
$(-A_0)^{-1}$ so that $A_0=-1$.

With $r=\Gamma x$ the limiting line element becomes
\[
 \Gamma(2\,dv\,dx-x^2dv^2)+\gamma(dy+xW\,dv,dy+xW\,dv).
\]
In this notation the angular differential is evaluated after adding
the indicated tangent vector times the time differential. Set
$v=t-1/x$ and $y=\exp(-(\log x)W)\vartheta$, with the exponential
denoting the flow on the sphere. The term $\dd x/x$ in $x\,dv$
cancels the angular correction. Since $[Y,W]=0$ and $Y(\Gamma)=0$,
we get
\begin{equation}\label{eq:near}
 \begin{aligned}
 g_{\mathrm{NH}}&=\Gamma(-x^2dt^2+dx^2/x^2)
     +\gamma(\dd\vartheta+xW\,dt,\dd\vartheta+xW\,dt),\\
 T&=\partial_t+Y .
 \end{aligned}
\end{equation}
The commuting fields are $Y=\Omega Z$, $W=kZ$ for a common effective
circle generator $Z$ of period $2\pi$ when either field is nonzero.
Indeed each nonzero Killing field on the sphere has isolated zeros
with nontrivial infinitesimal rotation. A commuting flow must fix
each such zero. The two infinitesimal rotations there are proportional,
so first-jet uniqueness gives proportional fields. Use the circle of
$W$ if $Y=0$ and $W\ne0$. If both fields vanish set $\Omega=k=0$.

On $x=e y_1$, $et=z$ we have $ev=z-1/y_1$. The angular change includes
a possibly large flow time $-\log e$ along $W$. It acts trivially or through a
circle preserving all limiting fields, with uniformly bounded derivatives.
The remaining change is smooth on fixed ratio annuli. Thus the scaled
$O(e)$ estimates persist for $g,F$ with all fixed-order derivatives.
The covector $dt$ is timelike. The vector $\partial_t$ in corotating
coordinates can be spacelike, even if $\Omega=0$.

\subsection{Rest-frame expansion on the distinguished end}\label{sec:rest}

By Proposition~\ref{prop:null} and \sect{sec:KID}, after constant
normalization the stationary field approaches a unit timelike translation
in an asymptotic frame with error $O_2(r^{-\delta})$ for
$0<\delta<\min(1,\alpha)$. In coordinates obtained by translating
the initial slice write
\[
g=-f(dt+\theta)^2+f^{-1}\gamma,\qquad T=\partial_t.
\]
Here $\theta$ is a spatial one-form. A linear shear of the time
coordinate removes its constant part. A spatial linear transformation
then gives $f-1,\theta,\gamma-\delta_{ij}=O_2(r^{-\delta})$.
Decrease $\delta$ so that $\delta<\alpha/2$. The constraints imply
$|F|=O(r^{-1-\alpha/2})$, so the electromagnetic and twist potentials
\[
 d\Phi=\iota_T(F+i*F),\qquad d\psi_{\rm tw}=\omega-2\im(\bar\Phi\,d\Phi),\qquad
 \omega=\iota_T*dT^\flat
\]
can be normalized to vanish at infinity, with $\Phi,\psi_{\rm tw}=O_1(r^{-\delta})$.
Closure follows from the local identities in \sect{sec:forms} below.
The end is simply connected, and radial integration and comparison
on spheres give the limits. The potentials extend globally by simple
connectivity of $D$.

Choose spacetime harmonic coordinates, using
$\Box_g=\diver_g\nabla$. In the present chart
$\sqrt{|\det g|}=f^{-1}\sqrt{\det\gamma}$,
$g^{ij}=f\gamma^{ij}$ and $g^{i0}=-f\gamma^{ij}\theta_j$.
Thus $\Box_g=f\Delta_\gamma$ on stationary functions and
$\Box_g t=-f\diver_\gamma\theta$. Decrease $\delta$ slightly so that
$2^j\delta\ne1$ for every integer $j\ge0$. Cut off $(\gamma,\theta)$
to the Euclidean metric and zero inside a large sphere using an annulus
of comparable width. Rescale that sphere to unit size. The perturbation is
small in the scaled $C^{1,\eta}$ norm, $0<\eta<1$. On all of $\R^3$ solve
\[
 \Delta_\gamma u^i=-\Delta_\gamma x^i,\qquad
 \Delta_\gamma u^0=\diver_\gamma\theta,\qquad
 u=O_{2,\eta}((1+r)^{1-\delta}).
\]
Both sources have the same decay. Here the second subscript indicates
the scaled H\"older seminorm of the highest derivatives. For a source
$O_{0,\eta}((1+r)^{-1-\delta})$, a Euclidean right inverse uses the
Newton kernel minus its value at the origin. Split at $|y|=2|x|$.
In the outer part the kernel difference is at most $C|x|/|y|^2$,
giving $O((1+r)^{1-\delta})$ together with the direct inner estimate.
On any fixed ball the contribution from a smoothly cut off local
source is $C^{2,\eta}$ by the Newton estimate of
\secref{app:hessian}. The remaining integral is smooth there by
differentiation away from its support. The interior estimates of the
appendix on scaled balls now give the second-order norm. The operator
$\Delta_\gamma-\Delta$ is small between these spaces, so a Neumann
series gives the desired inverse. After rescaling, the spatial map
$x^i+u^i$ is a small first-order perturbation of the identity.
The time change $t+u^0$ is a translation on each complete orbit.
Relabel these coordinates by $t,x$. Then $T=\partial_t$ and
$g-\mathfrak m=O_{1,\eta}(r^{-\delta})$ for the Minkowski metric
$\mathfrak m$.

Only on this timelike end, write $t_0=T^\flat$ and use
\[
 \F=F+i*F=-f^{-1}\big(t_0\wedge d\Phi+i*(t_0\wedge d\Phi)\big),
 \qquad
 \Box_g\Phi=-\tfrac12(dt_0)^{ab}\F_{ab}.
\]
Indeed a self-dual form is determined by its contraction with a
timelike vector in an orthonormal frame. Take the divergence of
$d\Phi=\iota_T\F$ and use the Maxwell and Killing equations for the
second formula. In harmonic coordinates $\Box_g\Phi=g^{ij}\partial_{ij}\Phi$,
and the principal part of $\Ric_{\mu\nu}$ is
$-g^{ij}\partial_{ij}g_{\mu\nu}/2$. On expanding the Christoffel
symbols the other second derivatives combine into the symmetrized
derivative of $g_{\mu\rho}g^{ab}\Gamma^\rho_{ab}=0$.
Thus the system for $W=(g-\mathfrak m,\Phi)$ is uniformly elliptic
far out, with sources quadratic in first derivatives and coefficients
smooth in $W$.
On a fixed rescaled annulus put $w=W(R\,\cdot)$ and let
$M_R=CR^{-\delta}$ bound $|w|+|Dw|$. With $d$ the distance to the
boundary set $B_R=\sup d|D^2w|$, finite for each $R$ by smoothness
on the closed annulus. Rescale the ball about $y$ of radius
$\rho=d(y)/2$ to unit size. The original $Dw$ in these variables
has supremum at most $M_R$ and Lipschitz constant at most $B_R$.
Hence the scaled source has $C^\eta$ norm at most
$C\rho^2 M_R(M_R+B_R)$ and the leading coefficients are uniformly
$C^\eta$. Interior Schauder estimates applied to $w-w(y)$ give
\[
 \rho^2|D^2w(y)|\le C\big(\rho M_R+\rho^2M_R(M_R+B_R)\big).
\]
Divide by $\rho$, take the supremum and absorb the $C M_R B_R$ term
for large $R$. Thus $B_R=O(M_R)$. Schauder estimates on smaller annuli
and iteration of the differentiated equations now give
\[
 W=O_\infty(r^{-\delta}).
\]
The notation $O_\infty$ means the corresponding scaled estimate for
every fixed number of derivatives.

If $W=O_\infty(r^{-b})$, then the Euclidean Laplacian satisfies
$\Delta W=O_\infty(r^{-2-2b})$. Cut off the inner part and use the
Newton integral. For $2b<1$ this gives $O_\infty(r^{-2b})$. For
$1<2b<2$ it gives a constant vector divided by $r$ plus
$O_\infty(r^{-2b})$. In the latter case subtract the monopole kernel
on $|y|\le r/2$ and estimate the truncated first moment by $O(r^{2-2b})$.
Estimate the remainder directly and take derivatives by annular
interior estimates. The difference of the convolution and the cut-off
solution is entire harmonic and tends to zero. After finitely many steps
$W=O_\infty(r^{-1})$, and one more step gives a monopole with
$O_\infty(r^{-2}\log r)$ error.
Write $B_{\mu\nu}/r$ for the metric monopole,
$b=\tr_{\mathfrak m}B$. Expanding
$\partial_i(\sqrt{|\det g|}\,g^{i\mu})=0$ in each radial direction gives
$B^{i\mu}=b\,\mathfrak m^{i\mu}/2$ with Minkowski raising. Thus
$B_{0i}=0$ and $B_{ij}=B_{00}\delta_{ij}$. Consequently
\[
 \theta,\ \gamma-\delta_{ij}=O_\infty(r^{-2}\log r),\qquad
 \omega,\ d\psi_{\rm tw}=O_\infty(r^{-3}\log r).
\]
For the twist, $t_0=-f(dt+\theta)$ and the dual of the term containing
$df\wedge(dt+\theta)$ annihilates $T$ by alternation. Integrating gives
$\psi_{\rm tw}=O_\infty(r^{-2}\log r)$, so $\E=f-|\Phi|^2+i\psi_{\rm tw}$ has monopole
$-B_{00}/r$. Writing $B_{00}=2M$ and $Q/r$ for the monopole of $\Phi$,
we obtain
\begin{equation}\label{eq:rest}
 \begin{aligned}
 g_{tt}&=-1+2M/r+O_\infty(r^{-2}\log r),\qquad
 g_{ti}=O_\infty(r^{-2}\log r),\\
 g_{ij}&=\delta_{ij}+2M\delta_{ij}/r+O_\infty(r^{-2}\log r),\\
 \Phi&=Q/r+O_\infty(r^{-2}\log r).
 \end{aligned}
\end{equation}
In this frame, cf.\ \cite[(2.7)--(2.9)]{CCH}, the ADM integrals give
mass $M$ and zero spatial momentum since the stationary section has
second fundamental form $O_\infty(r^{-3}\log r)$.
Here $Q$ denotes the complex charge.

\subsection{Potentials at the inner ends}\label{sec:endpot}

Integrate first $d\Phi$ and then $d\E$ in a smooth collar, matching
the exterior potentials by constants. The collar retracts to a sphere.
If $\Omega\ne0$, the potentials are periodic in the corotating
coordinates. Flatness of $\partial_v g,\partial_vF$ at the sheet and
$[T,\partial_v]=0$ give $d(\partial_v\Phi)=O(r^\infty)$. The constant
value of $\partial_v\Phi$ on the horizon is zero by periodicity.
The closed gravitational form in \sect{sec:forms} gives
$\partial_v\E=O(r^\infty)$ in the same way. When $\Omega=0$ both time
derivatives vanish identically and the screen restrictions of
$d\Phi,d\E$ vanish because $T$ is the generator direction.
For $dT^\flat$ this follows from the zero pullback of $T^\flat$,
and for its dual from the null-frame identities. Thus the potentials
have the same scaled estimates at degenerate ends and smoothness at
nondegenerate corners. At a degenerate end their limiting values are
$Y$-invariant by stationarity and the vanishing time derivatives. They
are also $W$-invariant, by proportionality if $Y\ne0$ and constancy
if $Y=0$.

On a time-reversed past patch the local electromagnetic potential changes
sign and the twist potential is unchanged, with constants normalized
accordingly. The projective denominator used below and the metric
terms involving $T^\flat\otimes T^\flat$ are unchanged.
At a bifurcate axis write $T=\kappa(A\partial_A-B\partial_B)+Y$.
A positive common period of $Y$ acts by reciprocal exponential dilations
on the normal plane. In an invariant Taylor monomial with coefficient
$A^iB^j$ and with $k$ factors $dA$ and $l$ factors $dB$, this forces
$i+k=j+l$. Thus the normal Taylor series is invariant under
$(A,B)\mapsto(-A,-B)$. In particular $F$ and $dT^\flat$ have no
mixed normal--tangential terms on the corner. We use the Taylor
symmetry for the reflection in \sect{sec:reflection}.

\subsection{Matching the end times}\label{sec:match}

We now construct one stationary temporal function on all of $D$.
On each open end collar take the future time $t$ just constructed,
with $Tt=1$, and an invariant radius $r$. Let $\lambda=\pm\log r$
increase toward the end. In local coframes with uniformly controlled
cones, $dt$ has distance at least $c|dt|$ from the boundary of the
temporal cone and $|d\lambda|\le C|dt|$, where the norms are Euclidean
component norms. For the three models use respectively
$(\rho\,dt,d\rho,dy)$, the scaled annular frames of \sect{sec:deg},
and the asymptotic frame of \eqref{eq:rest}.

Fix initial closed annuli on the disjoint collars. Their compact
$t=0$ sections lie strictly between $\gamma(-B)$ and $\gamma(B)$
for some $B>0$. On each collar choose smooth offsets $a,b$ of
$\lambda$ going from $(-B-2,B+2)$ on the initial annulus to
$(0,-2)$ on a final annulus. By taking a long finite transition
make $|a'|,|b'|<c/(2C)$, so $t+a,t+b$ are temporal.

Apply \eqref{eq:time} over a compact part of $Q$ containing the
truncated core through these final annuli and the projection of
the compact diamond from $\gamma(-B)$ to $\gamma(B)$. Normalize
$u_0(\gamma(0))=0$. The timelike paths bounding the initial
sections lie in that diamond, so $|u_0-t|<B$ on the initial annuli
by stationarity. Write
\[
 M(x,y)=\tfrac12(x+y+m(x-y)),\qquad L(x,y)=-M(-x,-y),
\]
where $m$ is the convolution of the absolute value with a smooth
even nonnegative kernel of mass one supported in $(-1,1)$. Then
$M\ge\max$, $L\le\min$ and both agree with the corresponding
extrema at gaps of at least one. They commute with simultaneous
translations and their differentials take convex combinations.
On the transition use
\[
 M(t+a,L(u_0,t+b)).
\]
This stationary temporal function equals $u_0$ on the initial annulus
and $t$ on the final one, regardless of the value of $u_0$ there.
It therefore glues the core time to all the model times.

\section{Local stationary transformations and their periods}\label{sec:stationary-transform}

We now write the exterior as $\D$, reserving $D$ for the squared modulus
of a complex denominator. Orient $\D$ by its distinguished end, with the
future unit normal first in a positive frame. We use
$\eta\wedge *\xi=\langle\eta,\xi\rangle_g\vol_g$. With
$\F=F+i*F$ and $d\Phi=\iota_T\F$ the monopole in \eqref{eq:rest} is
$Q=Q_e-iQ_m$. Indeed, in asymptotic polar coordinates the radial
parts of $F$ and $*F$ have leading terms
$Q_e\,dr\wedge dt/r^2$ and $-Q_m\,dr\wedge dt/r^2$, respectively.

Duality acts by multiplication of $\F$ by a single unit complex number.
The aim is a local transformation whose induced spatial quantities
make sense even before the periods of its defining two-form are known.

\subsection{Closed forms and potentials}\label{sec:forms}

For one Maxwell field write $t_0=T^\flat$ and put
\[
f=-g(T,T),\qquad \mathcal F=F+i*F,\qquad K_{\mathrm{c}}=dt_0+i*dt_0,\qquad d\Phi=\iota_T\mathcal F.
\]
Both complex two-forms have Hodge eigenvalue $-i$. Our signs are fixed by
\[
d*dt_0=2*R(T,\cdot),\qquad (\iota_T\overline{\mathcal F})\wedge\mathcal F=i*R(T,\cdot).
\]
The first formula uses $\nabla^a(dt_0)_{ab}=-2R_{bc}T^c$. For the second
it suffices by linearity to take a unit timelike $T=e_0$. If
$E_i=F_{0i}$ and $B_i=(*F)_{0i}$, then
$\F=e^0\wedge(E+iB)-i*_3(E+iB)$, $R_{00}=|E|^2+|B|^2$ and
$R_{0i}=2(E\times B)_i$, giving the formula. Hence
\begin{equation}\label{eq:closed}
 \begin{aligned}
 H&=K_{\mathrm{c}}-2\bar\Phi\F,\qquad dH=0,\qquad \omega=\iota_T*dt_0,\\
 d\E&=\iota_TH=df+i\omega-2\bar\Phi\,d\Phi .
 \end{aligned}
\end{equation}
Cartan's formula gives local invariant potentials. On $\D$ take them
globally by Proposition~\ref{prop:boundary}, with
$\E=f-|\Phi|^2+i\psi_{\rm tw}$ and $(\E,\Phi)\to(1,0)$ at infinity.

\subsection{The auxiliary rotation}\label{sec:regtrans}

Put $U=(1-\E)/2,\ W=1-U$, so $f=1-2\re U+|\Phi|^2$. For $0\le s\le1$
write $a=\sqrt{1-s^2}$ and rotate $(0,W)$ into $(-aW,sW)$. Define
\begin{equation}\label{eq:rotation}
 \begin{aligned}
 V&=(\Phi,-aW),& L&=(\F,-aH/2),\\
 \chi_s&=U+sW,& C_s&=(s-1)H/2,\\
 D_s&=|\chi_s|^2,& \Theta_s&=\bar\chi_s C_s+\chi_s\bar C_s .
 \end{aligned}
\end{equation}
Suppress the subscript $s$. The forms $C,L_j$ are closed and
self-dual, with contractions $d\chi,dV_j$ against $T$. We seek a real
one-form $w$ with
\begin{equation}\label{eq:w}
 dw=\Theta,\qquad w(T)=1-D .
\end{equation}
Indeed $d\Theta=\iota_T(\bar C\wedge C)=0$ by orthogonality of the
Hodge eigenspaces and $\iota_T\Theta=dD$, so any such $w$ is invariant.
In a flow box with $T=\partial_\tau$ take
$w=(1-D)d\tau+w_\Sigma$ by integrating the closed spatial part of
$\Theta$. These equations are regular even at $\chi=0$.

\begin{proposition}\label{prop:localaction}
For any such local choice in a flow box, wherever $\chi\ne0$ set
$G=C/\chi,\ Z_j=L_j-V_jG$ and use pointwise pullback in
\begin{equation}\label{eq:transform}
 \begin{aligned}
 \mathscr A&=I+T\otimes w/D,\qquad g'=D\mathscr A^*g,\qquad
 \Phi'_j=V_j/\chi,\\
 \F'_1&=\bar\chi\mathscr A^*Z_1
    =\frac{\bar\chi}{\chi}\mathscr A^*\left(\chi\F+\frac{1-s}{2}\Phi H\right),\\
 \F'_2&=\bar\chi\mathscr A^*Z_2
    =-\frac{a\bar\chi}{2\chi}\mathscr A^*H .
 \end{aligned}
\end{equation}
Then $g',\re\F'_j$ solve the stationary Einstein--Maxwell equations
with the sum of the two stresses. The Killing field $T$ has Maxwell
potentials $\Phi'_j$. This holds even on open subsets where $f=0$.
\end{proposition}

\begin{proof}
Here $\chi+(1-s)W=1$, $\det\mathscr A=1/D$ and
$\mathscr A^{-1}=I-T\otimes w$. The metric is Lorentzian and
$*'\F'_j=-i\F'_j$ by conformal invariance on two-forms. As
$\iota_T Z_j=\chi\,d\Phi'_j$ and $\mathscr A T=T/D$,
$\iota_T\F'_j=d\Phi'_j$. Moreover
\[
 \F'_j=\bar\chi Z_j+w\wedge d\Phi'_j,\qquad
 d\F'_j=d\bar\chi\wedge Z_j+\chi\bar C\wedge d\Phi'_j
       =\iota_T(\bar C\wedge Z_j)=0 .
\]
Define $q=(a\Phi'_1,a\Phi'_2-s)=(a\Phi/\chi,1-(1+s)/\chi)$.
For $y=T^{\flat'}=t_0-fw/D$ we have
\begin{equation}\label{eq:shifted-killing}
 a(dy+i*'dy)=a\mathscr A^*(K_{\mathrm c}-2fG)
            =2\sum_{j=1}^2\bar q_j\F'_j .
\end{equation}
Indeed $2\re G=dw/D$, so the real part of
$\mathscr A^*(K_{\mathrm c}-2fG)$ is
$dt_0-f\,dw/D+w\wedge d(f/D)=dy$. Self-duality gives the first equality.
For the second, substitute \eqref{eq:transform} and use
$1+s-\bar\chi+(1-s)|\Phi|^2=\chi+(1-s)f$.

In a smaller flow box solve \eqref{eq:w} polynomially in $s$ by
integrating the spatial coefficients of $\Theta_s$ separately.
For a prescribed primitive $w_*$ at any $s_*$, add the closed basic
form $w_*-w_{s_*}$ to the whole family.
At $s=1$ we have $w_1=d\zeta_0$ locally for a basic function, so
the transformation just pulls the original solution and a zero field
back by $\tau\mapsto\tau+\zeta_0$.

We now show that the Ricci tensor and the Maxwell source have the
same variation once we remove the pullback by $\mathscr A$. This
will also let us run the argument from the other end of the family
in \sect{sec:realization}. For the forward implication it suffices
initially to vary near $s=1$. We will then clear denominators at each
fixed spacetime point. Write $s=\cos\vartheta$,
$a=\sin\vartheta$ and use dots for $\partial_\vartheta$ where $\chi\ne0$.
Put
\[
 \sigma=\dot D/D,\qquad \zeta=\dot w-\sigma w,\qquad
 \mathsf M=\mathscr A^{-1}\dot{\mathscr A}=T\otimes\zeta .
\]
For covariant tensors put $\partial^\circ R=\dot R-\mathsf M\cdot R$,
where $\mathsf M\cdot R$ sums over applying $\mathsf M$ in one slot.
Thus $\partial^\circ(\mathscr A^*R)=\mathscr A^*\dot R$ and
$\partial^\circ g'=\sigma g'$. The form $\zeta$ is invariant and
$\sigma+\zeta(T)=0$. Since $\iota_T(dw/D)=d\log D$ and
$\dot G=-aH/(2\chi^2)=Z_2/\chi$, we get
\[
 B=d\zeta=D\,\partial_\vartheta(dw/D)+w\wedge d\sigma
   =\mathscr A^*(2D\re\dot G)=2\re\F'_2 .
\]
In particular $B$ is co-closed for $g'$.

Use the connection and contractions of $g'$ and put $k=dy$,
$k:B=k_{ij}B^{ij}$, with factor $1/2$ in symmetrizations. We claim
\begin{equation}\label{eq:rotation-ricci}
 (\partial^\circ\Ric_{g'})_{bc}
 =-k_{(b|i|}B_{c)}{}^i+\tfrac14(k:B)g'_{bc}.
\end{equation}
For the connection variation $J$,
$\dot{\Ric}_{bc}=\nabla_i J^i{}_{bc}-\nabla_b J^i{}_{ic}$.
Differentiating metric compatibility and using the Killing equation,
the part of $J$ from $y\otimes\zeta+\zeta\otimes y$ in $\dot g'$ is
\[
 \mathsf C^i{}_{bc}=T^i\mathsf S_{bc}+(\nabla_bT^i)\zeta_c+(\nabla_cT^i)\zeta_b
   +\tfrac12(y_c B_b{}^i+y_b B_c{}^i),\qquad \mathsf S_{bc}=\nabla_{(b}\zeta_{c)} .
\]
The part from $\sigma g'$ is
$(\delta_b^i\sigma_c+\delta_c^i\sigma_b-g'_{bc}\sigma^i)/2$ with
$\sigma_c=\partial_c\sigma$. The trace
$\mathsf C^i{}_{ic}=\partial_c(\zeta(T))=-\partial_c\sigma$
makes $-\nabla_b\mathsf C^i{}_{ic}$ cancel the Hessian in the conformal
variation $-\nabla_b\nabla_c\sigma-\tfrac12(\Delta\sigma)g'_{bc}$
where $\Delta$ denotes the metric trace of the Hessian.
In $\nabla_i\mathsf C^i{}_{bc}$ the terms with
$\nabla_i\nabla_b T^i=\Ric_{bd}T^d$ and its partner give $\mathsf M\cdot\Ric$.
In the remaining terms use $\nabla_i\zeta_c=\mathsf S_{ic}+B_{ic}/2$.
The terms with $\mathsf S$ cancel since $\Lie_T\mathsf S=0$ gives
\[
 T^i\nabla_i\mathsf S_{bc}
 =-\mathsf S_{ic}\nabla_bT^i-\mathsf S_{bi}\nabla_cT^i .
\]
Using $\nabla_i B_b{}^i=0$, we are left with
\[
 \tfrac12\big[(\nabla_bT^i)B_{ic}+(\nabla_i y_c)B_b{}^i
       +(b\leftrightarrow c)\big]=-k_{(b|i|}B_{c)}{}^i .
\]
Finally $d\sigma=\iota_T B$ gives $\Delta\sigma=-k:B/2$, as claimed.

For self-dual forms put
$\mathscr R(P,L)_{bc}=\re(P_{bi}\overline{L}_c{}^i)$.
The identity
$(*'u)_{bi}(*'v)_c{}^i=v_{bi}u_c{}^i-\tfrac12(u:v)g'_{bc}$
from contraction of the volume forms gives symmetry in $P,L$,
and $\mathscr R(P,P)$ is the Einstein source of $\re P$.
Thus \eqref{eq:rotation-ricci} gives $-\mathscr R(k+i*'k,\F'_2)$.
Since $\dot G=-aH/(2\chi^2)$ and $s\chi+a^2W=1+s-\chi$,
we have $\dot Z_j=q_jH/(2\chi)$ even at $a=0$. Hence
\[
 \partial^\circ\F'_j=(\dot{\bar\chi}/\bar\chi)\F'_j+q_j\widehat H/2,\qquad
 \widehat H=(\bar\chi/\chi)\mathscr A^*H,\qquad \F'_2=-a\widehat H/2 .
\]
In each square the factor $2\re(\dot{\bar\chi}/\bar\chi)=\sigma$
cancels $-\sigma$ from the inverse metric. Moving a scalar to the
other slot conjugates it. Thus by \eqref{eq:shifted-killing}
\[
 \partial^\circ\sum_j\mathscr R(\F'_j,\F'_j)
  =\mathscr R\left(\sum_j\bar q_j\F'_j,\widehat H\right)
  =-\mathscr R(k+i*'k,\F'_2).
\]
Let $R$ be the Ricci tensor minus the source. Then $\partial^\circ R=0$,
so $(\mathscr A^{-1})^*R$ is constant near angle zero and hence zero.
At each point $R$ is rational in $s$ since the second field enters
quadratically and $a^2=1-s^2$. Clearing powers of $D$ gives a polynomial
vanishing on an interval. Thus $R=0$ at every target with $D>0$.
\end{proof}

\subsection{Periods}
The form $\Theta_s$ is global. In general its primitive need only exist
in flow boxes. By \sect{sec:degree}, the inner spheres generate the
second homology and the flux at infinity gives one relation on their
periods. In the next section we prescribe the spatial directions
globally and keep the curvature of their local lifts. The vanishing
of the periods will follow from equality in the energy inequality.

\section{Horizontal geometry and the contact inequality}\label{sec:horizontal-geometry}

We now prescribe the spatial directions globally and lift them in
each local solution of Proposition~\ref{prop:localaction}. Their
curvature is independent of the local primitive. Expressed in the
two Maxwell fields, it enters the lapse and Gauss equations with
different signs. The lapse equation will bound the horizontal lapse $N$
during continuation. With that bound the Gauss equation will give
the flux comparison in \sect{sec:paired-energy} and ultimately the
integrability of the lifted directions.

\subsection{Spatial data and the curvature of the lifts}\label{sec:horizontal}

Take a section $\iota$ of the original stationary flow and let $\tau$
be the time coordinate vanishing on it. Denote its induced metric by
$h_{\mathrm{o}}$ and put $\xi=\iota^*t_0$, $t_0=T^\flat$. For $0\le s<1$
suppress the subscript $s$ in $\chi,D,\Theta$ of \eqref{eq:rotation}
and write
\[
 a=\sqrt{1-s^2},\quad \delta_s=1-s,\quad
 \lambda=\frac{1-s}{1+s},\quad q_0=1-\lambda f,\quad L_s=\frac D{q_0}.
\]
We work where $D,q_0>0$. The strict bound $f<1$ proved in
\sect{sec:horizontal-section} implies both inequalities since
$2\re\chi=(1+s)q_0+\delta_s|\Phi|^2$.

Distinguish the local primitive $w^{\mathrm{req}}$ of \eqref{eq:w}
from the prescribed spatial form $w_{\mathrm{sp}}=-\lambda L_s\xi$.
Rescale the stationary field of the local solution to $Y=aT$.
For any tangent vector $V$ to the section define
\begin{equation}\label{eq:lifts}
 \begin{aligned}
 \alpha&=a^{-1}(w_{\mathrm{sp}}-\iota^*w^{\mathrm{req}}),\qquad e_V=V+\alpha(V)Y,\\
 \mathscr A&=I+T\otimes w^{\mathrm{req}}/D,\qquad
 \mathscr A e_V=V-\frac{\lambda}{q_0}g(T,V)T .
 \end{aligned}
\end{equation}
Here $\mathscr A$ is the pointwise map in \eqref{eq:transform}.
Writing $Y=Nn+X$ in the horizontal frame, $n$ the future unit normal,
we obtain the horizontal metric and the covariant shift
\begin{equation}\label{eq:horiz}
 h=D\left[h_{\mathrm{o}}-\frac{\lambda(2-\lambda f)}{q_0^2}
               \xi\otimes\xi\right],\qquad X^\flat=\frac a{q_0}\xi .
\end{equation}
We assume $h$ positive definite and choose the orientation with $N>0$.
We identify horizontal vectors and covectors by $h$.

Choose primitives in a good cover. On overlaps they differ by
$d\zeta$ for a basic function $\zeta$, and the change $\tau\mapsto
\tau+\zeta(x)$ takes the new horizontal planes to the old ones. On
triple overlaps the sum of the translations may be a nonzero constant.
Stationarity ensures that all horizontal tensors and their projected
derivatives agree. For the stationary lifts $e_i$ of coordinate fields
one has
\begin{equation}\label{eq:curvature}
 [Y,e_i]=0,\qquad [e_i,e_j]=\Omega_{ij}Y,\qquad
 a\Omega=a\,d\alpha=d w_{\mathrm{sp}}-\iota^*\Theta,\qquad c=*_h\Omega .
\end{equation}
In particular $\diver_h c=0$ and on each closed inner sphere
\[
\int_{S_i}\iota^*\Theta=-a\int_{S_i}*_h c .
\]
At $s=0$, if $c=0$, all periods vanish separately and a primitive on
the open exterior is given explicitly by
\begin{equation}\label{eq:primitive}
 w=(1-D)d\tau+w_{\mathrm{sp}},\qquad
 dw=d\tau\wedge dD+d w_{\mathrm{sp}}=\Theta .
\end{equation}
We have extended spatial forms by stationarity.

Write $F'_j=\re\F'_j$ and denote the horizontal electric and magnetic
fields by
\[
 E_j=-\iota_n F'_j=*_h((*' F'_j)|_{\mathrm{hor}}),\qquad
 B_j=-\iota_n{*' F'_j}=-*_h(F'_j|_{\mathrm{hor}}) .
\]
The right sides use only the pullback by $\mathscr A e_V$ in
\eqref{eq:lifts}. Thus they remain regular as $N$ tends to zero on a
smooth compact boundary, even at a zero of $T$, provided $D,q_0>0$
and $h$ is positive there. The primitive in \eqref{eq:primitive} is
needed only in the open exterior.

\subsection{A field identity for the horizontal curvature}\label{sec:curvfield}

Use the potentials for $Y=aT$ with a real constant shift in the second
one. Write $E=E_2$, $B=B_2$ and set
\begin{equation}\label{eq:scalars}
 \begin{aligned}
 p+ij&=a\Phi/\chi,\qquad A+ib=a\Phi'_2-s=1-(1+s)/\chi,\\
 u&=p^2+j^2,\qquad r=1-u/2,\qquad t=1-A,\qquad
 m=t-u/2=r-A=\frac{(1+s)^2}{2L_s},\\
 P&=pE_1+jB_1,\qquad Q=pB_1-jE_1,\qquad S=|E_1|^2+|B_1|^2 .
 \end{aligned}
\end{equation}
The letter $r$ in pointwise identities denotes this scalar, and $Q$
here is a vector. In particular $m>0$. The norm and the contractions
of the two fields with $Y$ give
\begin{equation}\label{eq:potgrad}
 \begin{aligned}
 N^2-|X|^2&=a^2f/D=A^2+b^2+u-1,\\
 dA&=-NE+X\times B,& db&=-NB-X\times E,\\
 dp&=-NE_1+X\times B_1,& dj&=-NB_1-X\times E_1 .
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:curvfield}
With $Z=X\times c$ one has
\begin{equation}\label{eq:mc}
 B+Q=mc,\qquad dm=N(E+P)-mZ,\qquad
 db+p\,dj-j\,dp=-Nmc-X\times(E+P).
\end{equation}
\end{lemma}
\begin{proof}
Work in an open flow box. Write $w=w^{\mathrm{req}}$,
$\mathcal S=\F'_2+(p-ij)\F'_1$. In \eqref{eq:shifted-killing}
we have $q=(p+ij,A+ib)$.
Since $1-A+ib=(1+s)/\bar\chi$ and
$\Theta=-(1-s)D\re(H/\chi)$, \eqref{eq:transform} gives
\[
 \re\mathcal S=\tfrac12 dY^\flat+\frac{a}{2\lambda D}\mathscr A^*\Theta
   =d\left[\tfrac12Y^\flat+\frac{a}{2\lambda}(w/D+d\tau)\right].
\]
Here $\mathscr A^*\Theta=dw+D^{-1}w\wedge dD=D\,d(w/D)$.
Substituting $Y^\flat=a(t_0-fw/D)$, $t_0=-f\,d\tau+\xi$ and
$w=(1-D)d\tau+\iota^*w$, the primitive becomes
\[
 \frac{a q_0}{2\lambda D}\big(d\tau+\iota^*w-w_{\mathrm{sp}}\big)
     =m(d\tau/a-\alpha).
\]
It vanishes on every $e_i$ and takes the value $m$ on $Y$.
Thus $\re\mathcal S(e_i,e_j)=-m\Omega_{ij}$ by the bracket in
\eqref{eq:curvature}. Applying $-*_h$ gives $B+Q=mc$.
The other two formulas follow from \eqref{eq:potgrad} and
$dm=-dA-p\,dp-j\,dj$. Only the horizontal identities are used
at the limiting faces. No global primitive is implied.
\end{proof}

\subsection{The projected connection and the lapse}

Let $D^H$ be the horizontal projection of the spacetime Levi-Civita
connection, $D^h$ the Levi-Civita connection of $h$ and $K$ the
symmetric part of $g'(\nabla_{e_i}n,e_j)$. Equation~\eqref{eq:curvature}
and metric compatibility give
\begin{equation}\label{eq:projected-connection}
g'(\nabla_{e_i}n,e_j)=K_{ij}+N\Omega_{ij}/2,\qquad
 (D^H-D^h)_{ij k}=
 \tfrac12(\Omega_{ij}X_k-\Omega_{jk}X_i+\Omega_{ki}X_j).
\end{equation}
In fact the torsion after projection is $\Omega_{ij}X$. In particular
$\diver^H V=\diver_h V-Z\cdot V$. By stationarity $[Y,n]=0$.
Apply the Killing equation on two horizontal vectors and on $(n,e_i)$,
using $\nabla_Yn=N\nabla_n n+X^j\nabla_{e_j}n$. The result is
\begin{equation}\label{eq:acceleration}
\mathbf a=\nabla_n n=d\log N+Z,\qquad
 \operatorname{div}_h X=-N\operatorname{tr}K .
\end{equation}
Here $\mathbf a$ is the acceleration of the normal.

The real part of \eqref{eq:shifted-killing} gives
$dY^\flat=2\re[(A-ib)\F'_2+(p-ij)\F'_1]$.
The horizontal restriction thus satisfies
$*_h(dY^\flat|_{\mathrm{hor}})=2(bE-AB-Q)$, and hence
\[
D^H_i X_j=\epsilon_{ij\ell}(b E-A B-Q)^\ell-NK_{ij}-N^2\Omega_{ij}/2 .
\]
Differentiate the norm in \eqref{eq:potgrad} with $D^Hh=0$ and substitute
the field equations there. The terms with $X\times(bE-AB-Q)$ cancel,
leaving
\begin{equation}\label{eq:lapse-derivative}
dN=-KX-A E-b B-P-N Z/2.
\end{equation}

There is a convenient regular expression for $K$ up to $N=0$. Let $K_b$
be the second fundamental form of the original section in the metric
\[
g_b=D\left[g-\lambda(2-\lambda f)(1-\lambda f)^{-2}
 T^\flat\otimes T^\flat\right].
\]
The formula for $g_b$ is global wherever $D,q_0>0$ and does not
involve the local primitive $w$. Its restriction to the original
section is exactly the horizontal metric $h$ of \eqref{eq:horiz}.
It has shift and lapse $X_b=(L_s/a)X$ and
$N_b=(L_s/a)N$ relative to $T$. Write $\odot$ for the symmetric
tensor product with factor $1/2$. Equation~\eqref{eq:projected-connection} yields
$\operatorname{sym}D^H X=\operatorname{sym}D^h X+X\odot Z$. Thus
\[
NK=-\operatorname{sym}D^h X-X\odot Z,\qquad
 NK_b=-\operatorname{sym}D^h X-X\odot d\log L_s .
\]
Since $mL_s=(1+s)^2/2$, we have
$d\log L_s=Z-N(E+P)/m$. Consequently
\[
K=K_b-X\odot(E+P)/m.
\]
In particular $K$ has a smooth limit at a regular compact face. It
is bounded in the scaled frames of a degenerate end whenever the
section geometry and the horizontal fields are bounded there and $m$
is bounded below by a positive constant.

\subsection{The contact equation}\label{sec:contact}

We call the section \emph{horizontally maximal} if $\tr K=0$.
In this gauge Raychaudhuri's equation gives
\[
\operatorname{div}_{g'}\mathbf a=|K|^2-\tfrac12 N^2|c|^2+|E|^2+|B|^2+S .
\]
Indeed the trace of the square of the horizontal derivative of $n$ is
$|K|^2-N^2|c|^2/2$, and $\Ric_{g'}(n,n)$ is the sum of the four field
squares. Equations~\eqref{eq:projected-connection} and \eqref{eq:acceleration} imply
\[
\operatorname{div}_{g'}\mathbf a
 =\operatorname{div}_h\mathbf a-Z\cdot\mathbf a+|\mathbf a|^2
 =N^{-1}\operatorname{div}_h(N\mathbf a).
\]
Combining the two gives
\begin{equation}\label{eq:lapse-divergence}
\operatorname{div}_h(N\mathbf a)=
 N\left(|K|^2-\tfrac12 N^2|c|^2+|E|^2+|B|^2+S\right).
\end{equation}

The Maxwell equations on three horizontal vectors yield
\begin{equation}\label{eq:hdiv}
 \begin{aligned}
 \diver_h E&=c\cdot db,&\diver_h B&=-c\cdot dA,\\
 \diver_h E_1&=c\cdot dj,&\diver_h B_1&=-c\cdot dp .
 \end{aligned}
\end{equation}
For example, $*'F'_2$ restricts to $*_h E$, and its exterior derivative
on the lifts contains the bracket term $-\Omega\wedge db$. Using
$dp\cdot E_1+dj\cdot B_1=-NS-2X\cdot(E_1\times B_1)$ gives
\[
\operatorname{div}_h(E+P)
 =-Nm|c|^2+(E+P)\cdot Z-N S-2 X\cdot(E_1\times B_1) .
\]
Set $q=m^2-N^2$. We will need a sign for the quadratic form
$\mathcal J$ at an interior zero of a nonnegative $q$. There we can
use both $q=0$ and $dq=0$.
Equations~\eqref{eq:mc}, \eqref{eq:acceleration},
\eqref{eq:lapse-derivative} and \eqref{eq:lapse-divergence} now imply
\begin{equation}\label{eq:contact}
 \begin{aligned}
 \frac{dq+2qZ}{2N}&=m(E+P)-N\mathbf a,\\
 \diver_h\left(\frac{dq+2qZ}{2N}\right)&=-N\mathcal J,\\
 \mathcal J&=|K|^2+(m^2-N^2/2)|c|^2+|B|^2+(1+m)S\\
 &\quad -|P|^2-2E\cdot P+\frac{2m}{N}X\cdot(E_1\times B_1),\\
 \frac{dq}{2N}&=rE+(1+m)P+KX+bB+(N/2-m^2/N)Z .
 \end{aligned}
\end{equation}
These equations hold for either sign of $q$.

\begin{proposition}[Contact inequality]\label{prop:contact}
On a connected horizontally maximal section with $m,N>0$, if $q\ge0$,
then either $q>0$ throughout the interior or $q$ vanishes identically.
\end{proposition}
\begin{proof}
At an interior zero, $dq=0$, $m=N$ and
\[
x^2:=|X|^2=2mr-u^2/4-b^2,\qquad r>0,\qquad
 r E=-(1+m)P-KX-b B+m Z/2 .
\]
In particular $0\le u<2$. For $u>0$ put $(P_0,Q_0)=(P,Q)/\sqrt u$.
This is a rotation of $(E_1,B_1)$. At $u=0$ use the identity instead.
Then $S=|P_0|^2+|Q_0|^2$ and $E_1\times B_1=P_0\times Q_0$.
Write $V=X\times P_0$. Since
$-mZ\cdot P_0=(B+\sqrt u Q_0)\cdot V$, substitution in
\eqref{eq:contact} and $2r+u=2$ give
\begin{equation}\label{eq:contactquad}
\begin{aligned}
 \mathcal J={}&\tfrac12|B+\sqrt u Q_0|^2
       +|K|^2+\tfrac{2\sqrt u}{r}K(X,P_0)\\
 &+|B|^2+\tfrac{\sqrt u}{r}B\cdot(2bP_0+V)
       +(1+m)|Q_0|^2+\tfrac2r Q_0\cdot V\\
 &+\left(1+m-u+\tfrac{2(1+m)u}{r}\right)|P_0|^2 .
\end{aligned}
\end{equation}
For trace-free symmetric $K$ the two eigenvalues other than any
chosen $\mu$ have sum $-\mu$, so $|KX|\le\sqrt{2/3}\,x|K|$.
Discard the first square. Completing independently in $|K|,B,Q_0$
costs at most
\[
 \frac{|P_0|^2}{r^2}
 \left[u\left(\tfrac23 x^2+b^2+\tfrac14 x^2\right)+\frac{x^2}{1+m}\right]
 \le\frac{2m}{r}\left(u+\frac1{1+m}\right)|P_0|^2
\]
since $P_0\perp V$, $|V|\le x|P_0|$ and $x^2+b^2\le2mr$.
The remaining coefficient $A_c=1+m-u+2u/r-2m/[r(1+m)]$ satisfies
\[
 r(1+m)A_c=rm^2+\tfrac12u^2m+r+u(2-r)>0 .
\]
If $P_0=0$, \eqref{eq:contactquad} itself controls $|K|^2+|B|^2+
(1+m)|Q_0|^2$. Thus the form is positive definite in
$(K,c,E_1,B_1)$ by $mc=B+Q$ and $m>0$, including $u=0$.

In a neighborhood of the zero, use the last equation of
\eqref{eq:contact} to eliminate $E$. Both $r$ and $N$ stay positive.
The part of the quadratic form independent of $dq$ has smooth
coefficients in the original variables, including at $u=0$. By strict
positivity at the zero, shrinking the neighborhood and applying
Young's inequality gives $\mathcal J\ge-C|dq|^2$. Thus
\[
\operatorname{div}_h\left(\frac{dq+2qZ}{2N}\right)\le C'|dq|^2.
\]
Keep the flux intact and write the right side as a bounded first-order
coefficient acting on $q$. The supersolution estimate in
\secref{app:positive} gives local vanishing. Thus the zero set is
open and closed in the interior.
\end{proof}

At positive $s$, a section asymptotic to the stationary rest frame has
\[
m_\infty=\frac{1+s}{s},\qquad N_\infty=\frac{a}{s},\qquad q_\infty>0,
\]
because $\Phi$ vanishes at infinity. Proposition~\ref{prop:contact}
will exclude first contact along a continuous family after the ends
have been controlled.

\subsection{The horizontal scalar curvature}\label{sec:hscalar}

We will use the scalar Gauss equation before imposing maximality.
The horizontal bracket contributes even in a stationary frame.
In $h$-normal coordinates write $C=D^H-D^h$,
$A_{ij}=K_{ij}+N\Omega_{ij}/2$ and $\sigma=X\cdot c$. Since
$\Omega_{ij}X_k+\Omega_{jk}X_i+\Omega_{ki}X_j=\epsilon_{ijk}\sigma$,
\eqref{eq:projected-connection} becomes
\[
C_{ijk}=\epsilon_{jk\ell}U_{i\ell},\qquad
 U_{i\ell}=\tfrac12\sigma\delta_{i\ell}-X_i c_\ell .
\]
Use $R(V,W)=[\nabla_V,\nabla_W]-\nabla_{[V,W]}$ and
$\nabla_{e_i}e_j=(D^h_i e_j)^{\mathrm{hor}}+C_{ij}{}^k e_k+A_{ij}n$.
Contracting $g'(R(e_i,e_j)e_j,e_i)$ over $i,j$ gives
\[
\begin{aligned}
 2G_{g'}(n,n)
 &=R_h+D_i^h C_{jji}-D_j^h C_{iji}
    +C_{jjk}C_{iki}-C_{ijk}C_{jki}\\
 &\quad+(\operatorname{tr}A)^2-A_{ij}A_{ji}
    -\Omega_{ij}g'(\nabla_Y e_j,e_i).
\end{aligned}
\]
The two traces are $C_{jji}=Z_i$ and $C_{iji}=-Z_j$ with repeated
indices summed. The first quadratic product is $-|Z|^2$ and the
second, before the minus sign, is
\[
C_{ijk}C_{jki}=(\operatorname{tr}U)^2-|U|^2
 =\tfrac12\sigma^2-|X|^2|c|^2 .
\]
Their difference is $\sigma^2/2$. The normal terms give
$(\tr K)^2-|K|^2+N^2|c|^2/2$. By stationarity the bracket term equals
\[
-\Omega_{ij}g'(\nabla_{e_j}Y,e_i)
 =2c\cdot(bE-A B-Q).
\]
Using $G_{g'}(n,n)=|E|^2+|B|^2+S$ gives, for any section,
\begin{equation}\label{eq:gaussh}
 \begin{aligned}
 \frac{R_h}2={}& |E|^2+|B|^2+S+\frac{|K|^2-(\tr K)^2}2-\diver_h Z\\
 &-\frac{N^2|c|^2+(X\cdot c)^2}4+(AB+Q-bE)\cdot c .
 \end{aligned}
\end{equation}

\section{Maximal graphs on an exhaustion}\label{sec:maximal-graphs}

This section develops the graph estimates on a stationary manifold
with the ends of \sect{sec:collars}. We first construct a maximal
section for the original spacetime. Its lapse equation will give
positive mass and $f<1$ in \sect{sec:mass}, securing the denominators
in the auxiliary metrics. We then use the same graph estimates for
that family to obtain horizontal maximality. The estimates
at the ends use only the local geometry. On compact cores a temporal
function will give the remaining angle control.

\subsection{The stationary manifolds}\label{sec:models}

Write $\R_\tau\times B$ for the stationary product and $T=\partial_\tau$,
without a constant rescaling. Consider a smooth family of stationary
metrics $g_s$, $0<s\le1$, starting at the original metric $g_1$.
Uniformity here is on each parameter interval $[\delta,1]$.
The space $B$ has a compact core, one asymptotically flat end and
finitely many inner ends. The original $\tau$ is temporal for $g_1$
and agrees with the standard end times up to additive constants and
positive constant factors. Every orbit can be joined in both time
directions by timelike curves to a large sphere. We require this
property for $g_s$ as well. On compact subsets we take paths in a
larger common compact stationary tube, with bounded time increments.
For the family below, the paths for $g_1$ suffice. The timelike
relation is open, and at the large sphere one may wait on a timelike
orbit.

At the outer end assume stationary coordinates in which, after constant
changes of units bounded with their inverses on $[\delta,1]$,
\begin{equation}\label{eq:family-falloff}
 g_{tt}+1,\ g_{ij}-\delta_{ij}=O_\infty(r^{-1}),\qquad
 g_{ti}=O_\infty(r^{-2}\log r)
\end{equation}
uniformly on this interval. For $g_1$ we retain the full physical
expansion \eqref{eq:rest}.
At an inner end use corotating coordinates in which $T$ is a positive
constant multiple of $\partial_t+\Omega Z$, where $Z$ generates a
circle action on the sphere. The angular term may vanish. The two
inner models and the accuracy needed below are as follows.
\begin{enumerate}
\item At a degenerate end, $0<x<x_0$, the model is
\[
 \Gamma(-x^2dt^2+dx^2/x^2)
 +\gamma(\dd\vartheta+xW\,dt,\dd\vartheta+xW\,dt).
\]
Here $\Gamma>0$ and $\gamma$ is a smooth positive sphere metric.
Both are invariant under $Y=\Omega Z$ and $W=kZ$ with $k$ constant,
as in \eqref{eq:near}. On $x=e y$, $t=z/e$, the error is $O(e)$ with
fixed-order derivatives on every annulus $0<c<y<C$, uniformly in
time. The affine transverse coordinate may differ to first order
from $x$ by a positive angular factor.
\item At a nondegenerate end, $0<\rho<\rho_0$, the model is
\[
C(y)(-\kappa^2\rho^2dt^2+d\rho^2)+\gamma(y).
\]
Here $C$ is smooth and positive and equals one for the original
metric in normal coordinates. The metric is smooth down to the zero
section in $X^0=\rho\sinh(\kappa t)$, $X^1=\rho\cosh(\kappa t)$.
In the coframe $(\rho\,dt,d\rho,dy^A)$ the errors are $O(\rho)$,
the normal block errors are $O(\rho^2)$, and the mixed angular
errors are $O(\rho)$ with the corresponding scaled derivatives.
The leading terms are invariant under the angular part of $T$.
In particular $\partial_t$ is timelike and the mean curvature of
the standard time slices is bounded.
\end{enumerate}
The end times increase to the future. Reversing a time coordinate in
a construction from a past horizon reverses the signs of the angular
velocity and $k$ in its description. The estimates below apply to both
orientations.

\subsection{Doubling a truncation}\label{sec:fill}

We close the orbit space by joining two identical copies along all
the truncated ends. This keeps each angular field on its own sphere.
The reflection interchanging the copies will give zero normal graph
flux at each join.

Fix cuts $r=R$ and $x=\epsilon$ or $\rho=\epsilon$, with $R$ large
and $\epsilon$ small. In $R<r<2R$ interpolate to the flat model,
and in $\epsilon/2<x<\epsilon$ or $\epsilon/2<\rho<\epsilon$ to the
corresponding inner model of \sect{sec:models}. Use a smooth cutoff
in the ratio of radii, keeping the original radial units fixed across
the parameter family. This preserves the scaled error estimates and
hence the Lorentz signature and temporality of $t$ on these collars.
It preserves the combined time translation and angular flow of $T$
even where neither factor is separately an isometry.

Continue the models to $r=3R$ or to $x,\rho=\epsilon/4$. In their
coefficients replace the radius by a smooth positive function of
that radius, unchanged near the interpolation and constant near the
terminal sphere. Keep the radial differential unchanged. Thus, for
example, the degenerate model becomes
\[
 \Gamma(-b^2dt^2+dx^2/b^2)
 +\gamma(\dd\vartheta+bW\,dt,\dd\vartheta+bW\,dt),\qquad b=b(x)>0.
\]
Use stationary angles $\exp(-t\Omega Z)\vartheta$ on the inner ends.
All model bands have zero radial cross terms. Their shifts are tangent to the
spheres and divergence free, so the time levels remain maximal.
Identify the terminal spheres of the two copies by the identity,
keeping $\tau$ fixed. Signed radial distance in the coordinate
interval gives smooth charts across the joins. The result is a
smooth stationary family on $\R_\tau\times\bar B$ with $\bar B$
closed and connected. We call this the filling and use the field
equations only in the unchanged regions.

For cuts sufficiently far out, every orbit of the filling communicates
both ways with a fixed timelike orbit on the first outer end. On each
copy retain paths from its fixed compact core by taking the cuts
beyond a common compact region as in \sect{sec:models}.
On the remaining collars add or subtract half a radial unit vector
tangent to a time level from its future unit normal. The model normal
has zero radial component and the metric errors are small in scaled
frames, so these timelike vectors have opposite radial speeds, bounded
away from zero on each fixed truncated collar. This gives travel in
either direction between its spheres. In particular the outer join
connects the two cores. The time costs can depend on the filling.

\subsection{The equation on a closed orbit space}\label{sec:compactgraph}

Consider a spacelike section $\tau=u(y)$ with future normal $n$ and
lapse $L=-g(n,T)>0$. Equivalently $G=\tau-u$ has past timelike
gradient. Normalize $u(y_*)=0$ at a fixed point in the core. Since
$G$ increases along future timelike paths, the two-way communication
just proved bounds the height on a fixed filling. For a bound on
a fixed compact subset of the actual exterior, first take a finite
family of paths from that subset to the reference orbit and back,
using openness and compactness. All sufficiently distant fillings
leave these paths unchanged. Such a height bound is independent of
the filling and of any parameter for which the paths remain timelike.

Let $h,k$ denote the induced metric and second fundamental form and
write $T=Ln+Z_0$. Tracing the tangential Killing equation gives
$\diver_h Z_0=-L\tr k$. On a maximal graph the Killing flow preserves zero
mean curvature, so the Jacobi equation gives
\[
 \Delta_hL=(|k|^2+\Ric(n,n))L .
\]

For later comparison use stationary coordinates $(t,y)$, with
$t$ proportional to $\tau$ on each end. The mean curvature of a
comparison graph $t=b$ is
\[
\mathcal M(b)=\frac1{\sqrt{-\det g}}\partial_i
 \left(\sqrt{-\det g}\frac{g^{ij}b_j-g^{it}}
 {\sqrt{-g^{tt}+2g^{tj}b_j-g^{ij}b_ib_j}}\right).
\]
Equivalently, compute the four-dimensional divergence of its normal
in corotating coordinates, keeping the time derivative. Set
$P=-g^{tt}+2g^{ti}p_i-g^{ij}p_ip_j$, $b^i=g^{ij}p_j-g^{it}$ and
$\mathcal A^i=\sqrt{-\det g}\,b^i/\sqrt P$. Then
\begin{equation}\label{eq:graph-symbol}
\frac{\partial\mathcal A^i}{\partial p_j}
 =\frac{\sqrt{-\det g}}{\sqrt P}
 \left(g^{ij}+\frac{b^i b^j}{P}\right).
\end{equation}
The bracket is the tangential inverse metric restricted to covectors
annihilating $T$. Its kernel is zero since the normal covector takes
value one on $T$. The oriented timelike cone is convex, so the
derivative is positive definite on the whole segment between two
admissible gradients, including where $T$ is spacelike. For an upper
barrier with $\diver\mathcal A(db)\le0$ use $(u-b)_+$ as a test
function. This proves comparison for piecewise smooth weak barriers.
On the closed connected space, testing the difference of two equations
by the difference of the solutions gives uniqueness up to an additive
constant. Reflection of a solution across the joins therefore changes
it by a constant, zero since reflection squares to the identity.
Thus the radial derivative vanishes on every join, and so does
the radial component of $\mathcal A$ since there are no radial cross terms.
We may test its equation on either copy up to the joins.

On the closed connected orbit space $\bar B$ fix a smooth positive
density $\mu_0$ and take the global time $\tau$. The graph equation
is the vanishing of the smooth map
\[
 u\longmapsto \mu_0^{-1}\partial_i\mathcal A^i(x,\dd u)
\]
from the open spacelike set of $C^{2,\nu}$ functions normalized at
$y_*$ to the $C^{0,\nu}$ functions of zero $\mu_0$-mean,
$0<\nu<1$. Each solution is smooth by the graph estimate of
\secref{app:graph}, using \eqref{eq:graph-symbol} on a small
neighborhood of its gradient in each chart. At a solution the derivative
is a divergence operator with smooth density coefficient
\eqref{eq:graph-symbol}, uniformly elliptic on the compact graph.
The closed-manifold argument in the appendix gives a bounded
$C^{2,\nu}$ inverse on mean-zero data after subtracting the value
at $y_*$. Thus the implicit function theorem gives openness.

For the initial existence argument write the filled $g_1$ in the form
\[
 -A^2d\tau^2+h_{ij}(dy^i+Z^i d\tau)(dy^j+Z^j d\tau).
\]
Replace the shift by $\lambda Z$, $0\le\lambda\le1$. At zero shift
the constant-time graph is maximal. When $\lambda>0$ each timelike
path remains so if its time increments are enlarged by $1/\lambda$,
leaving its spatial projection fixed. Near zero, $T$ is uniformly
timelike on the fixed filling, and slow spatial paths suffice. Thus
the height bound holds throughout, with a common temporal function
$\tau$. We prove closedness next.

\subsection{A weighted angle bound}\label{sec:angle}

We give the local form of the angle estimate used here, cf.\
\cite[Appendix B]{Radu}. The number of charts on a scaled sphere
may grow without bound.

\begin{lemma}\label{lem:angle}
Let $\sigma$ be temporal near a compact piece of a maximal hypersurface
$\Sigma$, and write $\alpha=|d\sigma|_{\mathrm{time}}$,
$V=-\nabla\sigma/\alpha$, $v=-g(n,V)$. On $\Sigma\cap\{\sigma\ge0\}$
assume $\alpha\ge a_0>0$, $\sigma\le B$ and uniform pointwise
coordinate bounds for $g,g^{-1},\sigma$ through orders $2,0,3$
respectively. For a constant $\mu$ depending only on these bounds,
\[
\sup_{\Sigma\cap\{\sigma>0\}}\sigma^\mu v
 \le \max\left(2B^\mu,\quad
 \sup_{\partial\Sigma\cap\{\sigma>0\}}\sigma^\mu v\right).
\]
\end{lemma}
\begin{proof}
In a frame based on $V$, both $n$ and a unit tangent vector have
components $O(v)$. Differentiate $-g(n,V)$ twice in a normal frame
of the graph and contract Codazzi. The differentiated normal
contributes $|k|^2v$ and a Ricci term bounded by $Cv^3$ after
pairing with the tangential part of $V$. Mixed terms are bounded by
$C|k|v^2$ and the second derivatives of $V$ contribute at most $Cv^3$.
Thus for any $\epsilon>0$
\[
\Delta_\Sigma v\ge(1-\epsilon)|k|^2v-C_\epsilon v^3.
\]
First derivatives give $|dv|\le |k|_{\mathrm{op}}\sqrt{v^2-1}+Cv^2$.
Set $\eta=\log v$. Since $\tr k=0$, the squares of the two remaining
eigenvalues sum to at least half the square of any chosen one.
Thus for $\epsilon=1/20$,
\[
 |\nabla_\Sigma\eta|^2\le(1+\epsilon)\tfrac23|k|^2+Cv^2,
 \qquad \Delta_\Sigma\eta\ge\tfrac14|\nabla_\Sigma\eta|^2-Cv^2 .
\]
Also $|\Delta_\Sigma\sigma|\le Cv^2$ and
$|\nabla_\Sigma\sigma|^2=\alpha^2(v^2-1)$. At an interior maximum
of $\eta+\mu\log\sigma$ we get
\[
(\mu^2/4-\mu)\alpha^2(v^2-1)\le Cv^2(B^2+\mu B).
\]
For fixed large $\mu$ this forces $v\le2$, proving the bound.
\end{proof}

\subsection{Local regularity and compactness of graphs}\label{sec:graphcompact}

We record the interior estimates also for use at a reflected face.
Consider a Lipschitz weak maximal graph $w$ in smooth boxes with
timelike verticals, bounded slopes and a uniform spacelike margin.
On smaller boxes the slopes and the chords used in difference
quotients stay in a compact part of the admissible region by continuity
and convexity of the oriented timelike conormal cone, with vertical
evaluation fixed at one. The volume density $\mathcal L(x,w,p)$ has
$-\mathcal L_{pp}\ge cI$ there as in \eqref{eq:graph-symbol}.
Apply \secref{app:graph} to the flux and source
$(-\mathcal L_p,-\mathcal L_z)$, with $z$ the vertical variable.
We obtain uniform $C^{1,\alpha}$ estimates on smaller boxes, followed
by smoothness with uniform bounds of every fixed order, using the
corresponding ambient bounds. The first estimate alone will suffice
for the comparison of normals at a limiting face.

We will use the following consequence for scaled equations
$\mathcal M(w)=0$ with the same interior controls. Suppose $w$ tends
uniformly to zero and the equations are uniformly elliptic with
uniformly smooth coefficients near the zero graph. The derivative
bounds imply $w\to0$ in $C^1$ on smaller boxes, so
\[
 \left(\int_0^1 D\mathcal M(sw)\,ds\right)w=-\mathcal M(0)
\]
is a linear uniformly elliptic equation with bounded coefficients
through every fixed order. The interior estimates of
\secref{app:hessian} on smaller boxes $U'\Subset U$ give
\begin{equation}\label{eq:small-graph}
 \|w\|_{C^j(U')}\le C_j\big(\|w\|_{C^0(U)}
                       +\|\mathcal M(0)\|_{C^{j+1}(U)}\big).
\end{equation}

\begin{lemma}\label{lem:graphcompact}
Suppose stationary metrics on the same product converge smoothly
on a fixed filling or on compact subsets of an exhaustion. Let positive
maximal graphs have locally bounded heights and uniformly bounded
normal angles in fixed timelike frames over each slightly enlarged
compact piece along the sequence tail. Then a subsequence converges
smoothly on compact subsets to a global maximal graph with positive lapse.
\end{lemma}
\begin{proof}
Near any interior cluster point take a small box with future
timelike verticals for the limit and the tail metrics. These lines
need not be stationary orbits. Since $\tau-u_i$
increases strictly on these lines, each graph has at most one sheet.
The angle bound gives bounded slopes and a uniform spacelike margin.
Lifting short spatial segments away from the walls gives a common
graph radius by the slope bound and relative closedness. The preceding
interior estimates give smooth subsequential convergence on smaller balls.

For each base point $x$ let $Z_x$ consist of all limiting heights on
subsequences of graph points with bases tending to $x$ and lapses
tending to zero. This set is compact by the height bounds and diagonal
selection. At its largest height, if any, take such a local limit patch.
The nonnegative limiting lapse satisfies the lapse equation with locally
bounded coefficient. It vanishes at the point, hence nearby by
\secref{app:positive}. Thus $T$ is tangent there and a short segment
of the same orbit at larger $\tau$ lies on the patch. Smooth convergence
puts these heights in $Z_x$, a contradiction.

The lapses are therefore bounded away from zero on compact subsets.
Stationary projection is locally invertible on every limit patch.
If some derivative of $u_i$ were unbounded over a compact set, take
a sequence witnessing this and use the height bounds to pass to a
local limit patch. Smooth inversion on a smaller chart contradicts
the divergence since the $u_i$ are single-valued. Diagonal extraction
now proves the assertion.
\end{proof}

On the fixed filling the initial shift deformation has the common
temporal function $\tau$. Shift it by a constant to be at least one
on the compact height tube and apply Lemma~\ref{lem:angle} without
boundary. Lemma~\ref{lem:graphcompact} proves closedness. For the
later deformation we will obtain the required core angles from a
lapse bound and an inverse metric identity.

\subsection{Height bounds independent of the filling}\label{sec:barriers}

Fix $0<p<1$. The timelike paths above bound the heights in the
respective standard times by some $B$ in absolute value on fixed
reference spheres. Work on each fixed $[\delta,1]$. At infinity
write $t=u(x)$, with the reference sphere at $R_0$ large.
On $R_0\le r\le2R$, including the transition to flat space,
\eqref{eq:family-falloff} applies by the radial cutoff.
Admissibility $P>0$ gives $|\dd u|\le C$ since
$(g^{ij})$ is uniformly positive in Cartesian coordinates. Thus $P$
is bounded above and \eqref{eq:graph-symbol} has a uniform positive
lower bound on the segment from zero to $\dd u$, even without an
angle estimate. Also $|\mathcal A(0)|\le Cr^{-2}\log r$.

Test the graph equation on one copy from $R_0$ to the outer join by
$w=(u-B)_+-(-u-B)_+$, which vanishes on the reference sphere.
Its differential is $\dd u$ on $|u|>B$ and
zero elsewhere almost everywhere. Beyond $2R$ the metric is static,
so $\mathcal A(0)=0$ and the contribution to the flux pairing is
nonnegative. On the annulus subtract $\mathcal A(0)$ and use
Cauchy--Schwarz to get
\[
 c\int_{R_0<r<2R}|\dd w|^2
 \le\int_{R_0<r<2R}|\mathcal A(0)|\,|\dd w|
 \le C\left(\int_{R_0<r<2R}|\dd w|^2\right)^{1/2},
\]
since $r^{-2}\log r$ is square integrable there uniformly in $R$.
Extend $w$ by zero inside $R_0$ to the full ball $U=B_{2R}$. Averaging the
line integrals from $x\in U$ to points of $U$, in polar coordinates
about $x$, gives
\[
 |w(x)-w_U|\le C\int_U\frac{|\dd w(y)|}{|x-y|^2}\,dy,
 \qquad w_U=|U|^{-1}\int_U w.
\]
Indeed the outer radial integral divided by $|U|$ is bounded by
$(4R)^3/(3|U|)$. Use the gradient bound within unit distance and
the square integrability of both factors farther away. Taking
$x=0$ first bounds $w_U$. Hence $|u|\le C$ up to $2R$, and on the
remaining static band by comparison with constants.

On the inner ends we give upper barriers, with the corresponding
lower estimates obtained by changing signs. Choose the coefficients
of the varying parts before the reference spheres. A change of the
additive constant acts by a stationary translation with a possible
rotation, so it preserves the sign of the comparison inequality.

At a degenerate end put $b=B+C(x^{-p}-x_0^{-p})$. The model determinant
is $-\Gamma^2\det\gamma$ and the squared norm of $dt-b'\,dx$ is
$-(1-x^4(b')^2)/(\Gamma x^2)$. The angular flux is along $W$ with
invariant coefficient and thus has zero divergence. In stationary
angles one adds a multiple of $Y$ with the same property.
The radial flux is
\[
\sqrt{\det\gamma}\frac{\sqrt\Gamma x^3 b'}{\sqrt{1-x^4(b')^2}},
\]
with derivative of leading order
$-Cp(2-p)\sqrt{\Gamma\det\gamma}\,x^{1-p}$. The scaled slope
$x^2b'=O(x^{1-p})$ ensures strict spacelikeness. On $x=e y$, $z=e t$
the varying part of the graph and its derivatives are $O(e^{1-p})$.
The model mean curvature is bounded above by $-c e^{1-p}$ and the
$C^1$ metric error is $O(e)$. The estimates include the transition.
Flatten at $x=\epsilon/2$, before altering the model coefficients.
In order of increasing $x$ the radial flux jumps from zero to a
negative value. This gives $|t|\le C'(1+x^{-p})$ up to the join.

At a nondegenerate end take $b=B+C_1(\rho_0^p-\rho^p)$. The model
flux density is
\[
\sqrt{C(y)\det\gamma}\,\frac{\kappa^2\rho^2 b'}{\sqrt{1-\kappa^2\rho^2 (b')^2}}.
\]
After division by $C(y)\kappa\rho\sqrt{\det\gamma}$ the mean curvature
is
\[
\frac{\kappa}{\sqrt{C(\vartheta)}\,\rho}
 \partial_\rho\left(\frac{\rho^2 b'}{\sqrt{1-\kappa^2\rho^2(b')^2}}\right),
\]
where $\vartheta$ denotes the angular point. Its leading term is
$-C_1\kappa p(p+1)\rho^{p-1}/\sqrt{C(\vartheta)}$. On $\rho=e y$
with angular scale $e$ and metric $e^{-2}g$, the leading term is
bounded above by $-c e^p$. The errors and their first scaled derivatives
are $O(e)$, including on the cutoff annulus. Flatten in the model as
at a degenerate end. This gives a uniform bound for $|t|$.

At the flattening interfaces the indicated jumps have nonpositive
distributional divergence. On the remaining model bands the constant
barriers have zero radial flux and divergence-free angular flux.
Comparison by \eqref{eq:graph-symbol} thus applies through each join.
The reversed signs give the lower bounds.

\subsection{End angles and asymptotics}\label{sec:endangles}

For the uniform angle estimates take annuli with their buffers in the
unchanged collars. At infinity take $r=e y$, $\tilde t=t/e$ and the
metric $e^{-2}g$ with $e\to\infty$.
At a degenerate end use $x=e y$ and $\tilde t=e t$ with $e\downarrow0$. The
height bounds give $\tilde t=o(1)$ on the graph. The time covector
has timelike length bounded below on every fixed ratio annulus.
Choose a smooth radial cutoff $\chi$ that is zero on the desired
annulus and one at the two edges of a wider annulus. Then
\[
\sigma=\tilde t+\delta_0(1-2\chi)
\]
is temporal for sufficiently small fixed $\delta_0>0$. It is at least
$\delta_0/2$ on the target part of the graph and negative on the
artificial boundary. Lemma~\ref{lem:angle} gives the uniform angle bound.

For the degenerate model a timelike comparison field in the scaled
coordinates is $\partial_{\tilde t}-yW$, of square $-\Gamma y^2$.
It remains timelike for
the approximating metrics. On every short such line, the defining
function $G_i$ has opposite signs at $\tilde t=\pm\eta$ for fixed
small $\eta$ and sufficiently small $e$, because the height bound
holds for all stationary angles. Strict monotonicity gives a unique
intersection. The elliptic interior estimates imply smooth convergence
to the zero-time graph on the entire scaled annulus. The field
$\partial_t-xW$ gives compatible local graphs on adjacent annuli.
In particular the limiting end is a complete cylinder asymptotic to
the model section. The stationary field is proportional to
$e\partial_{\tilde t}+\Omega Z$ and its angular part is tangent to the
limit section. Hence $L\to0$. In the scaled frames $dL$, the second
fundamental form and the restrictions of smooth model Maxwell fields
are bounded.

For the nondegenerate end the time bound $|t|\le B_0$ need not improve
under scaling. On $\rho\sim e$ set $z=\log(\rho/e)$. The timelike
length of $dt$ is $(1+O(\rho))/(\kappa\rho\sqrt C)$ and
$|dz|\sim1/\rho$. Fix $c>0$ sufficiently small that $dt\pm c\,dz$
are uniformly timelike relative to $\rho^{-1}$. Use
\[
\sigma=t+B_0+2-c\sqrt{1+z^2}.
\]
This is at least one for $|z|\le1$ and negative on the graph at
$|z|=H$ for a sufficiently large fixed $H$. In $e^{-2}g$ use angular
normal charts of radius $e$. The coefficients, their inverses and
the derivatives needed in Lemma~\ref{lem:angle} are uniformly bounded
in these local charts, with constants allowed to depend on $H$.

Thus on each sufficiently small fixed sphere we have an angle bound
independent of its radius once $\epsilon$ is small enough for the
whole logarithmic annulus to be retained. These estimates use no
lapse bound on the core.

At infinity on $r\sim R$ the scaled graph $z=t/R$ has height
$O(R^{-1})$. By \eqref{eq:family-falloff} the scaled mean curvature
of the zero section is $O(R^{-2}\log R)$ with scaled derivatives.
Thus \eqref{eq:small-graph} gives, in the original coordinates,
\begin{equation}\label{eq:decaygraph}
 t=O_3(1).
\end{equation}

\subsection{Reflection at the compact faces}\label{sec:reflection}

The reflection in \sect{sec:fill} was across an artificial join on
each fixed filling. Here we reflect a limiting graph across the actual
compact face at a nondegenerate end. This gives regularity at the face
and a smooth metric on the double used in \sect{sec:paired-energy}.
First arrange a smooth ambient extension invariant
under $J:(X^0,X^1,y)\mapsto(-X^0,-X^1,y)$. In the adapted null
coordinates of \sect{sec:nondeg} the invariant model depends on the
product of the two null coordinates and is unchanged by this
reflection. The part flat at both axes can be reflected into the
opposite quadrant and set to zero in the other two. Equivalently,
in normal exponential coordinates take a smooth extension $g_e$.
By the Taylor expansion of \sect{sec:endpot}, $g_e-J^*g_e$ is flat
at the zero section. On the punctured normal plane choose a smooth
function of direction $\chi$ equal to one on the closed exterior
quadrant and zero on the opposite one, with $\chi\circ J=1-\chi$.
Use $\chi g_e+(1-\chi)J^*g_e$. Each differentiation of $\chi$ costs
only a finite radial power, so the extension is smooth and remains
Lorentzian on a smaller neighborhood. The same construction applies
uniformly to smooth compact families with this Taylor symmetry,
since each fixed-order flatness estimate is then uniform.

The height bound and timelikeness of $\partial_t$ give a graph
$t=t(\rho,y)$ in corotating coordinates by the vertical-line
argument. The regular and scaled frames are related by bounded
boosts since $|t|\le B_0$. The end angle bound thus gives bounded
unit normals and a common spacelike margin in regular coordinates.
At fixed $y$, if $\dd X^1/\dd\rho=0$
along the graph, a nonzero tangent would be parallel to the timelike
$\partial_{X^0}$. As $X^1=\rho\cosh(\kappa t)>0$ tends to zero
at the face, it is strictly increasing along each ray. Hence on
a fixed half-cylinder we have a uniformly spacelike Lipschitz graph
\[
 X^0=w(X^1,y),\qquad |w|\le X^1\tanh(\kappa B_0).
\]

Extend $w$ oddly. By the isometry $J$, the first variation on a whole
ball equals that on the original half with test function
$\varphi(X^1,y)-\varphi(-X^1,y)$. It vanishes on the interface.
Introducing a cutoff of width $b$ there costs $O(b)$ since the
test is $O(b)$, the cutoff derivative is $O(b^{-1})$ and the first
derivatives of the volume integrand are bounded. Thus the extension
solves the weak equation on the whole ball. The reflected slopes
retain the same spacelike margin. Thus \sect{sec:graphcompact}
applies across the interface, giving uniform $C^{1,\alpha}$ bounds
on smaller full boxes and then smoothness.
The reflection acts on
the graph by $(X^1,y)\mapsto(-X^1,y)$. Its fixed set is totally
geodesic, and any induced metric preserved by this reflection has a
smooth double.

\subsection{The original maximal section}\label{sec:originalgraph}

\begin{proposition}\label{prop:originalgraph}
The original exterior admits a smooth maximal section with positive
lapse, the bound \eqref{eq:decaygraph} at infinity, a complete
asymptotically cylindrical end at each degenerate component and a
smooth compact face at each nondegenerate component. Its lapse tends
to zero at every inner end.
\end{proposition}
\begin{proof}
Take $s=1$. On each filling use the graph obtained by the initial shift
deformation. On every enlarged fixed true region the original paths
bound heights and the matched physical time is temporal. Add a
constant as above and apply Lemma~\ref{lem:angle} with the bounds
at the artificial boundaries supplied by \sect{sec:endangles}.
Lemma~\ref{lem:graphcompact} as $R\to\infty$ and
$\epsilon\to0$ gives a global section. The preceding end arguments
give its asserted regularity. At a compact face the stationary field
is tangent to the sphere, so the lapse is zero.
\end{proof}

\section{Construction of the horizontally maximal section}\label{sec:horizontal-section}

We first obtain strict mass positivity from the original maximal
section. We then represent horizontal maximality by a conformal
change of a stationary metric. The contact inequality will supply a
lapse bound from which we obtain the core angles in
Lemma~\ref{lem:graphcompact}.

\subsection{Mass and the projective denominator}\label{sec:mass}

Let $v_o$ be the graph of Proposition~\ref{prop:originalgraph}. Denote
its lapse, shift and second fundamental form by $N_o,X_o,k_o$. Then
\[
\Delta N_o=(|k_o|^2+\operatorname{Ric}(n_o,n_o))N_o,\qquad N_o=-g(T,n_o)>0 .
\]
At infinity in the rest frame let $\theta$ denote the spatial part of
$-T^\flat/f$ and write $w_o=dv_o+\theta$. By \eqref{eq:decaygraph},
$w_o=O_2(R^{-1})$ in Cartesian components, where $R$ is the Euclidean
radius. The induced metric is $f^{-1}\gamma-f w_o\otimes w_o$ and
the length of the graph conormal gives
\[
N_o=\sqrt f\,(1-f^2|w_o|_\gamma^2)^{-1/2}
     =1-M/R+O_1(R^{-2}\log R).
\]
Thus $N_o\partial_\nu N_o=M/R^2+O(R^{-3}\log R)$, and with area
element $R^2(1+O(R^{-1}))\,d\Omega$ the limiting flux is $4\pi M$.

First suppose there were no inner end. The integral of the globally
closed form $H$ of \eqref{eq:closed} over a large sphere would be zero.
The imaginary part has limiting absolute value $8\pi|M|$ by
\eqref{eq:rest}, since $\bar\Phi\F$ has vanishing limiting flux and
the leading term of $*dT^\flat$ comes from $g_{tt}$. Thus $M=0$.
Multiplication of the lapse equation by $N_o$ and integration yield
$N_o=1$, $k_o=0$ and $F=0$. On the stationary translates of the
graph the unit normal has dual $-d(\tau-v_o)$. It is geodesic
by closedness and unit length, and parallel along the leaves since
$k_o=0$. The local product is Ricci flat. Hence the complete simply
connected section is Ricci flat, thus Euclidean in dimension three.
The shift is a decaying Euclidean Killing field, hence zero since
such fields are affine. We obtain Minkowski space. It cannot have boundary
in a connected smooth extension. A short geodesic from an interior
point to a first boundary point in a normal box would contradict
geodesic completeness. This contradicts the black hole hypothesis.

There is therefore at least one inner end. The lapse vanishes at
the compact faces and tends to zero on the cylindrical ends. Its first
derivatives tend to zero there by interior estimates for the lapse
equation on fixed-length annuli. The maximum principle gives
$0<N_o<1$, and hence $f=N_o^2-|X_o|^2<1$. Integrating as above, the
inner fluxes vanish since the cross-sectional areas stay bounded.
We obtain
\begin{equation}\label{eq:masspositive}
 4\pi M=\int\bigl(|dN_o|^2+N_o^2(|k_o|^2+\Ric(n_o,n_o))\bigr)
                      \,d\mu_{h_o}>0 .
\end{equation}
Choose units with $M=1$ and apply one duality rotation so that the
total complex charge is a nonnegative real number $\beta$.

Since $2\re U=1-f+|\Phi|^2$, we have $\re U>0$ in the interior.
At each inner end $T$ is a sum of a null generator component and a
screen component, so $f\le0$ there. The smooth limiting potentials
give $\re U\ge1/2$ there. Thus $D=|s+(1-s)U|^2$ and $1-\lambda f$
are positive at finite points and on the inner ends, locally uniformly
for $0\le s\le1$.

\begin{remark}[Empty exterior boundary]\label{rem:flat}
If we replace only $\partial\D\ne\varnothing$ by
$\partial\D=\varnothing$, the exterior is Minkowski space with
$F=0$. Indeed $\D$ is then the entire spacetime component of the end,
so $S_0=S$ and $\partial S=\varnothing$. Any other asymptotically
flat end would lie wholly in $S_0$, contradicting the finite planar
projection bound \eqref{eq:open-projection}. Take $S_1=S$ without
deformation. Its projection is proper and onto by the degree-one
argument of \eqref{eq:degree-one}. Outside the projection of the compact
core only the distinguished tail remains, embedded in the quotient
by timelikeness and acausality. Thus there is no inner end.
The time matching in \secref{sec:match} and the proof of
Proposition~\ref{prop:originalgraph} now use only the outer collar.
The two truncated copies are connected by their outer join, and
the outer height and angle bounds suffice for $R\to\infty$.
The zero-mass argument above therefore applies. Conversely the
standard time translation and a flat time slice give this case.
\end{remark}

\subsection{A metric for the graph equation}\label{sec:sharp}

Resume the notation of \sect{sec:horizontal-geometry} with $a=\sqrt{1-s^2}$ and
$\lambda=(1-s)/(1+s)$. From now on $L$ denotes the factor $L_s$,
and lapses are denoted by $N$ with appropriate subscripts. In three dimensions
the conformal factor $L^{-2/3}$ multiplies the induced volume by
$L^{-1}$, cancelling the spatially varying factor $L$ in the shift.
Accordingly define
\begin{equation}\label{eq:sharp}
 \begin{aligned}
 L&=\frac D{1-\lambda f},\qquad g_\sharp=L^{-2/3}g_b,\\
 g_b&=D\left[g-\frac{\lambda(2-\lambda f)}{(1-\lambda f)^2}
                   T^\flat\otimes T^\flat\right].
 \end{aligned}
\end{equation}
The determinant factor in the rank-one modification of $g$ is
$(1-\lambda f)^{-2}$, so the metrics are Lorentzian. The subtracted
tensor is positive semidefinite. Every timelike path for $g$ stays
timelike, with time orientation chosen by continuity. In particular
the path and height bounds of \sect{sec:maximal-graphs} apply on the true regions.

Every positive spacelike section for $g_\sharp$ is spacelike for $g$.
The metric induced by $g_b$ is exactly $h$ in \eqref{eq:horiz}.
On such a section, for $s<1$,
\begin{equation}\label{eq:lapse-scaling}
X_b=(L/a)X,\qquad N_b=(L/a)N,\qquad N_\sharp=(L^{2/3}/a)N,\qquad
 Lm=(1+s)^2/2.
\end{equation}
Indeed the restriction of $g_b(T,\cdot)$ is $D\xi/(1-\lambda f)^2$,
whereas $X^\flat=a\xi/(1-\lambda f)$. The induced volume element
of $g_\sharp$ is $L^{-1}d\mu_h$ and its shift is $X_b$. Hence
maximality in $g_\sharp$ is equivalent to $\diver_h X=0$, that is,
$\tr K=0$ by \eqref{eq:acceleration}. The calculation uses only horizontal
quantities and so applies for arbitrary periods. At $s=1$ we have
$g_\sharp=g$.

We record how a lapse bound controls core angles. In the true
region, on the same stationary product for every parameter, put
$q_0(s)=1-\lambda_s f$, $c_s=\lambda_s(2-\lambda_s f)$ and
$H_s=D_s L_s^{-2/3}$. Since $q_0(s)^2+fc_s=1$, multiplication of
the rank-one matrices gives
\[
 H_s g_{\sharp,s}^{-1}=g^{-1}+c_s T\otimes T .
\]
For positive graphs at parameters $s_i\to s_*$ let $G_i=\tau-u_i$.
On the whole stationary tube over their true region,
$\dd G_i(T)=1$ and $g_{\sharp,s_i}^{-1}(\dd G_i,\dd G_i)=-N_{\sharp,i}^{-2}$
by stationarity. Hence at any other parameter $t$ there,
\begin{equation}\label{eq:rank-time}
 H_t g_{\sharp,t}^{-1}(\dd G_i,\dd G_i)
     =-H_{s_i}N_{\sharp,i}^{-2}+c_t-c_{s_i}.
\end{equation}
On a fixed compact orbit block suppose $N_{\sharp,i}\le C$.
There $H_s$ is bounded above and below by positive constants near
$s_*$, including at $s_*=0$ by \sect{sec:mass}. If $H_s\ge h_*>0$,
choose one sufficiently late index $i$ such that
$|c_t-c_{s_i}|<h_* /(2C^2)$ on the block for all $t$ near $s_*$.
Then this fixed $G_i$ is temporal with a common margin, its sign
fixed by the original future timelike cone. On the compact height
tube its derivatives through order three are bounded. Shift it by
a constant to be at least one there. Any controlled rim angles also
bound angles relative to its normalized gradient observer by compact
frame comparison. Lemma~\ref{lem:angle} now gives the desired bound.
This uses no estimate of the coordinate derivatives of the varying
$G_i$ and applies only on true regions.

To verify \eqref{eq:family-falloff}, put $q_0=1-\lambda f$ and
$A_0=D L^{-2/3}$. In the original time and length units,
\[
 (g_\sharp)_{t\mu}=A_0 g_{t\mu}/q_0^2,\qquad
 (g_\sharp)_{ij}=A_0(g_{ij}-\lambda(2-\lambda f)g_{ti}g_{tj}/q_0^2).
\]
On $[\delta,1]$ the factors $q_0,L,A_0$ approach respectively
$2s/(1+s)$, $L_\infty=s(1+s)/2$ and $s^2L_\infty^{-2/3}$ with
$O_\infty(r^{-1})$ errors by \eqref{eq:rest}. Normalizing the constant
diagonal blocks gives the claimed bounds, with independent coefficients
at order $1/r$. In the original units $-g_b(T,T)\to L_\infty^2/s^2$.

At the inner ends the models are uniform on
$[0,1]$. At a degenerate end, in $x=e y$, $t=z/e$ write
$T=e\partial_z+Y$ in the time units of the end. Then
$f_H=-\gamma(Y,Y)$, and the limiting covector is
$\gamma(Y,\dd\vartheta+yW\,dz)$. In the limiting $g_\sharp$ replace
$\gamma$ in \eqref{eq:near} by
\begin{equation}\label{eq:angularmetric}
 \gamma_\lambda=\gamma-
   \frac{\lambda(2-\lambda f_H)}{(1-\lambda f_H)^2}
   Y^\flat_\gamma\otimes Y^\flat_\gamma
\end{equation}
and multiply the whole model by $D_H L_H^{-2/3}$. The angular metric
changes only in the $Y$ direction, there by the positive factor
$(1-\lambda f_H)^{-2}$, and is unchanged where $Y=0$.
All factors are $Y,W$-invariant by \sect{sec:endpot}. The zero-time
graph remains maximal and the scaled error is $O(e)$ with derivatives.
At a nondegenerate end the normal plane
acquires the factor $D_H L_H^{-2/3}$ and the angular metric the
corresponding rank-one change. The sphere metric along each null
axis is independent of its affine parameter, and the corner remains
totally geodesic. The same assertions hold for $g_b$ with the
conformal factor omitted. The covector $dt$ is timelike on small
collars. The fields $\partial_t$ at a nondegenerate end and
$\partial_t-xW$ at a degenerate one give the required
timelike lines.

\subsection{The normals on the comparison spheres}\label{sec:normals}

We will first continue on a single filling over $[\delta,1]$ for
fixed $\delta>0$. The comparison spheres are chosen for this whole
interval, before continuation. Only then will we let $\delta$ tend
to zero, choosing a new filling and one graph for each lower endpoint.

Fix $\delta>0$ and use the fillings of \sect{sec:fill} for the family
$g_\sharp$, $\delta\le s\le1$. The original stationary coordinates
and the flow of $T$ are fixed. The outer changes of units are smooth
and bounded in both directions on this interval, and the inner
angular velocities are those of $T$. Use the same radial cutoffs
and identifications at the joins. The filling at $s=1$ is the one
used for the shift deformation.

\begin{lemma}\label{lem:comparison}
Given a compact part of the open exterior and $\eta>0$, choose
comparison spheres beyond that part, with fillings cut farther out.
The choices can be made so that every existing normalized positive
maximal graph on those fillings for $s\in[\delta,1]$ satisfies
\begin{equation}\label{eq:spherenormals}
 |N_b-(1+s)/2|<\eta\quad\text{on the outer sphere},\qquad
 |N_b|<\eta\quad\text{on every inner sphere}.
\end{equation}
Use $r=\sqrt R$ at infinity and $x=\sqrt\epsilon$ at degenerate
ends. At each nondegenerate end first choose a fixed small $\rho=d$.
The conclusions hold for all sufficiently large $R$ and sufficiently
small $\epsilon$ after these choices.
\end{lemma}
\begin{proof}
Consider any sequence of receding fillings, such graphs and parameters,
and extract a convergent parameter subsequence. At infinity and at
a degenerate end the scaled heights tend to zero. The angle bounds
of \sect{sec:endangles} and interior estimates give convergence of
normals to those of the model sections. At infinity
$-g_b(T,T)\to L_\infty^2/s^2$ in the sense of vanishing difference
along this sequence, with $L_\infty/s=(1+s)/2$. At a degenerate end
the limiting angular part of $T$ is tangent to the zero-time section
and its time component vanishes.

At a nondegenerate end the height bound $|t|\le B_0$ holds at all
stationary angular labels. Hence each corotating timelike vertical
meets the graph once, by the opposite signs of its defining function
outside the time bounds and strict monotonicity. At each sufficiently
small fixed radius the two-sided logarithmic annulus of
\sect{sec:endangles} is eventually in the true region. Indeed choose
the radius with its outer buffer inside the collar and then take
$\epsilon$ smaller than its inner buffer. The angle bound is independent
of the center radius, although the threshold for $\epsilon$ may depend
on it. On each fixed closed subannulus slightly enlarge the domain.
There $\partial_t$ is uniformly timelike, and the angle bound gives
bounded slopes with strict spacelike margin. By \sect{sec:graphcompact}
and diagonal extraction there is a limiting maximal graph on the
punctured collar, with the same height and frame bounds. This step
uses no lapse estimate on the core.

Every such limit satisfies a common $C^{1,\alpha}$ bound in smaller
regular boxes by \sect{sec:reflection}. In detail, write $x=X^1$,
$X^0=w(x,y)$. The bounded boost gives bounded regular normals, and
the increasing ray coordinate $x=\rho\cosh(\kappa t)\ge\rho$ covers
a common interval starting at zero. Dividing the unit conormal by
its pairing with the uniformly timelike $\partial_{X^0}$ gives
$\dd X^0-w_x\dd x-D_yw$, with bounded components and squared
norm separated from zero. The odd weak reflection therefore has
uniform ellipticity and coefficient bounds in
\eqref{eq:graph-quotients}, on finitely many fixed charts covering
the face. Only the first H\"older estimate there is needed.
The trace $w(0,y)=0$ gives $D_yw(0,y)=0$. With $T$ a fixed positive
multiple of the boost field plus angular rotation, the displayed
conormal evaluates on it, up to this fixed factor, as
\[
 \kappa(x-w w_x)-\Omega D_yw(Z_{\rm ax})=O(x^\alpha).
\]
Normalization in $g_b=L^{2/3}g_\sharp$ costs a bounded factor.
Consequently every such limit satisfies $|N_b|\le C\rho^\alpha$,
including at angular zeros.

At each of the finitely many nondegenerate ends take $d$ so small
that $Cd^\alpha<\eta/2$ and the sphere and buffer lie as required.
A violation on a fixed such sphere for arbitrarily distant fillings
would pass by $C^1$ convergence near that sphere and compactness of
the angular centers to a violating collar limit. This gives the
claimed uniform choices.
\end{proof}

\subsection{Continuation to the zero parameter}\label{sec:continuation}

\begin{proposition}\label{prop:hgraph}
At $s=0$ the open exterior has a smooth horizontally maximal section
with $0<N\le m$.
\end{proposition}
\begin{proof}
\emph{Continuation on a fixed filling.}
Fix $0<\delta<1$. Let $q=m^2-N^2$ on the true region between the comparison spheres.
By \eqref{eq:lapse-scaling} the quantity that continues to $s=1$ is
\[
L^2q=(1+s)^4/4-a^2 N_b^2 .
\]
Its model values at the outer and inner spheres are respectively
$s(1+s)^3/2$ and $(1+s)^4/4$. On $[\delta,1]$ both are bounded
below by $b_\delta=\delta(1+\delta)^3/2>0$. Under
\eqref{eq:spherenormals} the errors are at most $2\eta+\eta^2$ and
$\eta^2$, respectively. Choose $2\eta+\eta^2<b_\delta/2$.
By Lemma~\ref{lem:comparison} first fix the nondegenerate radii,
then a sufficiently distant filling retaining the required true
regions and communication paths. Every existing normalized positive
maximal graph on this filling has $L^2q\ge b_\delta/2$ on the spheres.

For this filling consider the set of parameters with a normalized
positive maximal graph and $L^2q>0$ on the entire closed region
between the spheres in the first copy. It contains $s=1$, where
$L^2q=4$. It is open
by \sect{sec:compactgraph} and compactness of the region. Suppose
a sequence in it converges to $s_*<1$. On the true region in question
\begin{equation}\label{eq:lapse-bound}
N_\sharp \le \frac{(1+s)^2}{2a\,L^{1/3}},
\end{equation}
which is uniformly bounded on the tail of the sequence. The annular
estimates of \sect{sec:endangles} bound the angles on the comparison
spheres, with their buffers in the unchanged regions. Apply
\eqref{eq:rank-time} and Lemma~\ref{lem:angle} inside these spheres
on the first copy. Reflection gives the same bounds on the other copy.
It remains to cover the bands between corresponding spheres through
the joins. Here $\tau$ is temporal throughout the parameter interval.
Add a constant to make it at least one on the bounded height tube
and apply Lemma~\ref{lem:angle} with the same boundary bounds. Its
constants on these compact bands may depend on the fixed filling.
Lemma~\ref{lem:graphcompact} now gives a limiting positive graph. On
its true comparison region $q\ge0$, strictly so on the spheres. This
region is connected since the removed end collars retract to their
attaching spheres. Proposition~\ref{prop:contact} excludes an
interior zero. The other possible limit $s_*=1$ already belongs to
the set. Closedness proves existence down to $\delta$.

\emph{Limit on the open exterior.}
Now take $\delta_j\downarrow0$. For each $j$ choose a filling far
enough for this parameter interval, with the true comparison region
containing the $j$th compact set of a fixed exhaustion and with
the paths giving its height bounds unchanged. Use the graph at
$s_j=\delta_j$. On each fixed compact set $L$ has a positive lower
bound and $a\to1$, so \eqref{eq:lapse-bound} again bounds $N_\sharp$.
At a fixed sufficiently large outer sphere $T$ is strictly timelike
for the limiting metric. There the angle with the stationary
observer is controlled by $N_\sharp/\sqrt{-g_\sharp(T,T)}$.
At fixed small inner spheres the angle bounds are uniform down to
$s=0$. Indeed the reference heights use fixed paths timelike for
$g$ and hence for all $g_\sharp$, and the inner models and errors
are uniform on $[0,1]$. On each such enlarged fixed block use
\eqref{eq:rank-time} with its own fixed index and
Lemma~\ref{lem:angle} with these boundary bounds. This requires
no uniform outer asymptotic estimate down to zero. Diagonal
extraction by Lemma~\ref{lem:graphcompact} gives a global positive
section and the compact limits give $0<N\le m$.
\end{proof}

\subsection{Inner boundary values and rates}\label{sec:innerdata}

At a nondegenerate face the reflection of \sect{sec:reflection}
preserves both $g_\sharp$ and $g_b$. The face is a totally geodesic
sphere in $h$, with $X$ tangent and $N=0$. At the corner $F$,
$dT^\flat$ and their duals have no mixed normal--tangential components
by \sect{sec:endpot}. Since $T$ is tangent to the sphere,
$V\mapsto V-\lambda g(T,V)T/(1-\lambda f)$ preserves the splitting
and is the identity on the normal plane. The horizontal $E_i,B_i$
are therefore normal to the sphere. The relation $mc=B+Q$ implies
that $c$ is normal and $Z$ tangent.

To quantify convergence at a degenerate end put
$\alpha=\exp(xtW)\vartheta$ on the sphere. This action is the identity when
$k=0$, irrespective of $\Omega$. In $x=e y$, $z=e t$,
holding $y,\alpha$ fixed gives the timelike lines of $\partial_z-yW$.
Up to pullback by the sphere isometry the angular differential
$\dd\vartheta+yW\,dz$ becomes $\dd\alpha-zW\,dy$. This formula holds
in smooth sphere charts also at the poles.
By the sign and monotonicity argument of \sect{sec:endangles} these
lines give a unique graph $z=z_e(y,\alpha)$ on each fixed ratio
annulus. Its height is $O(e^{1-p})$ for any fixed $0<p<1$.
The zero section is maximal in the model, with metric errors $O(e)$
through every fixed order. The uniform angle bounds and
\eqref{eq:small-graph} therefore give
$\|z_e\|_{C^j}\le C_j e^{1-p}$ on smaller annuli.
The angle $\alpha$ is consistent across scales. With $\ell=-\log x$
and any $0<\sigma<1$ we conclude that
\begin{equation}\label{eq:cylinder-decay}
\begin{aligned}
 h &=
 D_H\Gamma\,d\ell^2+D_H\gamma_\lambda+O_{C^j}(e^{-\sigma\ell}),\\
 N &=O_{C^j}(e^{-\sigma\ell}).
 \end{aligned}
\end{equation}
The formula is tensorial on the sphere. The factor $L_H^{-2/3}$
is absent because $h$ is induced by $g_b$. For the lapse, pair
$T=e\partial_z+Y$ with the normal, use orthogonality
of the limiting angular part and apply $N=aN_b/L$. The same argument
without rescaling gives $N_o=O_{C^j}(e^{-\sigma\ell})$ for the original
metric. The field pullbacks in \sect{sec:horizontal} give bounded
derivatives of all orders without division by $N$. Thus each such
end is complete with uniformly bounded volume on fixed-length annuli
and limiting metric of the form $V^2d\ell^2+\gamma_*$ on
$\R\times S^2$.

\subsection{The distinguished cylindrical end}\label{sec:outerexp}

We now work at $s=0$, $a=1$. Write $r=|x|$, $\rho=\log r$ and
$h_0=d\rho^2+d\Omega^2$. Use $O_*(r^{-p})$ for bounds on fixed-width
$\rho$-annuli with all required derivatives, allowing fixed powers of
$\log r$. In the harmonic coordinates of \sect{sec:rest} we have
\begin{equation}\label{eq:outer-leading}
 \gamma_{ij}=\delta_{ij}+O_*(r^{-2}),\qquad
 \Phi=\beta/r+O_*(r^{-2}),\qquad U=r^{-1}+O_*(r^{-2}).
\end{equation}
Here $\gamma_{ij}$ are Cartesian components. As a cylindrical one-form
$\theta=O_*(r^{-1})$. On this end put
\[
 \Lambda=\sqrt{f/D},\qquad G=\gamma/\Lambda^2,\qquad
 P_2=-A,\qquad C=\Phi/U .
\]
Then $P_2-ib=1/U-1=r+O_*(1)$ and $C=\beta+O_*(r^{-1})$.
By \eqref{eq:scalars} and \eqref{eq:potgrad},
\[
 \Lambda^2=P_2^2+b^2+|C|^2-1,\qquad
 m=P_2+1-|C|^2/2,\qquad L=1/(2m).
\]
Thus $\Lambda-P_2=O_*(r^{-1})$, $m-\Lambda=O(1)$,
$G=h_0+O_*(r^{-1})$ and $\sigma=\Lambda L=1/2+O_*(r^{-1})$.
For the graph $\tau=v(x)$ set
\[
 V=\sigma(dv+\theta),\qquad w=(1-|V|_G^2)^{-1/2}.
\]
Then $h=G-V\otimes V$, $N=\Lambda w$ and
$X=-\Lambda w^2 V^\sharp_G$. The bound $N\le m$ gives
$|V|=O(r^{-1/2})$. Integrating radially and comparing on spheres,
$v$ has a constant limit, which we subtract, so $v=O(r^{-1/2})$.
To obtain the boundary flux in \eqref{eq:outer-flux} and the growing
spinor in \sect{sec:spinors} we will improve the bound on $V$ by
another half power, up to logarithms. The exact harmonic time on the
outer end will remove the divergence of $\theta$ in this step.
Horizontal maximality gives $\diver_G(\Lambda w V^\sharp_G)=0$.
Since $G=\gamma/\Lambda^2$ in dimension three, this reads
\[
 \diver_\gamma\big(\zeta(dv+\theta)\big)=0,\qquad \zeta=\sigma w.
\]
On fixed annuli in $x=Ry$ take the divergence with $R^{-2}\gamma$,
keeping $G$ in $w$. Both metrics and their inverses are uniformly
smooth. On a fixed ball of small slopes the flux including the
density has uniform derivative bounds and its slope derivative is
symmetric uniformly positive. Since $d_yv$ is small,
\secref{app:graph} applies. At zero height the divergence is
$O_*(R^{-1})$ in these variables by the bound for $\theta$.
Thus \eqref{eq:small-graph} gives $v=O_\infty(r^{-1/2})$ and
$w-1=O_\infty(r^{-1})$.

The time of \sect{sec:match} is harmonic here, so $\diver_\gamma\theta=0$
by \sect{sec:rest}. For the flat Laplacian this yields
\[
 \Delta v=(\Delta-\Delta_\gamma)v
          -\langle d\log\zeta,dv+\theta\rangle_\gamma
          =O_*(r^{-7/2}).
\]
Indeed in Cartesian components $\gamma-\delta=O_*(r^{-2})$,
$\dd\log\zeta=O_*(r^{-2})$ and $\dd v+\theta=O_*(r^{-3/2})$,
since a cylindrical one-form gains a factor $r^{-1}$ in these
components. Absorb the logarithms to bound the source by
$O_\infty(r^{-2-4/3})$.
Since $v\to0$, the Newton estimate of \sect{sec:rest} with $2b=4/3$
gives $v=c_0/r+O_\infty(r^{-4/3})$. Hence $V=O_*(r^{-1})$.

It follows that $N=\Lambda+O_*(r^{-1})$ and $X=O_*(1)$.
Divide the last two rows of \eqref{eq:potgrad} by $N$ and solve
for the fields. The coupling $X\times(\cdot)/N$ is $O_*(r^{-1})$,
so the inverse is uniformly bounded with scaled derivatives.
Since $dP_2=O(r)$, $db=O_*(1)$ and $dC=O_*(r^{-1})$, this gives
$E=O(1)$, $B=O_*(r^{-1})$ and $E_1,B_1=O_*(r^{-2})$.
In particular
\[
 E=\frac{\dd P_2+X\times B}{N}
   =\dd\log\Lambda+O_*(r^{-2}),
\]
using $\Lambda-P_2=O_*(r^{-1})$ with its derivatives.
Now $mc=B+Q$, $Z=X\times c$ and $NK=-\operatorname{sym}D^H X$
give $c,Z=O_*(r^{-2})$ and $K=O_*(r^{-1})$. Thus
\begin{equation}\label{eq:outerdata}
 \begin{aligned}
 h&=h_0+O_*(r^{-1}),\qquad
   (\Lambda^2 h)_{ij}=\delta_{ij}+O_*(r^{-2}),\\
 E-(bc\pm Z)/2&=\dd\log\Lambda+O_*(r^{-2}),\qquad
 \dd\log\Lambda=\dd\rho+O_*(r^{-1}).
 \end{aligned}
\end{equation}
The second metric estimate follows in Cartesian components from
$\Lambda^2 h=\gamma-\Lambda^2 V\otimes V$, since $V_i=O_*(r^{-2})$
in these coordinates.

\section{A scalar flux comparison}\label{sec:paired-energy}

Write $\Sigma$ for the horizontal section at $s=0$ with its compact
faces included. If there are such faces, form the double $P$ across
all of them. Otherwise put $P=\Sigma$. For a real test function on
$P$, write $v,w$ for its restrictions to the original and reflected
halves, both viewed on $\Sigma$. In the absence of a reflected copy
put $w=0$. Two requirements on a flux will be important. It must
give the precise boundary term at infinity and must cancel at every
face. We allow the coefficient of the electric field in this flux to
depend on the relative size of the two values.

\subsection{The two fields}

All products are taken in $h$. At $s=0$ we use $a_1+ij$ for the
first potential $p+ij$ of \eqref{eq:scalars}, and reserve $p$ for
$P_2=-A$ of \sect{sec:outerexp}. Write $n=N$ and
\[
 u=a_1^2+j^2,\qquad m=p+1-u/2,\qquad
 P_1=a_1E_1+jB_1,\quad Q=a_1B_1-jE_1,\quad S=|E_1|^2+|B_1|^2 .
\]
Equations \eqref{eq:potgrad}, \eqref{eq:mc}, \eqref{eq:lapse-derivative}
and \eqref{eq:hdiv}, together with horizontal maximality, give
\begin{equation}\label{eq:paired-data}
\begin{aligned}
 B&=mc-Q,\qquad W_0:=|X|^2+b^2=1+n^2-p^2-u,\qquad \tr K=0,\\
 dp&=nE-X\times B,\qquad db=-nB-X\times E,\\
 dn&=pE-KX-bB-P_1-nZ/2,\qquad Z=X\times c,\\
 \diver E&=c\cdot db,\qquad\diver c=0 .
\end{aligned}
\end{equation}
Here $0\le n\le m$ and $m>0$ by Proposition~\ref{prop:hgraph} and
the regularity at the faces. For any one-form $F$ write
\[
 h_F=R_h/2-|F|^2-2\diver F .
\]
Define $E_*=E-bc/2$ and $E_\pm=E_*\mp Z/2$. We have
$2\diver E_*=c\cdot db=-nB\cdot c+E\cdot Z$. Using
$|Z|^2+(X\cdot c)^2=|X|^2|c|^2$ in \eqref{eq:gaussh} gives
\begin{equation}\label{eq:bothsigns}
 \begin{aligned}
 H(z)&=\tfrac12|K|^2+S+|B|^2+
       [(-p+nz)B+Q]\cdot c-\tfrac14(n^2+W_0)|c|^2,\\
 h_{E_+}&=H(1),\qquad h_{-E_-}=H(-1).
 \end{aligned}
\end{equation}
Wherever $v^2+w^2>0$, using $E_+$ for $v$ and $-E_-$ for $w$
would give the weighted sum
\[
 v^2 H(1)+w^2 H(-1)
 =(v^2+w^2)H\left(\frac{v^2-w^2}{v^2+w^2}\right).
\]
We need positivity of $H$ on $[t,1]$ for a threshold $t$. Below this
threshold we will use the same field $Y$ for both tests. Set
\[
 k=\tfrac45,\qquad \delta=\frac1{p+2}=\frac1{1+m+u/2},\qquad
 t=k\delta n,\qquad Y=tE_*-Z/2.
\]
Thus $0\le t<4/5$, with $t=0$ on every compact face. Since $Y$ is
the convex combination of $E_+$ and $-E_-$ with weights
$(1+t)/2$ and $(1-t)/2$, \eqref{eq:bothsigns} gives
\begin{equation}\label{eq:common-field}
 \mathcal G:=h_Y=H(t)+(1-t^2)|E_*|^2-2\dd t\cdot E_* .
\end{equation}
The extra electric term will absorb the cost of differentiating $t$.

\begin{lemma}\label{lem:flux-positive}
For $t\le z\le1$, $H(z)$ is positive definite in the variables
$K,E_1,B_1,c$, with $B=mc-Q$. Moreover
\[
 |E_*|^2\le75\mathcal G,\qquad H(t)\le195\mathcal G.
\]
\end{lemma}
\begin{proof}
The two bounds on $\mathcal G$ serve different purposes. We will
use the first to replace $Y$ by $E_+$ in a gradient estimate, since
$E_+-Y=(1-t)E_*$. The second will control the same geometric terms
on both branches of the flux comparison.

We first diagonalize $H(z)$ and isolate the mixed term in
$\mathcal G$. For the rest of this proof put
\[
 \ell=u/2,\quad \rho=1-\delta,\quad \sigma=n\delta,\quad
 x=\sigma^2,\quad J=1+u,\quad \mu=u/J .
\]
Since $n\le m$ and $W_0=n^2-m^2+2m(1-\ell)-\ell^2\ge0$,
we have $0\le\ell<1$. In particular
\[
 \begin{gathered}
 0\le x\le x_+=m^2\delta^2\le \rho^2,\qquad
 0\le W=\delta^2W_0=W_1-u\delta^2,\\
 W_1=2\rho-3\rho^2+x\le2\rho\delta\le\tfrac12 .
 \end{gathered}
\]
For $u>0$ rotate $(E_1,B_1)$ to $(P_0,Q_{\rm rot})=(P_1,Q)/\sqrt u$,
using the identity at $u=0$. Set $Q_0=Q_{\rm rot}+\sqrt u\,c/2$ and
$C_*=c/(2\delta)$, so $B=2\rho C_*-\sqrt u Q_0$. Completing the
square in \eqref{eq:bothsigns} gives
\[
\begin{aligned}
 H(z)&=\tfrac12|K|^2+|P_0|^2+
    J|Q_0-\sqrt u A_z C_*/J|^2+D_z|C_*|^2/J,\\
 A_z&=1+\sigma z,\qquad
 D_z=J(2\rho-\rho^2-2x+4\rho\sigma z)-uA_z^2 .
\end{aligned}
\]
For $z\le1$, $\partial_zD_z=2\sigma(2\rho J-uA_z)
\ge 2\sigma(2\rho-u\delta)=4\sigma m\delta$ since $\sigma\le\rho$.
Thus it suffices to bound $D_t$ from below.

Put $w_0=1+x$. Substitution of \eqref{eq:paired-data} in
$\dd t=k\delta(\dd n-\sigma\,\dd p)$ yields
\[
\begin{aligned}
 \dd t&=k\delta\big[(p-n\sigma)E_*-V\big],\\
 V&=KX+P_1+\sqrt u(-bQ_0+\sigma X\times Q_0)
       +bw_0 C_*+\sigma(1-2\rho)X\times C_* .
\end{aligned}
\]
Consequently \eqref{eq:common-field} reads
\[
 \mathcal G=H(t)+2k\delta V\cdot E_*+k^2\mathcal T|E_*|^2,\qquad
 \mathcal T=(5+4x+20W_1+60\delta^2)/16 .
\]
We will use the four squares of $H(t)$ to prove
$\delta^2|V|^2\le(\mathcal T-1/48)H(t)$.
The margin $1/48$ lets us retain control of each diagonal term.

\smallskip\noindent
\emph{The coefficient of the last square.}
Write $\alpha=m\delta>0$, so $x_+=\alpha^2$ and
$1-\alpha=(1+\ell)\delta$. We claim $D_t>3W/(5\delta)$. Indeed
\[
 D_t=1-J\delta^2+(6-4\ell-16J\delta)x/5-32\ell x^2/25,
\]
so $\partial_x(D_t-3W/(5\delta))\le(6-16\delta-3/\delta)/5<0$.
At $x=\alpha^2$ we have $W/\delta\le2\alpha(1-\ell)$. Use
$J\delta^2\le(1-\alpha)^2$, $J\delta\le(1-\alpha)(10+4\ell)/9$
and $\alpha^3\le3\alpha^2-3\alpha+1$, the last two by
$(2\ell-1)^2\ge0$ and $(1-\alpha)^3\ge0$. They give
\[
 \frac{D_t}{\alpha}-\frac65(1-\ell)\ge
 (1-\ell)\frac{160\alpha^2-151\alpha+36}{45}
 +\ell\frac{256\alpha^2-391\alpha+162}{225}>0
\]
by the negative discriminants. Hence $D_z\ge D_t>0$ for $t\le z\le1$.

\smallskip\noindent
\emph{The mixed term.}
In $V$ write $Q_0=Q'+\sqrt u A_t C_*/J$. The $C_*$ terms become
$b(w_0-\mu A_t)C_*+\sigma(1-2\rho+\mu A_t)X\times C_*$. Use
$|KX|^2\le2|K|^2|X|^2/3$ as in \sect{sec:contact} and
$|a_0 P+a_2 X\times P|^2\le(a_0^2+a_2^2|X|^2)|P|^2$.
For $K,P_0,Q',C_*$ the Cauchy--Schwarz weights from $H(t)$
are $1/2,1,J,D_t/J$. Thus $|V|^2$ is at most $H(t)$
times the sum of
\[
 \tfrac43|X|^2,\quad u,\quad \mu(b^2+x|X|^2),\quad
 \frac{J}{D_t}\left[b^2(w_0-\mu A_t)^2+
             x|X|^2(1-2\rho+\mu A_t)^2\right].
\]
Collecting the $b^2$ and $|X|^2$ terms gives
\[
\begin{aligned}
 |V|^2&\le H(t)\left[u+\tfrac43|X|^2+
            b^2(1+I_b/D_t)+|X|^2 I_X/D_t\right],\\
 I_b&=(\mu-1)D_t+J(w_0-\mu A_t)^2
      =\delta^2+4(1-k\rho)x+(1+u/25)x^2,\\
 I_X&=x[\mu D_t+J(1-2\rho+\mu A_t)^2]
      =x[(1-2\rho)^2+u(3\delta^2-2x/5)].
\end{aligned}
\]
Put $I_*=\delta^2+2(1+\delta)x$. Since $u<2$ and $x\le\rho^2$,
$I_b\le I_*$ follows from
\[
 2(1+\delta)-4(1-k\rho)-27\rho^2/25
       =3\rho(10-9\rho)/25\ge0.
\]
Also $I_X\le(1+2\rho\delta)x\le3x/2\le I_*$ since $u\delta\le2\rho$.
Using $\delta^2(b^2+|X|^2)=W$ and $W/D_t<5\delta/3$ we get
\[
 \delta^2|V|^2\le
 \big(u\delta^2+4W/3+W I_*/D_t\big)H(t)
 \le(4W_1/3+5\delta I_*/3)H(t).
\]

\smallskip\noindent
\emph{The uniform margin.}
The difference $F=\mathcal T-4W_1/3-5\delta I_*/3$ is affine in $x$.
At zero $F=19/48-\delta/3+4\delta^2-5\delta^3/3>1/48$.
At $x=\rho^2$,
\[
 F-1/48=13/24-4\delta+15\delta^2/2-5\delta^3(2\delta-1)/3
 \ge (25\delta^2-14\delta+2)/6>0,
\]
since $\delta^3(2\delta-1)\le\max\{0,\delta(2\delta-1)\}
\le 2(\delta-1/4)^2$.
Thus $\delta^2|V|^2\le(\mathcal T-1/48)H(t)$.
In the formula for $\mathcal G$ bound the mixed term below by
$-2k\sqrt{(\mathcal T-1/48)H(t)}\,|E_*|$. Completing the square
first in $\sqrt{H(t)}$ and then separately in $|E_*|$ yields
\[
 \mathcal G\ge k^2|E_*|^2/48,\qquad
 \mathcal G\ge H(t)/(48\mathcal T).
\]
Since $\mathcal T=-15/16+5\delta+3x/2\le65/16$ by $x\le(1-\delta)^2$,
the stated bounds follow, including at $n=0$.
\end{proof}

\subsection{Switching the flux}

Take a smooth positive test on $P$, allowing $w=0$ in the
one-sided case. For any one-form $F$,
\[
 4|\dd f|^2+\tfrac12 R_h f^2
   =|2\dd f-fF|^2+f^2 h_F+2\diver(f^2F).
\]
On $\Sigma$ write $W=v^2+w^2$, $A_0=v^2-w^2$. Applying the identity
to $v,w$ with the two choices of fields gives the respective fluxes
\[
 2(v^2 E_+-w^2 E_-)=2A_0 E_*-WZ,\qquad
 2WY=2tW E_*-WZ.
\]
The two vectors agree where $A_0=tW$. We use the first where
$A_0/W\ge t$ so that Lemma~\ref{lem:flux-positive} applies to
$H(A_0/W)$, and the second elsewhere. Thus with
$\mathcal B=2\max\{A_0,tW\}E_*-WZ$ we obtain
\begin{equation}\label{eq:scalar-energy}
\begin{gathered}
 4(|\dd v|^2+|\dd w|^2)+R_h W/2=\diver\mathcal B+\mathcal R,\\
 \mathcal R=
 \begin{cases}
 |2\dd v-vE_+|^2+|2\dd w+wE_-|^2+W H(A_0/W),&A_0\ge tW,\\
 |2\dd v-vY|^2+|2\dd w-wY|^2+W\mathcal G,&A_0<tW.
 \end{cases}
\end{gathered}
\end{equation}
This holds almost everywhere. The maximum is locally Lipschitz and
the derivatives of its two arguments agree almost everywhere on the
tie set, as follows by restriction to coordinate lines. Thus the
weak divergence has no interface measure. On the first branch
$t\le A_0/W\le1$. On the second $E_+-Y=(1-t)E_*$. By the lemma
and $|a+b|^2\le2(|a|^2+|b|^2)$ we obtain
\begin{equation}\label{eq:scalar-lower}
 \begin{gathered}
 |2\dd v-vE_+|^2\le150\,\mathcal R,\\
 \mathcal R\ge c_J W\mathscr P\ \text{on }J\Subset\Sigma^\circ,\qquad
 \mathscr P=|K|^2+S+|c|^2 .
 \end{gathered}
\end{equation}
Here $c_J>0$ follows by continuity and minimization on the unit
sphere in the original variables for $H(t),H(1)$, including $u=0$.
When $w=0$ only the first branch occurs.

At every compact face $v=w$ and $t=0$, while $Z$ is tangent. Hence
there is zero normal flux separately at each face. At a large sphere
$\rho=R$ of the distinguished end with $v^2=\Lambda+o(1)$ and
$w^2=o(1)$ uniformly, $A_0/W\to1$ so the first branch applies.
Equation~\eqref{eq:outerdata} gives, uniformly for the outer unit
normal $\nu$,
\begin{equation}\label{eq:outer-flux}
 \mathcal B(\nu)=2(v^2 E_+-w^2 E_-)(\nu)
                =2\partial_\nu\Lambda+o(1).
\end{equation}

\section{Approximate Dirac solutions and rigidity}\label{sec:spinors}

We use the same sequence of spinors to detect the vanishing of the
periods and the curvature of a conformal metric. The prescribed
growth on one end fixes a positive lower bound for the local norm.
A weighted density argument makes the error arbitrarily small.

\subsection{Spin geometry and the choice of tests}

Give the second half of $P$, if present, the opposite orientation.
The reflected metric is smooth by \sect{sec:reflection}. Choose a spin
structure on $P$. Indeed on the truncated section the boundary spheres
generate $H_2$ also modulo two by relative duality and simple
connectivity. On each sphere the tangent bundle of the section
restricts to $TS^2\oplus\R$, a trivial bundle. Thus $w_2$ vanishes,
and the spin structures on the two halves glue since each spherical
collar has a unique spin structure. Only the metric needs to reflect.

Write $C_i=C(e_i)$ for skew-adjoint Clifford multiplication in an
orthonormal frame, $C(V)^2=-|V|^2$, and $D=C_i\nabla_i$ for the
untwisted Dirac operator. The spin lift of a rotation in the $ij$
plane has infinitesimal generator $C_iC_j/2$, as follows by
commutation with $C_i,C_j$. Thus the spin curvature is
\begin{equation}\label{eq:spin-curv}
 R^{\mathbb S}(V,W)=\tfrac14\sum_{i,j}
       \langle R(V,W)e_i,e_j\rangle C_i C_j .
\end{equation}
At a point use a normal frame diagonalizing Ricci. Each mixed entry
of the curvature operator on two-forms is then zero, being up to sign
an off-diagonal Ricci entry in dimension three. With sectional
curvature $\kappa_{ij}$ we obtain $R^{\mathbb S}(e_i,e_j)
=-\kappa_{ij} C_i C_j/2$ for $i\ne j$. Contracting with $C_iC_j$
for $i<j$ in the expansion of $D^2$ gives
$D^2=\nabla^*\nabla+R_h/4$.

For $\tilde h=e^{2u}h$ use the unitary spin identification $\mathcal I$
of the frames $e_i,e^{-u}e_i$. The change of connection coefficients
evaluated on $V$ is $u_i V_j-V_i u_j$. Its contraction with $C_iC_j/4$
and the Clifford trace give respectively
\begin{equation}\label{eq:spin-conformal}
 \begin{aligned}
 \mathcal I^{-1}\tilde\nabla_V(\mathcal I z)
  &=\nabla_Vz-\tfrac12\big(C(V)C(\dd u)+V(u)\big)z,\\
 \tilde D(e^{-u}\mathcal I z)&=e^{-2u}\mathcal I Dz .
 \end{aligned}
\end{equation}

Let $s$ be the outward cylindrical coordinate on each end, equal to
$\rho$ on the distinguished end and its copy. Choose a smooth positive
weight $\omega$ equal to $(1+s)^{-2}$ on every far tail. Equations
\eqref{eq:cylinder-decay} and \eqref{eq:outerdata} give bounded
curvature, $|\dd s|$, section areas and volumes of unit annuli. In
particular $\int_P(\omega+|\dd\omega|^2/\omega)<\infty$.

On the original distinguished end put $\widehat h=\Lambda^2 h$.
Orthonormalize the Cartesian frame for $\widehat h$ by its positive
inverse square root and lift it to the spin bundle on this simply
connected tail. Let $\widehat z$ have constant unit components in
this frame. By \eqref{eq:outerdata} the frame correction is
$O_*(r^{-2})$ and its Cartesian derivatives are $O_*(r^{-3})$.
Hence $\widehat D\widehat z=O_*(r^{-3})$. Take
$\psi_0=\Lambda\mathcal I^{-1}\widehat z$, cut off towards the
interior and extend by zero. By \eqref{eq:spin-conformal}, far out
\[
 |\psi_0|=\Lambda,\qquad
 |D\psi_0|=\Lambda^2|\widehat D\widehat z|=O_*(e^{-s}),
 \qquad D\psi_0\in L^2(\omega^{-1}\dd\mu_h).
\]
Use compact smooth spinors and $\psi_0$ plus compact smooth spinors
as tests. Call the latter growing tests.

\subsection{A smooth identity and the boundary terms}

For either test $\psi$ and $\epsilon>0$ define
\[
 \tau=\epsilon\omega,\qquad U=|\psi|^2,\qquad f=(U+\tau^2)^{1/4},
 \qquad a=f^{-2},\quad \theta=\dd\log f .
\]
These symbols are local to the spinor argument. The fourth root
makes $f^2$ approximate the spinor norm itself. For growing tests
this gives the boundary scale $\Lambda$ required in
\eqref{eq:outer-flux}, while $\tau$ keeps the multiplier $a$ smooth
at zeros of the spinor. Put
$\mathfrak b_i=\re\langle C_iD\psi,\psi\rangle$,
$M_i=3\theta_i+C_i C(\theta)$ and $J_i=\nabla_i\psi-M_i\psi$.
Then
\begin{equation}\label{eq:spin-energy}
\begin{aligned}
 &4|\dd f|^2+\tfrac12 R_h f^2
      +a\big(2|J|^2+\tfrac43|\dd\tau-3\tau\theta|^2\big)\\
 &\qquad=a\big(2|D\psi|^2+\tfrac43|\dd\tau|^2+\tfrac12R_h\tau^2\big)
             +\diver\big(a(\dd U+2\mathfrak b)\big).
\end{aligned}
\end{equation}
Indeed the formula for $D^2$ and skew-adjointness give
\[
 R_h U/2=2(|D\psi|^2-|\nabla\psi|^2)+\diver(\dd U+2\mathfrak b).
\]
Multiply by $a$ and use $\dd a=-2a\theta$. The cross terms follow
from
\[
 \sum_i|M_i\psi|^2=6U|\theta|^2,\qquad
 \re\sum_i\langle\nabla_i\psi,M_i\psi\rangle
    =\tfrac32\theta\cdot\dd U+\theta\cdot\mathfrak b .
\]
After completing $|J|^2$, the remaining terms divided by $a$ are
\[
 -4\theta\cdot\dd U+(4f^4+12U)|\theta|^2
   =8\tau\theta\cdot\dd\tau-12\tau^2|\theta|^2 ,
\]
since $\dd U=4f^4\theta-2\tau\dd\tau$. This proves
\eqref{eq:spin-energy} also at zeros of $\psi$.

Use the two restrictions of $f$ as $v,w$ in \eqref{eq:scalar-energy},
with $w=0$ in the one-sided case. Subtract that identity integrated
over a compact truncation from \eqref{eq:spin-energy} integrated over
the corresponding part of $P$. The seams are interior to $P$.
Where the spinor vanishes on a tail the spinor flux is zero and
$f^2=\epsilon\omega$. Thus on all pairs of such tails the scalar
flux tends to zero by the field and area bounds. The same holds with
one copy. For growing tests the distinguished pair satisfies
$v^2=\Lambda+O_\epsilon(e^{-s})$, $w^2=o(1)$, so
\eqref{eq:outer-flux} applies. On the original rim $U=\Lambda^2$,
\[
 a\partial_\nu U=2\partial_\nu\Lambda+O_\epsilon(e^{-s}),\qquad
 |a\mathfrak b(\nu)|\le|D\psi|=O_*(e^{-s}).
\]
The two flux densities thus cancel up to a uniform $o(1)$ on spheres
of bounded area. Exhaust after subtraction for each fixed test and
$\epsilon$. Since $a\le(\epsilon\omega)^{-1}$, the integrated
regularizing errors on the right are bounded by
$C\epsilon\int_P(\omega+|\dd\omega|^2/\omega)$. Monotone convergence
of the nonnegative terms gives
\begin{equation}\label{eq:spin-error}
 \int_\Sigma\mathcal R+2\int_P a|J|^2
       \le 2\int_P a|D\psi|^2+C\epsilon=:\mathcal E .
\end{equation}
For compact tests on a double the same bound holds after exchanging
$v,w$, since both outer values tend to zero. We keep the original
order for growing tests.

\subsection{Propagation of the amplitude}

Set $r(v)=2\dd v-vE_+$. Its squared $L^2$ norm on $\Sigma$ is at
most $150\,\mathcal E$ by \eqref{eq:scalar-lower}. On the original
distinguished end, along each radial line define
\[
 I(s,y)=\exp\left(\tfrac12\int_{s_0}^s E_+(\partial_l)(l,y)\,\dd l\right).
\]
By \eqref{eq:outerdata}, $E_+(\partial_s)-1=O_*(e^{-s})$ is integrable,
so $Ie^{-s/2}$ tends uniformly to a positive function $b_0(y)$ bounded
away from zero. Since $\Lambda e^{-s}\to1$, we have $v/I\to\lambda$,
where $\lambda=0$ for compact tests and $\lambda=b_0^{-1}$ for growing
tests. Integrating $\partial_s(v/I)=r(v)(\partial_s)/(2I)$
from infinity gives
\[
 |v-I\lambda|^2(s,y)\le \tfrac14 I(s,y)^2
   \left(\int_s^\infty I^{-2}\dd l\right)
   \int_s^\infty |r(v)(\partial_l)|^2\,\dd l .
\]
The first two factors have bounded product, so on the fixed annulus
$A=[s_0,s_0+1]\times S^2$ we have
$\|v-I\lambda\|_{L^2(A)}\le C\sqrt{\mathcal E}$. This bound is
independent of the support of the compact correction.

Consider a sequence with $\epsilon\to0$ and $\mathcal E\to0$.
Work on the original open half and, for compact tests on a double,
also on its copy by exchanging the slots. On the chosen side $v=f$.
Put $q=\psi/f$. Then
\[
 0\le f^2-|q|^2=\tau^2/f^2\le\tau,\qquad
 \nabla^+_V q:=\nabla_Vq+\tfrac12 C(E_+)C(V)q
        =J_V/f-C(\theta-E_+/2)C(V)q .
\]
Indeed differentiating $1/f$ removes one $\theta$ from $M$,
and $2\theta(V)+C(V)C(\theta)=-C(\theta)C(V)$.
Since $|\theta-E_+/2|\,|q|\le |r(v)|/2$, equations
\eqref{eq:spin-error} and \eqref{eq:scalar-lower} give
$\|\nabla^+ q\|_2\to0$. Also $\|q\|_{L^2(A)}\to\|I\lambda\|_{L^2(A)}$.

Enclose $A$ and any given interior compact set in a connected union
$G$ of finitely many precompact open coordinate cubes in this half.
Write $x=\|q\|_{L^2(G)}$ and $\widehat q=q/(1+x)$. Then
$\|\widehat q\|_{L^2(G)}=x/(1+x)$ and
$\|\nabla^+\widehat q\|_{L^2(G)}\to0$. In frames smooth up to each
cube boundary the bounded connection coefficients give uniform $H^1$
bounds. By the cube averages of \secref{app:graph} on each full
cube, a subsequence of $\widehat q$ converges strongly in $L^2(G)$
to $q_\infty$. It satisfies $\nabla^+q_\infty=0$ weakly, hence is smooth
by iterating the equations for its first derivatives. By parallel
transport it is either identically zero or nowhere zero. For compact
tests its norm on $A$ is zero, so $x/(1+x)\to0$ and hence $x\to0$
along this subsequence. For growing tests the norm of $q$ on $A$
bounds $x$ away from zero. Thus
$\|q_\infty\|_{L^2(G)}=\lim x/(1+x)>0$ by strong convergence on
the whole of $G$, even without an upper bound on $x$.
Parallel transport now gives nonvanishing everywhere in $G$.

\subsection{Density and equality}

We claim that $D C_c^\infty(P,\mathbb S)$ is dense in
$L^2(\omega^{-1}\dd\mu_h,\mathbb S)$. Under the ordinary integral
pairing an annihilator is represented by $\xi\in L^2(\omega\,\dd\mu_h)$
satisfying $D\xi=0$ distributionally by formal symmetry.

Here $\xi$ is smooth, including at the seams. Indeed in any chart
$D^2\xi=0$ has scalar principal part $-h^{ij}\partial_i\partial_j$.
For a compactly localized component $z$ take
$L=\partial_i(A^{ij}\partial_j)$ on a flat torus containing the
coordinate box, extending $h^{ij}$ smoothly and elliptically by
interpolation with the identity outside the support. Then $Lz\in H^{-1}$
since only first derivatives of local $L^2$ data and lower terms remain.
As $Lz$ has mean zero, \secref{app:graph} gives an $H^1$ solution
of $Ly=Lz$. The difference $z-y$ is constant by testing against every
smooth mean-zero function, each the image under $L$ of a smooth function.
The same local $H^2$ estimates now apply componentwise to
$D^2\xi=0$ and give smoothness by iteration.

Cut off by $\chi_T$ equal to one on the core and out to $s=T$ on
each end, zero beyond $2T$, with $|\dd\chi_T|\le C/T$.
Take $\psi=\chi_T^2\xi$ and $\epsilon=1/T$.
As $a|D\psi|^2\le4|\dd\chi_T|^2|\xi|$, bounded unit-annulus volumes
on the finitely many ends give
\[
 \mathcal E\le C/T+
 C T^{-2}\left(\int_{\bigcup\{T<s<2T\}}\omega^{-1}\dd\mu_h\right)^{1/2}
 \|\xi\|_{L^2(\omega\,\dd\mu_h)}\longrightarrow0 .
\]
Indeed $\omega^{-1}=O(T^2)$ on the indicated annuli of total
volume $O(T)$, giving $O(T^{-1/2})$ for the second term.
On each fixed interior compact set $|q|^2\to|\xi|$ pointwise,
whereas along a subsequence $q\to0$ in $L^2$ there by the compact
test argument. Fatou's lemma gives $\xi=0$ on each half, proving
the density claim.

Choose $\epsilon_j\downarrow0$ and approximate $-D\psi_0$ by Dirac
images of compact smooth corrections $\eta_j$, so that
$\psi_j=\psi_0+\eta_j$ satisfies
\[
 \|D\psi_j\|_{L^2(\omega^{-1}\dd\mu_h)}\le\epsilon_j .
\]
Using $a_j\le(\epsilon_j\omega)^{-1}$ in \eqref{eq:spin-error}
gives $\mathcal E_j=O(\epsilon_j)$.

\begin{corollary}\label{cor:rigidity}
On the horizontal section at $s=0$ in the stationary transformation,
\[
 K=0,\qquad c=0,\qquad E_1=B_1=B=0 .
\]
All periods of $\Theta$ vanish separately. On the original open half,
wherever $E=\dd u$ the metric $e^{2u}h$ is flat.
\end{corollary}
\begin{proof}
On each such $G$ in the original half use the growing tests.
Since $|\widehat q_j|^2\le v_j^2$, \eqref{eq:scalar-lower} and
\eqref{eq:spin-error} give $\int_G\mathscr P|\widehat q_j|^2\to0$.
Strong $L^2(G)$ convergence along the chosen subsequence and the
nonvanishing of $q_\infty$ give $\mathscr P=0$ on $G$, hence everywhere.
Thus $K=c=E_1=B_1=0$ and $B=mc-Q=0$. In \eqref{eq:curvature}
each individual integral of $\iota^*\Theta$ is now zero, and
\eqref{eq:primitive} supplies the global primitive.

Where $E=\dd u$ on $G$, we have $E_+=\dd u$. For $\tilde h=e^{2u}h$,
\eqref{eq:spin-conformal} gives
\[
 \tilde\nabla_V(e^{-u/2}\mathcal I q_\infty)
  = e^{-u/2}\mathcal I\nabla^+_V q_\infty=0 .
\]
The spin curvature thus kills a nonzero spinor. In a Ricci eigenframe
for $\tilde h$ each curvature operator on a frame pair is a sectional
curvature times an invertible Clifford product times $-1/2$,
as in \eqref{eq:spin-curv}. Thus all curvature vanishes.
\end{proof}

\section{Recovery of the exterior and the Maxwell field}\label{sec:recovery}

We now classify the equality data of Corollary~\ref{cor:rigidity}.
We continue to use units with $M=1$ and the duality gauge in which
the total charge is $\beta\ge0$. We distinguish the round cylinders
from the static complete case by two constants of the equality equations.

\subsection{The global transformed spacetime and its inverse}\label{sec:inverse}

The section of Proposition~\ref{prop:hgraph} gives the product
$\R_\tau\times\Sigma^\circ$ with $\tau=0$ on the section and complete
stationary orbits. The orbit space is simply connected. The metric
$h$ is complete after including the compact faces. The other inner
ends are complete cylinders with bounded $E$ and $N\to0$.
At each compact sphere $N=0$, $X$ is tangent and the sphere is
totally geodesic. At the distinguished end, for $\rho=\log r_{\mathrm{old}}$,
\begin{equation}\label{eq:asymptotic-equality}
h=d\rho^2+d\Omega^2+O_{C^1}(e^{-\rho/2}),\qquad
 E=d\rho+O_{C^0}(e^{-\rho/2}).
\end{equation}
All these properties follow from \sect{sec:horizontal-section}. Write $F_{\mathrm{old}}$
and $\Phi_{\mathrm{old}}$ for the original field and potential.

Since $c=0$, the spatial planes are the tangent spaces of a section
of a global transformed metric. In fact \eqref{eq:primitive} reads
\[
w=(1-D)d\tau-\frac{D}{1-f}X_{\mathrm{old}}^\flat.
\]
Here $X_{\mathrm{old}}^\flat$ is the restriction of $T^\flat$ to this
section in the original metric. We obtain the transformed metric
and the two real fields
\begin{equation}\label{eq:trueproduct}
 \begin{aligned}
 g_0&=-N^2d\tau^2+h_{ij}(dx^i+X^i d\tau)(dx^j+X^j d\tau),\\
 F_1&=0,\qquad F_2=-N d\tau\wedge E .
 \end{aligned}
\end{equation}
The orthogonal decompositions on the section extend by stationarity
along every orbit. Since $K=0$, stationarity gives $\Lie_Xh=0$.
The transformed stationary field is $Y=\partial_\tau=T$.

At $s=0$, \eqref{eq:rotation} and \eqref{eq:transform} give $\Phi'_1=\Phi_{\mathrm{old}}/U$ and
$\Phi'_2=-W/U=1-1/U$. The first is constant by $F_1=0$ and equals
$\beta$ by its limit at infinity. Write $\Phi'_2=-p+ib$. Then
\[
U=\frac1{1+p-ib},\qquad \Phi_{\mathrm{old}}=\beta U.
\]
With $\F=F_{\mathrm{old}}+i*F_{\mathrm{old}}$, $\F'_j=F_j+i*'F_j$ and
$\mathscr A=I+T\otimes w/D$, the pullback formulas give
\[
0=\mathcal F'_1=\frac{\bar U}{U}\mathscr A^*(U\mathcal F+\Phi_{\mathrm{old}}H/2),
 \qquad
 \mathcal F'_2=-\frac{\bar U}{2U}\mathscr A^*H .
\]
Hence $\F=-\beta H/2$. Since $w(T)=1-D$,
$\mathscr A^{-1}=I-T\otimes w$. The inverse transformation is
\begin{equation}\label{eq:inverse}
 \begin{aligned}
 g&=D^{-1}(\mathscr A^{-1})^*g_0,&
 \F&=\beta\frac{U}{\bar U}(\mathscr A^{-1})^*\F'_2,\\
 (\mathscr A^{-1})^*d\tau&=D(d\tau+X^\flat),&
 D&=|U|^2 .
 \end{aligned}
\end{equation}
The conormal identity uses $w_{\mathrm{sp}}=-DX^\flat$. Basic spatial
one-forms are unchanged. These are pointwise pullbacks by a linear
map on each tangent space. They hold also at $f=0$ and at $\beta=0$.

\subsection{The harmonic potential and the two alternatives}

The field identities of \sect{sec:horizontal-geometry} reduce to
\begin{equation}\label{eq:scalarred}
 \begin{aligned}
 dp&=NE,\qquad dN=pE,\qquad db=-X\times E,\\
 \diver_h E&=0,\qquad N^2-|X|^2=p^2+b^2+\beta^2-1 .
 \end{aligned}
\end{equation}
Thus $p^2-N^2$ is constant. At every inner end $N\to0$, so this
constant is $d_0^2$ for some $d_0\ge0$. Since $p>0$ near infinity
by \eqref{eq:outer-leading} and $N>0$ throughout the interior, $p$ stays
positive. We now use $u$ for the harmonic potential
\begin{equation}\label{eq:harmonicu}
 u=\log(p+N),\qquad E=du,\qquad \Delta_hu=0,\qquad
 |X|^2+b^2=1-\beta^2-d_0^2 .
\end{equation}

By \eqref{eq:scalarred},
$\dd b=\iota_X *_h\dd u=*_h(\dd u\wedge X^\flat_h)$.
Since $\dd(*_h\dd u)=0$, Cartan's formula gives $\Lie_X(*_h\dd u)=0$.
Thus $\dd(X(u))=0$ because $X$ is Killing.
Choose one inner end, which exists by \sect{sec:mass}. Approach it
at a zero of the angular part of $T$ on the model sphere, using any
point if that part vanishes identically. There $T$ is proportional
to $\partial_t$ and both models in \sect{sec:models} give $f\to0$.
Since $D$ stays bounded away from zero and
$N\to0$, \eqref{eq:potgrad} gives $|X|^2=N^2-f/D\to0$.
Boundedness of $E=\dd u$ therefore gives $X(u)=0$.

By Corollary~\ref{cor:rigidity}, $\widehat h=e^{2u}h$ is flat, also
after adding a constant to $u$. Write $P=\Hess_h u$, $W_u=|du|_h^2$.
The conformal Ricci formula and harmonicity give
\begin{equation}\label{eq:conformal-ricci}
 \Ric_{\widehat h}=0,\qquad \Ric_h=P-du\otimes du+W_u h .
\end{equation}

\subsection{The cases with a parallel electric field}\label{sec:compactcase}

Put $C_0=1-\beta^2-d_0^2=|X|_h^2+b^2$.
When either $C_0$ or $d_0$ is positive, we show that $du$ is
parallel and hence obtain a single round cylinder. When both vanish,
\sect{sec:flatcase} will instead recover the centers from a positive
harmonic function.
The formula for $D^H X$ in \sect{sec:horizontal-geometry}
gives $dX^\flat_h=2b *_hdu$ since $K,c,B,Q,\Omega$ vanish.
If $C_0>0$, use that $X$ is Killing for $\widehat h$ since $X(u)=0$.
Its rotation one-form
\[
 \xi=\tfrac12 *_{\widehat h}dX^\flat_{\widehat h}
    =e^u(b\,du+db)
\]
is parallel, since in flat coordinates differentiating the Killing
equation and cyclically permuting indices makes $X$ affine.
By $db=*_h(du\wedge X^\flat_h)$ and $X(u)=0$,
$|\xi|^2_{\widehat h}=C_0W_u$. Thus $W_u$ is constant and
$P(\nabla u,\cdot)=dW_u/2=0$. Commuting derivatives gives
$\diver_h P=\Ric_h(\nabla u,\cdot)=0$ by \eqref{eq:conformal-ricci}.
Taking the divergence of $P(\nabla u,\cdot)$ now gives $|P|_h^2=0$.

Suppose instead that $C_0=0$ and $d_0>0$. Then $X=b=0$, so
\eqref{eq:trueproduct} is static. For any static metric $-N^2d\tau^2+h$
the only extra Christoffel symbols up to symmetry are
$\Gamma^\tau_{i\tau}=\partial_i\log N$ and $\Gamma^i_{\tau\tau}=N\nabla^i N$.
Relative to $n=N^{-1}\partial_\tau$ the normal, mixed and spatial Ricci
components are $N^{-1}\Delta_h N$, zero and $\Ric_h-N^{-1}\Hess_h N$.
Here the spatial Einstein equation gives
\[
 \Ric_h-N^{-1}\Hess_h N=W_u h-2du\otimes du .
\]
As $dN=p\,du$ and $dp=N\,du$, we have $\Hess_h N=pP+N\,du\otimes du$.
Comparison with \eqref{eq:conformal-ricci} gives $(p-N)P=0$,
so $P=0$ since $p>N$.

If $d_0=0$, then $p=N$ and no compact face can occur. Indeed
$\dd\log N=E$ would be bounded along a finite normal segment to the
face, precluding $N\to0$ there. Thus all inner ends are complete in
this case.

Suppose $d_0>0$ or $C_0>0$. We have proved that $du$ is parallel.
By \eqref{eq:asymptotic-equality} we have $|\dd u|_h=1$. Write
\[
 \begin{array}{c|c|c|c}
 &\lambda & (p,N)&\text{range of }\lambda\\ \hline
 d_0>0 & u-\log d_0 & d_0(\cosh\lambda,\sinh\lambda)&(0,\infty)\\
 d_0=0 & u-\log 2 & (e^\lambda,e^\lambda)&\R
 \end{array}
\]
In either row $\lambda$ tends to the lower endpoint at every inner
end and to infinity at the distinguished end. Each closed bounded
strip in the indicated interval is compact. Thus the unit parallel
gradient flow translates the levels through the full interval.
By \eqref{eq:asymptotic-equality}, $\partial_\rho\lambda\to1$, so
each sufficiently high level is a single radial graph over $S^2$.
This gives a metric product with exactly one inner end.
In the first row each backward line has finite
length to $\lambda=0$ and must reach a compact face by completeness
with the faces attached. In the second row the inner end is cylindrical.
The levels have curvature one by flatness of the conformal cone.
Thus
\begin{equation}\label{eq:product}
 h=\dd\lambda^2+\dd\Omega^2,\qquad E=\dd\lambda .
\end{equation}

\subsection{The static complete case and the flat developing map}\label{sec:flatcase}

It remains to treat $d_0=C_0=0$. Then $p=N$, $X=0$, $b=0$ and
$\beta=1$. Subtract $\log2$ from $u$ so that $u=\log N$.
Equation~\eqref{eq:conformal-ricci} and the conformal Laplacian transformation
for functions show that
\[
 \tilde h=N^2h\ \text{is flat},\qquad V=N^{-1}>0,\qquad
 \Delta_{\tilde h}V=-e^{-3u}\Delta_hu=0 .
\]

\paragraph{The global flat coordinates.}
On the simply connected open section integrate an oriented parallel
orthonormal coframe for $\tilde h$. It exists by flatness and is
closed by torsion freeness. This gives a local isometry
$y:\Sigma^\circ\to\R^3$. At each inner end \eqref{eq:cylinder-decay}
bounds the $\tilde h$-length of a radial tail from $\ell$ by
$C\int_\ell^\infty e^{-\sigma t}\,\dd t$ and the transverse diameter
by $Ce^{-\sigma\ell}$. Joining points by radial and transverse paths
shows that $y$ tends uniformly to one point $y_i$ on that end.

At the distinguished end $X=0$ gives $N=\Lambda$, $h=G$ in
\sect{sec:outerexp}, so $\tilde h=\gamma$. In that Cartesian chart
$\partial y$ is bounded and $\partial_i\partial_j y
=\Gamma^k_{ij}(\gamma)\partial_k y=O(r^{-5/2})$ by
\eqref{eq:outer-leading}. Integration on rays and comparison on
spherical arcs give a common orthogonal limit $A_\infty$, with
$\partial y=A_\infty+O(r^{-3/2})$ and $y=A_\infty x+O(1)$.

Off $P_0=\{y_i\}$ each fiber is finite and its size locally constant.
Indeed a sequence mapping towards such a value has a convergent
subsequence by the end limits, so no new preimages can approach
from outside the local inverse charts at the fiber. Far out, all
preimages of $a$ lie in a fixed-radius ball about $A_\infty^{-1}a$ where
$|\partial y-A_\infty|<1/2$, hence there is at most one. Since arbitrarily
large values occur and $\R^3\setminus P_0$ is connected, the count
is one throughout. Thus $y$ is a diffeomorphism over this set.

Cut each inner end arbitrarily far out on a sphere missing the
locally finite set $y^{-1}(P_0)$. The preimage of a sufficiently
small punctured ball about $y_i$ is connected and misses all the
cuts. It meets the $i$th tail because the image of the tail is open
and has $y_i$ in its closure.
It therefore lies wholly in that tail. Two tails with the same limit
would both have to contain this preimage. An interior preimage of
$y_i$ would give a local inverse branch on the core side of a
sufficiently distant cut, disjoint from the $i$th tail. Thus the
punctures are distinct, none has an interior preimage and $y$ is an
isometry onto $\R^3\setminus P_0$.
In particular $V\to+\infty$ at each puncture and $V\to0$ at infinity.

\paragraph{The positive harmonic function.}
Orient the original inner sections $S_\ell^i$ towards their punctures,
outward from a central truncation. Put
\[
 4\pi m_i=\int_{S_\ell^i}*_{\tilde h}\dd V
          =-\int_{S_\ell^i}*_h\dd u ,
\]
using $*_{\tilde h}\dd V=N*_h\dd V=-*_h\dd u$.
The fluxes are independent of the sections and $\sum_i m_i=1$ by
harmonicity and the distinguished flux $4\pi$ of $\dd u$ from
\eqref{eq:asymptotic-equality}. For a fixed point $a$ off the
punctures set $G_a(y)=|y-a|^{-1}$. Cut at a large sphere $|y-a|=R$
and at the $S_\ell^i$ inside disjoint small punctured balls away from
$a$. Green's formula on this central domain $\Omega$ gives
\[
 4\pi V(a)=\int_{\partial\Omega}
       (G_a*_{\tilde h}\dd V-V*_{\tilde h}\dd G_a).
\]
Indeed a small excised sphere at $a$ contributes $-4\pi V(a)$ in
the limit. On the $i$th inner section the first term tends to
$4\pi m_i G_a(y_i)$ by uniform convergence of $G_a$ and bounded
$\int|\dd u|_h\,\dd A_h$. The other term is
$O_a(\int N\,\dd A_h)=o(1)$ since $\dd A_{\tilde h}=N^2\dd A_h$.
The outer sphere contributes
$-4\pi/R+R^{-2}\int_{|y-a|=R}V\,\dd A\to0$
by the total flux and $V\to0$. This yields the following representation,
with each coefficient positive since $V\to+\infty$ at its puncture.
\begin{equation}\label{eq:poles}
V(y)=\sum_i\frac{m_i}{|y-y_i|},\qquad m_i>0,\qquad \sum_i m_i=1.
\end{equation}

\paragraph{The static inverse.}
Now $D=(1+N)^{-2}$
and $F_2=dN\wedge d\tau$. The inverse \eqref{eq:inverse} gives
\begin{equation}\label{eq:mpinverse}
 \begin{aligned}
 g&=-DN^2d\tau^2+D^{-1}N^{-2}dy^2
   =-(1+V)^{-2}d\tau^2+(1+V)^2dy^2,\\
 F_{\mathrm{old}}&=D\,dN\wedge d\tau=d[(1+V)^{-1}]\wedge d\tau .
 \end{aligned}
\end{equation}
Writing $H=1+V$, the flux of the dual field on a small sphere
oriented away from the $i$th center gives its charge
$-(4\pi)^{-1}\int *_{\rm Eucl}\dd H=m_i$. This is the full
Majumdar--Papapetrou exterior, including extremal
Reissner--Nordstr\"om for a single center.

\subsection{The inverse on a round cylinder}\label{sec:KNinverse}

Return to \eqref{eq:product}. As $X(u)=0$, $X$ is tangent to the
round levels. The mixed Killing equation makes it independent of
$\lambda$. Choose spherical coordinates with $X=\omega\partial_\phi$,
allowing $\omega=0$, and with $\dd\lambda\wedge\sin\theta\,\dd\theta
\wedge\dd\phi$ positive. Since
$\dd X^\flat_h=2b *_h\dd\lambda$, differentiation of
$X^\flat_h=\omega\sin^2\theta\,\dd\phi$ gives $b=\omega\cos\theta$
including at the poles by continuity. In particular $C_0=\omega^2$.
Both rows of the product description have $R=p$, $\Delta=R^2-d_0^2$ and
\[
 R\in(d_0,\infty),\qquad N^2=\Delta,\qquad dR=N\,d\lambda,\qquad
 d_0^2+\omega^2+\beta^2=1 .
\]
The transformed fields satisfy
\[
 \begin{aligned}
 g_0&=-\Delta\,d\tau^2+dR^2/\Delta+d\theta^2+
                  \sin^2\theta(d\phi+\omega d\tau)^2,\\
 U&=(1+R-i\omega\cos\theta)^{-1},\qquad
 \Phi_{\mathrm{old}}=\beta U .
 \end{aligned}
\]
Let $r=1+R$, $a=-\omega$, $\Sigma_Q=r^2+a^2\cos^2\theta$, taking
$d\lambda\wedge\sin\theta\,d\theta\wedge d\phi$ positive on the section.
Define
\[
\eta=d\tau-a\sin^2\theta\,d\phi,\qquad
 \xi=(r^2+a^2)d\phi-a\,d\tau .
\]
Since $X^\flat=-a\sin^2\theta\,d\phi$ and $D=\Sigma_Q^{-1}$,
\[
(\mathscr A^{-1})^*d\tau=D\eta,\qquad
 (\mathscr A^{-1})^*(d\phi+\omega d\tau)=D\xi.
\]
Also $F_2=-N d\tau\wedge d\lambda=dr\wedge d\tau$ and
$*'F_2=\sin\theta\,d\theta\wedge(d\phi+\omega d\tau)$.
Substitute in \eqref{eq:inverse} to get
\begin{equation}\label{eq:kerr-newman}
\begin{aligned}
 g&=\frac{-\Delta\eta^2+\sin^2\theta\,\xi^2}{\Sigma_Q}
    +\Sigma_Q\left(\frac{dr^2}{\Delta}+d\theta^2\right),\\
 \mathcal F&=\beta U^2\left(dr\wedge\eta+i\sin\theta\,d\theta\wedge\xi\right),
 \qquad U=\frac1{r+i a\cos\theta}.
 \end{aligned}
\end{equation}
Taking the real part gives
\begin{equation}\label{eq:KNfield}
 \begin{aligned}
 F_{\mathrm{old}}&=\frac{\beta}{\Sigma_Q^2}\left[
 (r^2-a^2\cos^2\theta)\,dr\wedge\eta+
 2ar\cos\theta\sin\theta\,d\theta\wedge\xi\right]\\
 &=d\left[-\frac{\beta r}{\Sigma_Q}\eta\right].
 \end{aligned}
\end{equation}
These formulas hold on the entire exterior component of $\Delta>0$,
including the stationary limit surface. Smoothness on the axis also
follows from the global pullbacks.

The orbit space has been identified globally with
$(d_0,\infty)\times S^2$ or with a finitely punctured Euclidean
space. The parameter $\tau$ ranges over $\R$ on each original orbit.
Consequently the isometries above cover the full domain of outer
communications. Restore units by multiplying the rotation parameter,
center masses and center coordinates by $M$. Choose the polar axis so that $a\ge0$,
replacing $(\theta,\phi)$ by $(\pi-\theta,-\phi)$ if necessary.
The dimensional rotation parameter $a_Q=Ma$ then gives the angular
momentum magnitude $J=Ma_Q$, and $Q_e^2+Q_m^2=M^2\beta^2$. Undo the single electromagnetic duality
rotation. The compact-face branch is subextremal Kerr--Newman,
the rotating branch with $d_0=0$ is extremal Kerr--Newman, and
the remaining branch is \eqref{eq:MP}. This proves the necessity
in Theorem~\ref{thm:classification}.

\section{Realization of the classified exteriors}\label{sec:realization}

We verify the field equations and attach collars in either time
direction. This also supplies the examples of \sect{sec:counting}.
We work in the electric gauge, since a constant duality rotation
preserves \eqref{eq:em}.

\subsection{Kerr--Newman}\label{sec:KNmodel}

Start with \eqref{eq:kerr-newman} in units $M=1$ for any
$a,\beta\in\R$ with $a^2+\beta^2\le1$, on
$r>1+\sqrt{1-a^2-\beta^2}$. Here $a$ is the physical
rotation parameter, distinct from the auxiliary $\sqrt{1-s^2}$.
Write $x=\cos\theta$, $D=|U|^2$ and, off the axis, put
\[
 \mathcal P=U^2(dr\wedge\eta-i\,dx\wedge\xi)
       =d(-U\eta-i x\,d\phi),\qquad
 d(D\eta)=-2\re(\bar U\mathcal P).
\]
Both identities follow from $\xi+a\eta=\Sigma_Q\,d\phi$.
The form $\mathcal P$ is self-dual in the orthonormal coframe
\[
 \sqrt{\Delta/\Sigma_Q}\,\eta,\qquad \sqrt{\Sigma_Q/\Delta}\,dr,\qquad
 \sqrt{\Sigma_Q}\,d\theta,\qquad(\sin\theta/\sqrt{\Sigma_Q})\xi.
\]
Also
$\iota_T\mathcal P=dU$. Since
$t_0=-d\tau+(2r-\beta^2)D\eta$, taking differentials gives
$K_{\mathrm c}=(-2+2\beta^2\bar U)\mathcal P$ by self-duality.
Thus
\[
 \F=\beta\mathcal P,\qquad \Phi=\beta U,\qquad
 H=-2\mathcal P,\qquad \E=1-2U
\]
satisfy \eqref{eq:closed} and $f=\re\E+|\Phi|^2$ directly.

We use the constancy of the pulled-back Einstein residual in the
proof of Proposition~\ref{prop:localaction}, starting this time at
$s=0$. Indeed up to the identity
$\partial^\circ(\Ric_{g'}-\sum_j\mathscr R(\F'_j,\F'_j))=0$
its proof uses only the closed self-dual forms, their potential
and Killing identities above and stationarity. Here
$\re\chi_s=s+(1-s)\re U>0$ throughout. Choose the local path
of primitives with $w=d\tau-D\eta$ at $s=0$, as allowed by
$dw=2\re(\bar U\mathcal P)=\Theta_0$. By the pullbacks in
\sect{sec:KNinverse} this endpoint has $g_0$ as displayed there,
$\omega=-a$, $F_1=0$ and $F_2=dr\wedge d\tau$. In the angle
$\phi-a\tau$ it is a product. The radial metric
$-\Delta d\tau^2+dr^2/\Delta$ has curvature $-\Delta''/2=-1$,
and the sphere has curvature one. The electric volume form $F_2$
gives precisely these two Ricci blocks. Thus the residual vanishes
at $s=0$ and hence at $s=1$, which recovers the original metric
and field up to a local time translation.

Scale $(g,F)$ to $(M^2g,MF)$ and multiply the normalized
$r,\tau,a,\beta$ by $M>0$, calling them $r,\tau,a,Q$.
Equations \eqref{eq:kerr-newman} and \eqref{eq:KNfield} retain
their form with $Q$ for $\beta$ and $\Sigma$ for $\Sigma_Q$, where
\[
 A=r^2+a^2,\qquad \Delta=A-2Mr+Q^2,\qquad
 \Sigma=r^2+a^2\cos^2\theta,\qquad r_+=M+\sqrt{M^2-a^2-Q^2}.
\]
This gives the Kerr--Newman family on
$D_0=\R_\tau\times(r_+,\infty)\times S^2$, cf.\ \cite{AN}.
At the axis $\sin^2\theta\,d\phi$ is smooth and
$A^2-\Sigma^2=a^2(A+\Sigma)\sin^2\theta$, so the angular
metric differs from $\Sigma\,d\Omega^2$ by a smooth multiple of
$(\sin^2\theta\,d\phi)^2$. The equations extend by continuity.

In Cartesian coordinates $y=r\vartheta$ the time levels have
$h=dy^2+(2M/r)dr^2+O_2(r^{-2})$ and shift
$\Omega\partial_\phi$ with
\[
 \Omega=\frac{-a(2Mr-Q^2)}{A^2-a^2\Delta\sin^2\theta}
       =-2Ma/r^3+O_2(r^{-4}).
\]
Thus the ADM mass is $M$ and the electric flux gives $Q$.
For $K=g(\nabla n,\cdot)$ we have $-2NK=\Lie_{\Omega\partial_\phi}h$
with $N=1+O_2(r^{-1})$. Thus $K=O_1(r^{-3})$ in Cartesian components
and $-K_{r\phi}=h_{\phi\phi}\partial_r\Omega/(2N)
=3Ma\sin^2\theta/r^2+O(r^{-3})$. The axial rotation integral
$-\lim_{r\to\infty}(8\pi)^{-1}\int_{S_r} K(\nu,\partial_\phi)\,dA$
is $Ma$ for outward unit normal $\nu$, since
$\int_{S^2}\sin^2\theta\,d\Omega=8\pi/3$.

The time covector is timelike. Completing the angular velocity square
along a causal curve gives
\[
g^{\tau\tau}=-\frac{A^2-a^2\Delta\sin^2\theta}{\Sigma\Delta}<0,
 \qquad
 \left|\frac{dr}{d\tau}\right|\le
 \frac{\Delta}{\sqrt{A^2-a^2\Delta\sin^2\theta}}.
\]
A finite increment of $\tau$ cannot reach infinity or a simple or
double root of $\Delta$. On compact radial annuli the sphere velocity
in a smooth sphere norm is bounded. Thus every inextendible causal
curve meets each $\tau$-level exactly once. Every point communicates
in both time directions with the chosen end. For example, cancel
the angular shift and take radial speed half the indicated bound.

Near the root use either sign $\epsilon=\pm1$ in
\[
 dw_\epsilon=d\tau+\epsilon(A/\Delta)dr,\qquad
 d\varphi_\epsilon=d\phi+\epsilon(a/\Delta)dr,\qquad
 \eta_\epsilon=dw_\epsilon-a\sin^2\theta\,d\varphi_\epsilon .
\]
The metric becomes
\[
 -\Delta\eta_\epsilon^2/\Sigma+2\epsilon\eta_\epsilon\,dr
 +\Sigma\,d\theta^2+
 \sin^2\theta\,(A\,d\varphi_\epsilon-a\,dw_\epsilon)^2/\Sigma .
\]
Use potential $-Qr\,\eta_\epsilon/\Sigma$, which differs by a
closed radial form. Both fields extend analytically across the root,
with regular sphere charts on the axis. For
$Z=\partial_{w_\epsilon}+(a/A)\partial_{\varphi_\epsilon}$
one has $g(Z,Z)=-\Delta\Sigma/A^2$. At the root
$\nabla r=\epsilon(A/\Sigma)Z$, with $Z$ future null.
The Killing generator obtained by freezing $A$ at $A_+=A(r_+)$
has surface gravity $\epsilon\Delta'(r_+)/(2A_+)$ by differentiating
its squared norm. The crossing field $Z-\epsilon\partial_r$
has squared norm $-\Delta\Sigma/A^2-2\Sigma/A<0$ and is future
timelike at fixed polar angle. The local time
$\hat t=w_\epsilon-\epsilon r$ has differential of squared norm
$(-2A+\Delta+a^2\sin^2\theta)/\Sigma<0$ near the root.

\subsection{Majumdar--Papapetrou}\label{sec:MPmodel}

Use the static Ricci formulas of \sect{sec:compactcase}.

Take \eqref{eq:MP}, allowing even one center, with
$D_0=\R_\tau\times(\R^3\setminus\{y_i\})$. For $N=H^{-1}$
and $h=H^2dy^2$ the electric field is $d\log N$, with
$\Delta_h\log N=-H^{-3}\Delta_{\rm Eucl}H=0$. Thus the Maxwell
and lapse equations hold, the latter being
$\Delta_hN=N|d\log N|_h^2$. The spatial equations follow from
the conformal Ricci formula with $N^2h$ flat, and the mixed
components vanish. At infinity
$H=1+(\sum_i m_i)/|y|+O_2(|y|^{-2})$ and $K=0$ on time levels,
giving mass $\sum_i m_i$ and zero angular momentum.
The optical metric $H^4dy^2$ is complete at infinity and at
every center. Causal curves parametrized by $\tau$ have speed
at most one in this metric, proving the Cauchy property.
Every point communicates both ways with the outer end.

Near center $i$ put $r=|y-y_i|$ and write, cf.\
\cite[Introduction]{Luc},
\[
 H_0=m_i/r+h_0,\qquad H=H_0+r h_1(r,\vartheta),\qquad
 dw_\epsilon=d\tau+\epsilon H_0^2dr ,
\]
where $h_0$ is the value of the regular part at the center and
$h_1$ is analytic in signed $r$ and sphere coordinates. Then
\[
 \begin{aligned}
 g&=-H^{-2}dw_\epsilon^2+2\epsilon(H_0/H)^2dw_\epsilon\,dr
        +(H^2-H_0^4/H^2)dr^2+(rH)^2d\Omega^2,\\
 F&=d(H^{-1})\wedge(dw_\epsilon-\epsilon H_0^2dr).
 \end{aligned}
\]
At zero $H^2-H_0^4/H^2\to4m_i h_1(0,\vartheta)$, $H_0/H\to1$,
$rH\to m_i$ and $d_\vartheta H^{-1}=O(r^3)$. These give analytic
extensions with nondegenerate metric. There $\nabla r=\epsilon T$
and $d(g(T,T))=0$, so the generator $T$ has zero surface gravity.
Choose $C_i>2m_i\sup_\vartheta|h_1(0,\vartheta)|+1$.
The crossing field $C_i\partial_{w_\epsilon}-\epsilon\partial_r$
and the differential of $\hat t=w_\epsilon-\epsilon C_i r$ have
limiting squared norms $-2C_i+4m_i h_1(0,\vartheta)$ and
$-2C_i-4m_i h_1(0,\vartheta)$, respectively. Both are negative,
and the field is future directed.

\subsection{Attaching the collars}\label{sec:signed-collars}

For the converse attach a small open ingoing collar ($\epsilon=+1$)
across each root with all real $w_+$ and the full sphere.
For the examples we also allow the outgoing sign $-$ or both
signs at a root. In the rotating example an additional ingoing
chart will use just two open polar caps. Glue on the exterior
overlap, leaving $D_0$ intact. At different ends the collars are
disjoint. At the same end $w_+-w_-\to-\infty$ by the displayed
radial derivatives, so boxes of bounded time separate points on
opposite root surfaces. The result is Hausdorff, second countable
and without manifold boundary. The equations hold by analyticity
and $T=\partial_{w_\epsilon}$ is complete.

Write $C^\pm$ for the added regions including the roots, by sign.
At the roots the sign of $\nabla r$ forces future timelike
crossings inward for $+$ and outward for $-$. The indicated fields
realize these crossings from or to every collar point, staying
within any chosen polar cap. The added regions connect only
through $D_0$. By two-way communication in $D_0$,
\[
 I^-(\Ae)=D_0\cup C^-,\qquad I^+(\Ae)=D_0\cup C^+ .
\]
Hence $\D=D_0$, and $\partial I^-(\Ae)=E^+$ consists of the ingoing
root surfaces.

Choose one full spherical collar at each end for the section. Cut off
each radial correction in $d\hat t-d\tau$ to zero on a small outer
annulus. This gives a global exact temporal covector on $D_0$
by disjointness of the supports and convexity of the oriented
timelike cone. A level is acausal in the ambient spacetime by
causal convexity of $\D$. It agrees with a standard asymptotically
flat section at infinity and closes on one smooth compact sphere in
each chosen chart. It has no further limit on an opposite root
since there the other time diverges. This gives precisely the
compact core and boundary of hypothesis~\ref{hyp:closure}, proving
the converse in Theorem~\ref{thm:classification}.
\hfill$\square$

\section{Inner ends and components of the future horizon}\label{sec:counting}

The isometry type in \cite[Conjecture 3.4]{CCH} concerns the open
domain of outer communications. Its number of inner ends can differ
from the number of future horizon components present in an ambient
extension. Recall that
\[
\mathscr D=I^-(\mathscr A)\cap I^+(\mathscr A),\qquad
 \mathcal H^+=\partial I^-(\mathscr A),\qquad
 E^+=\partial\mathscr D\cap I^+(\mathscr A).
\]
In the following two examples $\mathcal H^+=E^+$. Both ambient
spacetimes are smooth extendible manifolds without boundary. The
constructions use only the exact solutions and can be checked
independently of the classification.

\subsection{Two centers and one complete future horizon}\label{sec:twoone}

\begin{proposition}\label{prop:twoone}
Under the closure hypothesis of \sect{sec:classification}, the future horizon
may be connected with complete generators and a compact spherical
section while the exterior has two inner ends.
\end{proposition}
\begin{proof}
Take the two-center exterior of \sect{sec:MPmodel}. Use
\sect{sec:signed-collars} with full outgoing collars at both
centers and a full ingoing collar at the first. The section uses
both outgoing signs, so its edge consists of two past spheres.
The formulas for $I^\pm(\Ae)$ give $\D=D_0$, two past components
and precisely one future horizon $\mathcal H^+=E^+$, the ingoing
surface at the first center, diffeomorphic to $\R\times S^2$.
On every root the generator $T$ has zero surface gravity and
complete flow, hence is affinely complete.

Finally $D_0$ retracts onto twice-punctured Euclidean three-space
and $H_2(D_0;\Z)=\Z^2$, generated by the small spheres. Every
Kerr--Newman black hole exterior has topology $\R^2\times S^2$ and
second homology $\Z$. Thus connectedness of $E^+$ alone cannot
imply a Kerr--Newman exterior. Adding the ingoing collar also at
the second center gives two future components with exactly the
same open exterior and fields.
\end{proof}

\subsection{One rotating exterior and two future components}

\begin{proposition}\label{prop:onetwo}
If compact sections of the individual future components are not
required, a single rotating exterior may have two smooth future
horizon components with complete generators.
\end{proposition}
\begin{proof}
Take extremal Kerr with $a=M>0$ and $Q=0$ in \sect{sec:KNmodel}.
Use \sect{sec:signed-collars} with the full outgoing chart and
only the two open polar caps $\cos\theta>1/2$ and
$\cos\theta<-1/2$ in the ingoing chart, each with all real times.
The section closes on a full past sphere. The exterior is still
all of $D_0$, while $E^+=\mathcal H^+$ consists of the two
ingoing pieces at the root. The generators translate time and
rotate within each cap, so their flows are complete. Since the
root is double their surface gravity vanishes, proving affine
completeness. Their sections are open caps. The exterior is
rotating vacuum Kerr with second homology $\Z$ and zero Maxwell
field, so it cannot be a positive-mass multiple-center solution.
\end{proof}

\subsection{Counting components under future coverage}

\begin{corollary}\label{cor:coverage}
Suppose in addition that $S\subset\D$, $\partial S\subset E^+$
and the edge meets every future horizon generator exactly once, as in
the $I^+$-regular setting of \cite[Definition 2.1]{CCH}. Then the
components of $E^+$ correspond bijectively to the inner ends.
Consequently $k$ in Theorem~\ref{thm:classification} may be counted
on the actual future horizon.
\end{corollary}
\begin{proof}
Here $S_0=S$ and $\Lambda=\overline S\setminus S$ is compact in
$E^+=H^+$. This sheet is smooth by Proposition~\ref{prop:boundary}.
We show that the cut in Proposition~\ref{prop:cut} can itself meet
every generator. If $\Lambda$ is empty take $S_1=S$. Then $E^+$ is
empty by coverage and there are no inner ends by
Proposition~\ref{prop:collars}. Assume henceforth $\Lambda\ne\varnothing$.

Near $p\in\Lambda$ use the weak graph $t=s(x)$ and the sheet
$t=h_+(x)$ of \sect{sec:spacelike-cut}. Put $d=h_+-s\ge0$.
Where $d>0$ the graph is the original smooth slice. Take flow box
coordinates $(a,y)$ in the base along the projected future generators,
so $\partial_a+(\partial_a h_+)\partial_t$ is future null on the sheet.
At the lower graph adding $Cd\,\partial_t$ to this vector makes it
future causal for a uniform large $C$ in a small box, by smoothness and
strict timelikeness of the vertical. Hence where $d>0$,
\[
 \partial_a d+Cd>0
\]
by the spacelike slope of $s$. Positivity persists towards larger $a$.

On the same generator slightly beyond $p$ we must have $d>0$.
Indeed approach $p$ from $S$ and advance the projected points to
that later $a$. They still have positive gap, so a vanishing limiting
gap would put this second point in $\Lambda$. Thus on a small closed
transverse disk at this later $a$ the original graph lies in $\D$.
Use finitely many such boxes for $\Lambda$. Every nearby edge point
can be followed forward to the corresponding disk, with positive gap
on the segment after that point by the same argument. Join the graph
disks by finitely many paths in $S$ to one point of the distinguished
annulus, retracting any excursion farther out to that annulus.

Keep the truncated graph close to the original compact closure, so
its only possible horizon contacts are on $E^+$. Apart from the end
annulus all artificial rims are on the $P$ side. Subtract a large
constant from the temporal function in the deformation to make it
negative on the compact graph. This raises the graph near $\Lambda$.
Take the deformation small and then smooth with error less than half
the minimum rise there. Over $\Lambda$ the result lies strictly above
$h_+$. The deformed graph over the disks and connecting paths stays
in $\D$ by compactness and thus on the chosen component $S_1$.
Follow each projected generator segment
back from its disk. The first exit of the new graph from $\D$ gives
an edge point of $S_1$ on that generator.

By the coverage assumption every generator is thus met. The timelike
variation in \sect{sec:quotient} precludes two edge points on the
same generator. Saturating each component of the new edge gives a
connected open subset of $E^+$ by transversality and the generator
flow. These subsets are pairwise disjoint and cover $E^+$, so they
are its components. Proposition~\ref{prop:collars} identifies them
with precisely the inner ends.
\end{proof}

The two extensions above isolate the role of this coverage condition.
The stationary orbit space retains all the inner ends in each
example. The ambient spacetime determines how much of the corresponding
future horizon is present.

\section{Extending the coordinate representative inward}\label{sec:representative}

The cutoff independence in Remark~\ref{rem:scope} concerns the timelike
tail of an end. Let $\Ae_{\rm rep}$ instead saturate the entire spatial
coordinate region $r>R_0$ of hypothesis~\ref{hyp:AF}, and put
\[
 \D_{\rm rep}=I^-(\Ae_{\rm rep})\cap I^+(\Ae_{\rm rep})
 \supseteq\D_\infty .
\]

\begin{proposition}
Under the hypotheses of Theorem~\ref{thm:classification}, the stationary
spacetime and Maxwell field on $\D_{\rm rep}$ belong to the same list,
up to the same equivalences, if and only if
$\D_{\rm rep}=\D_\infty$. Strict inclusion is possible even if the
larger domain is globally hyperbolic with a smooth null future horizon
and $\partial S$ misses both domains.
\end{proposition}
\begin{proof}
Equality suffices by Theorem~\ref{thm:classification}. In each model,
for every two events $p,q$ there is a $c$ with $p\ll\varphi_c q$.
Indeed both can communicate with a fixed timelike stationary line far
out by \secref{sec:KNmodel} and \secref{sec:MPmodel}. Translate the
path to $q$ so it starts on that line after the path from $p$ arrives.
If $\D_{\rm rep}$ is such a model, the stationary isometry transports
this property to $\D_{\rm rep}$. Fix $q$ on a stationary line of the
original tail. For each $p\in\D_{\rm rep}$, apply the property in
both orders and translate to obtain $\varphi_{-b}q\ll p\ll\varphi_c q$
for some $b,c\in\R$. Thus $p\in\D_\infty$, proving necessity.

For strict inclusion use
ingoing Reissner--Nordstr\"om coordinates on
$\R_v\times(3/4,\infty)_r\times S^2$ with unit sphere metric $\sigma$,
\[
 \begin{aligned}
 g&=b+r^2\sigma,\qquad b=-f\,\dd v^2+2\,\dd v\,\dd r,
       \qquad f=1-3/r+2/r^2,\\
 T&=\partial_v,\qquad F=\sqrt2\,r^{-2}\dd r\wedge\dd v,\qquad
 \tau=v-r,\qquad S=\{\tau=0,\ r>7/8\}.
 \end{aligned}
\]
Here $T$ is complete and the fields are smooth across both roots
$1,2$. The dual field is $\sqrt2$ times the unit sphere area form
in the orientation $\dd v\wedge\dd r\wedge\dd\mu_\sigma$. In the
radial block $|\dd r|_b^2=f$, $\Hess_b r=f'b/2$ and $R_b=-f''$.
The warped metric therefore has Ricci blocks
$-(f''/2+f'/r)b=-2r^{-4}b$ and
$(1-f-rf')\sigma=2r^{-2}\sigma$, with zero mixed block, as required
by \eqref{eq:em}.

Since $f<1$, $\dd\tau$ is timelike with squared norm $f-2$.
Choose increasing $\tau$ as future. The connected acausal spacelike
$S$ has closure edge $r=7/8$ and a compact part up to $r=1$.
In $x=r\vartheta$,
\[
 g=-\dd\tau^2+|\dd x|^2+(1-f)(\dd\tau+\dd r)^2 .
\]
The induced metric differs from the Euclidean metric by
$O_2(r^{-1})$ and the shift is
$(1-f)(2-f)^{-1}\partial_r=O_2(r^{-1})$.
By stationarity and the lapse $(2-f)^{-1/2}$ we obtain
$K=O_1(r^{-2})$. In particular the representative $r>1$ meets
the falloff requirement, and $T$ is future timelike for $r>2$.

Parametrize future causal curves by $\tau$ and set $z=\dot r$.
Their squared speed gives
\[
 (1+z)((2-f)z-f)+r^2|\dot\vartheta|_\sigma^2\le0,\qquad
 -1\le z\le P(r):=f/(2-f),\qquad r|\dot\vartheta|_\sigma\le1 .
\]
The last estimate follows also from the Cartesian expression.
Both roots are barriers to outward crossing by uniqueness comparison
with $\dot r=P(r)$. At fixed angle the speed $(-1+P)/2<0$ allows
timelike inward travel across every compact radial interval. Outside
$2$ the speed $P/2>0$ allows timelike outward travel as well.
Time translation makes the chronological future of either saturation
the entire spacetime. The saturation of $r>1$ is open, so is contained
in its own chronological past. By the barriers, this past is precisely
$r>1$, whereas for any tail $r>R>2$ the past is $r>2$. These are
the domains $\D_{\rm rep}$ and $\D_\infty$, respectively. The edge of $S$ is outside
both, and the respective future boundaries $r=1$ and $r=2$ are
smooth null hypersurfaces.

For $a=1,2$ the domain $r>a$ is globally hyperbolic. Indeed
$P(r)\le r-a$ there, so $s_a=\tau-\tfrac12\log(r-a)$ satisfies
$\dd s_a/\dd\tau\ge1/2$ along future causal curves. At a finite
endpoint of the $\tau$ interval an inextendible causal curve has
a spatial limit by the speed bounds. Necessarily $r\to a$, so
$s_a\to+\infty$, possible only at the future endpoint. The derivative
bound handles infinite endpoints. Thus $s_a$ is Cauchy.

The orbit space $(1,\infty)\times S^2$ has one inner end.
Nevertheless the scalar $\mathcal I=R_{ab}R^{ab}=16/r^8$ has
$|\dd\mathcal I|_g^2=f(\mathcal I')^2<0$ on $1<r<2$.
In every Kerr--Newman open exterior the analogous scalar is stationary
and axisymmetric, so by \sect{sec:KNmodel} its gradient has squared
norm $(\Delta\,\mathcal I_r^2+\mathcal I_\theta^2)/\Sigma\ge0$,
also on the axis by continuity. This excludes even a metric isometry.
Here $M=3/2$, $q=\sqrt2$ and $J=0$ give $\mathfrak d=9/16$.
The subextremal exterior of Corollary~\ref{cor:charges} is precisely
$\D_\infty=\{r>2\}$.
\end{proof}

\appendix
\section{Interior estimates for scalar equations}\label{sec:weak}

We give the estimates used in the argument, including the passage
from a Lipschitz weak graph to a smooth one across a reflected face.
For the general theory see \cite{GT}. Work in three dimensions,
adjoining a dummy coordinate with unit principal coefficient for
two-dimensional local equations, extending functions independently of it.
All leading matrices are symmetric and uniformly positive. We use interior balls, so in the doubling
argument the weak equation must first hold across the interface.

Recall two elementary inequalities. On a ball or cube $B$, integrate
differences along the segments between pairs of points and use
Cauchy--Schwarz. On each half segment the change from the nearer
endpoint to the running point has inverse Jacobian at most eight.
This gives $\|f-f_{\rm av}\|_2\le C\,\operatorname{diam}(B)\|Df\|_2$.
For smooth compactly supported $f$ on $\R^3$, bound $|f|^{3/2}$
by the product of the square roots of the three coordinate-line
integrals of $|\partial_i f|$. Integrate in one coordinate, then in
the other two, applying Cauchy--Schwarz each time. Hence
$\|f\|_{3/2}\le\prod_i\|\partial_i f\|_1^{1/3}$.
With $f=|\zeta|^4$ this gives $\|\zeta\|_6\le4\|D\zeta\|_2$,
also for compactly supported $H^1$ functions by approximation.

\subsection{A bounded supersolution estimate}\label{app:positive}

Let $A,b,c,d$ be bounded measurable coefficients. If a nonnegative
$H^1\cap L^\infty$ supersolution
\[
 \diver(A Dv+bv)\le c\cdot Dv+d v \quad\text{in } B_1
\]
is at least $m>0$ on a fraction $\sigma>0$ of $B_{3/4}$, then
$v\ge q m$ a.e.\ on $B_{1/2}$. Here $0<q<1$ depends only on $\sigma$,
ellipticity and coefficient bounds. In particular a continuous such
supersolution with an interior zero vanishes nearby.

For Moser's logarithmic argument let $\tau>0$ and put
$z=\log((m+\tau)/(v+\tau))$, $J=-bv/(v+\tau)$. Dividing a nonnegative
test by $v+\tau$ gives
\[
 \diver(A Dz+J)\ge (A Dz+J+c)\cdot Dz-d v/(v+\tau)
                  \ge c_0|Dz|^2-C,\qquad |J|\le C .
\]
A squared cutoff bounds $\int_{B_{3/4}}|Dz|^2$. Since $z_+$ vanishes
on the given fraction, Poincar\'e's inequality bounds $W=1+z_+$
in $L^2(B_{3/4})$. Test with $\eta^2 W^p$, $p\ge2$. All tests are
legitimate at fixed $\tau,p$ by nonnegative mollification with a
common supremum bound and a.e.\ convergence along a subsequence.
The term $-p\eta^2 W^{p-1}A Dz\cdot DW$ is nonpositive. Absorbing
the mixed terms into half the $c_0$ integral gives
\[
 \int |D(\eta W^{p/2})|^2\le C p^4\int W^p(\eta^2+|D\eta|^2).
\]
By Sobolev,
$\|W\|_{3p,B_s}\le (Cp^4/(t-s)^2)^{1/p}\|W\|_{p,B_t}$ for
$1/2\le s<t\le3/4$. Take $p=2\cdot3^j$ and successive radii
$1/2+2^{-j-2}$. The product converges by $\sum_j(1+j)3^{-j}<\infty$.
This bounds $z_+$ on $B_{1/2}$ independently of $\tau$. Let
$\tau\downarrow0$.

For a weak $H^1\cap L^\infty$ solution of
\begin{equation}\label{eq:graph-quotients}
 \diver(A Dw+bw+f)=c\cdot Dw+d w+g
\end{equation}
with bounded $f,g$, let $P=bw+f$, $Q=d w+g$. Scale a ball of radius
$R\le1$ to unit size and take the essential oscillation $\omega$ on
that ball. One of $V=w-\inf w+R,\ \sup w-w+R$ is at least
$R+\omega/2$ on half of $B_{3/4}$. It solves the first equation
with equality and coefficients $A,\ \pm R P/V,\ R c,\ \pm R^2 Q/V$,
uniformly bounded since $V\ge R$. Hence
\[
 \operatorname{osc}_{B_{R/2}} w\le (1-q/2)\omega+R .
\]
Iteration gives an interior H\"older bound with
$\alpha=-\log_2(1-q/2)>0$ since $1-q/2>1/2$. Take the representative
given by the common limit of shrinking essential bounds.

\subsection{The Hessian estimate}\label{app:hessian}

For smooth $h$ supported in $B_2$ set
$\mathcal T h=D^2(N*h)$, $N(x)=-1/(4\pi|x|)$. Integration by parts
twice gives $\|\mathcal T h\|_2=\|h\|_2$ since $\Delta N=\delta_0$
and the boundary terms decay. Thus $\mathcal T$ extends to $L^2$
by allowing arbitrary compact supports, and
$\mathcal T\Delta W=D^2W$ for compactly supported $H^2$ functions
by approximation.

For $0<\alpha<1$ and supports in $B_2$ we also have
$\|\mathcal T h\|_{C^\alpha(\R^3)}\le C_\alpha\|h\|_{C^\alpha}$.
Indeed, excising a ball at zero gives the kernel
\[
 \tfrac13 I\delta_0+\operatorname{pv} K,\qquad
 K(x)=\frac{I-3\hat x\otimes\hat x}{4\pi |x|^3},
 \qquad \hat x=x/|x| .
\]
The spherical mean of $K$ vanishes. Subtract $h(x)$ within unit
distance for the supremum bound. For $s=|x-x'|<1/4$ subtract
$h(x)$ in the difference of the two principal values, legitimate by
cancellation on growing balls with an $O(s/R)$ error at radius $R$.
Outside $B_{2s}(x)$ the difference kernel is $O(s|x-y|^{-4})$,
giving $C[h]_\alpha s\int_{2s}^\infty r^{\alpha-2}\,dr$.
Inside, subtract the value at each center, at cost $C[h]_\alpha s^\alpha$.
The extra constant $h(x')-h(x)$ multiplies a bounded integral since
$B_s(x')\subset B_{2s}(x)\subset B_{3s}(x')$. This proves the bound.
Mollification preserves the H\"older bound and converges in $L^2$.
Applying the same proof with supports in $B_3$ and taking a locally
uniformly convergent subsequence identifies the limit with the $L^2$
operator on H\"older data. It is the Hessian of the potential, since
the potentials converge locally uniformly by local integrability of $N$.

Suppose $u\in H^2\cap C^{1,\alpha}$ satisfies almost everywhere
\[
 A:D^2u+b\cdot Du+c u=g,\qquad A,b,c,g\in C^\alpha .
\]
Use $x=x_0+r A(x_0)^{1/2}y$ and multiply by $r^2$.
In the rescaled notation $A(0)=I$ and $\|I-A\|_{C^\alpha(B_2)}
\le C r^\alpha$. Take $\eta$ supported in $B_1$, equal to one
on $B_{1/2}$, and $\chi$ supported in $B_2$, equal to one on
$B_1$, both smooth. Extend $W=\eta u$ by zero. Then
\[
 \begin{aligned}
 \Delta W&=H+B:D^2W,\qquad B=\chi(I-A),\\
 H&=\eta(g-b\cdot Du-cu)+2A(D\eta,Du)+u A:D^2\eta .
 \end{aligned}
\]
For small $r$ the map $P\mapsto\mathcal T(H+B:P)$ contracts both
$L^2$ and bounded $C^\alpha$ matrix fields. The H\"older fixed point
belongs to $L^2$ by the same formula, since the input has compact
support. Uniqueness there identifies it with $D^2 W$. Thus $u$ is
$C^{2,\alpha}$ locally, by mollifying and integrating along segments,
and in these variables
\[
 \|D^2u\|_{C^\alpha(B_{1/2})}
 \le C(\|g\|_{C^\alpha(B_1)}+\|u\|_{C^{1,\alpha}(B_1)}) .
\]

For the usual interior Schauder estimate only the supremum of $u$
is needed on a larger ball. Indeed for $0<t<1/4$ the last lower norm
is bounded by
\[
 C t^{-1-\alpha}\|u\|_{\infty,B_2}
   +C t^{1-\alpha}\|D^2u\|_{\infty,B_2}.
\]
Use increments of length $t$ to bound $Du$ and split differences of
$Du$ at length $t$. On a relatively compact original ball of radius
at most one take $r=\epsilon\,\operatorname{dist}(x_0,\partial B)$
with $\epsilon$ fixed small, so the distances throughout the image of
$B_2$ are comparable. Take the supremum of $r^2|D^2u(x_0)|$,
finite by the local result. The last term costs at most
$C t^{1-\alpha}$ times this supremum and is absorbed for small $t$.
On smaller balls the preceding estimates now bound $\|u\|_{C^{2,\alpha}}$
by $C(\|u\|_\infty+\|g\|_{C^\alpha})$ in original variables.
Constants depend on the buffer, ellipticity, $\alpha$ and coefficient
bounds. Higher estimates for smoother data follow by difference
quotients on smaller balls.

\subsection{Graphs and closed manifolds}\label{app:graph}

Let a Lipschitz graph solve $\partial_i F^i(x,u,Du)=G(x,u,Du)$ weakly.
Write $j(x)=(x,u(x),Du(x))$. For each interior box compactly
contained in the domain, suppose there are a compact set $K$ and
constants $h_0,\lambda>0$ with the following property. For every
coordinate direction $e_\ell$ and every $0<|h|<h_0$, the entire
segment $[j(x),j(x+he_\ell)]$ lies in $K$ for almost every $x$
with both base points in the box. Assume that $F,G$ are smooth
near $K$ and that $F_p$ is symmetric with $F_p\ge\lambda I$ on $K$.
The difference quotient in direction $e_\ell$ is an $H^1$ solution of
\eqref{eq:graph-quotients} with entries $(A,b,f,c,d,g)$ the chord
averages of $(F_p,F_u,F_{x_\ell},G_p,G_u,G_{x_\ell})$. It is uniformly
bounded, so the first estimate gives a common interior H\"older bound.
Testing with a squared cutoff times the quotient gives a common local
$H^1$ bound by absorption. Weak compactness and local uniform convergence
along subsequences give $u\in H^2_{\rm loc}\cap C^{1,\alpha}_{\rm loc}$.
By the $H^1$ chain rule on the compact jet range,
\[
 F_p:D^2u=G-\partial_{x_i}F^i-F^i_u\,u_i\quad\text{a.e.}
\]
Here $x$ derivatives hold the other slots fixed. The Hessian estimate
gives $C^{2,\alpha}$ locally. Differences of this last equation have
translated leading matrix and data containing differences of the
coefficients times known Hessians. These data are uniformly $C^\alpha$
since the coefficients now have a $C^\alpha$ derivative. Applying the
interior estimate to the quotients and passing to the limit gives
$C^{3,\alpha}$. Repeating on differentiated equations gives uniform
interior bounds of each fixed order under the corresponding jet,
coefficient and ellipticity bounds.

On a closed connected manifold with smooth positive density $\mu$,
the inclusion $H^1\subset L^2$ is compact. In finitely many charts,
cube averages at mesh $\delta$ approximate localized functions in
$L^2$ within $C\delta\|v\|_{H^1}$ by Poincar\'e. Thus mean-zero
functions of unit $L^2$ norm cannot have gradients tending to zero,
since the limit along a subsequence would be constant.
Let $P=\mu^{-1}\partial_i(A^{ij}\partial_j)$ have smooth symmetric elliptic
density coefficients. On mean-zero functions the energy inner product
and Poincar\'e give a unique variational inverse for mean-zero data in
$H^{-1}$. Locally, for $\diver(A Dv+F)=g$ with $v,F\in H^1$, $g\in L^2$,
take a difference $\delta_h$ and test by $\eta^2\delta_h v$.
The extra fluxes $(\delta_h A)Dv,\delta_h F$ are bounded in $L^2$,
and transferring the difference off $g$ costs at most
$\|g\|_2\|D(\eta^2\delta_h v)\|_2$. Since $\delta_h v$ is bounded in
$L^2$, absorption gives local $H^2$ estimates by the indicated norms.
With smooth data, allowing also smooth first and zeroth order terms,
after $k$ derivatives the extra fluxes involve at most $k$ derivatives
of $v$, and scalar terms at most $k+1$. Thus $H^{k+1}$ gives $H^{k+2}$
and iteration gives smoothness. Locally $H^2$ controls the supremum
by cutoff and the local square integrability of the Newton kernel. For mean-zero
$C^\nu$ data, $0<\nu<1$, use chart mollification and subtract the mean,
keeping the $C^\nu$ norms bounded. The corresponding smooth solutions
are uniformly bounded by the energy and
$H^2$ estimates, then uniformly $C^{2,\nu}$ by the interior estimate
on finitely many charts. Compactness and passage of the H\"older
inequality to the limit give the bounded $C^{2,\nu}$ inverse.

\clearpage
\section*{Formalization}
The \href{https://github.com/LeoLam233/einstein-maxwell-black-holes/tree/main/02-exterior-classification/lean}{Lean~4 development}
proves Theorem~\ref{thm:classification} in both directions and the end estimates of
\sect{sec:horizontal-section}. For Corollary~\ref{cor:charges} it verifies the
discriminant cases and constructs configurations of equal mass with
different numbers of centers. For $k=1$ and $\mathfrak d=J=0$, Lean
gives $a=0$ and $q^2=M^2$. In the electric frame, $\rho=r-M$ puts this
exterior in the one-center form of~\eqref{eq:MP}. The
\href{https://github.com/LeoLam233/einstein-maxwell-black-holes/blob/main/02-exterior-classification/lean/PAPER.md}{proof guide}
lists the results by section, including the local steps verified in
Sections~\ref{sec:counting} and~\ref{sec:representative}.

\section*{Disclosure}
OpenAI's GPT-6.3~Astra generated the mathematical content and exposition
of this paper.
\par\noindent
{\small\textcopyright~2026 Dehao Lin.
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}

\phantomsection

\end{document}